\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}
\newtheorem{jointtheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\prooflink}[1]{\hyperref[#1]{proof, p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\N}{\mathbb N}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ind}{\mathbf1}
\DeclareMathOperator{\conv}{conv}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spanlin}{\operatorname{span}}
\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\short}{short}
\DeclareMathOperator{\ran}{ran}

\newcommand{\cx}{\preceq_{\rm cx}}
\newcommand{\hbin}{h}
\title[Gaussian comparison and information in rounding]
{Gaussian comparison and information inequalities\\ for constrained rounding}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{15 December 2026}
\hypersetup{pdftitle={Gaussian comparison and information inequalities for constrained rounding}}
\begin{document}
\begin{abstract}
For a Boolean law, log-concavity of its generating polynomial is
equivalent to a spectral gap of at least $1-t$ for field dynamics
at retention $t$, under every positive external field. One fixed
$0<t<1$ suffices. This scalar criterion gives convexity of matrix
entropy under thinning along every increasing line, with sharp
contraction $t$ in every quantum dimension. It also characterizes
complete occupied-coordinate entropy and a noncommutative
trace-exponential tangent bound. Positive translations admit
ordinary Lorentzian homogenizations of every sufficiently high
degree. For finite counts the same gap test on all reduced Palm
laws characterizes strong log-concavity. The terminal entropy
slope gives the sharp complete weighted Wu inequality, also for
infinite downward closed supports. When the complement is log-concave as well, we obtain sharp
complete half-marginal, block-resampling and asymmetric erasure
inequalities. If coordinate $i$ reports a one with conditional probability $a_i$
and a zero with conditional probability $b_i$, the sharp universal contraction
for $n\ge2$ is $1-\min_{i\ne j}(1-a_i)(1-b_j)$.

For every centered sign law, coefficient subgaussianity is
equivalent up to universal constants to complete matrix and
quantum coordinate information for that law. Gaussian convex
order gives a sharp Bogoliubov--Kubo--Mori mean--entropy
inequality at arbitrary covariance. The sharp binary entropy
coefficient relative to the BKM form is $\log 2$ for unbiased bits, with an explicit optimum
at every bias. Scalar and complete entropy regions of unbiased
bits agree up to a universal factor. Centered hereditary hard
Gaussian laws extend to all means.

For every matroid and prescribed base mean, each $0<c<1/2$ admits one
law with scalar information weight $c$, complete weight $c^2$,
coefficient subgaussian variance $1/(4c)$ and physical subgaussian
variance $R^2/(1-2c)$, where $R$ bounds the componentwise enclosing
radii. The reciprocal-slack order is necessary. Means bounded
away from zero and one admit a complete coefficient linear in $c$.
Nonuniform budgets retain their covariance shape.
Fixed-cardinality selection attains the sharp variance $R^2$
and full complete region $c_i+c_j\le1$. We give further endpoint
classes among nonuniform matroids.

These laws admit one conditional Gaussian representation
for every polynomial observable, with degree-$k$ coefficient
$(\pi/(2\sqrt c))^k$ and strict entropy contraction.
Complementary log-concavity gives coefficient $(\pi/\sqrt2)^k$
and complete logarithmic contraction $1-e^{-1/2}$. The applications
include forest and random-cluster laws, valuated bases and principal
minors of nonsymmetric $M$-matrices and their inverses.

An edge criterion and a continuous covariance cone characterize
the weighted matrix inequalities. Retaining matroid coordinate
weight $\eta/2$ costs covariance of optimal order $\Delta^2/(1-\eta)$
in the exchange diameter $\Delta$. The endpoint cost is unbounded
even for complete-graph spanning trees. For prescribed Gaussian
block marginals, Karcher completions give the sharp cancellation
coefficient $n\min\{1,(n-1)(q^{-1}-1)\}$ at uniform information weight
$0<q\le1$, among all joint couplings.
\end{abstract}
\maketitle
\clearpage
{\small\tableofcontents}
\clearpage
{\fontsize{9.5}{10.7}\selectfont
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}>{\raggedright\arraybackslash}p{.52\textwidth}>{\raggedright\arraybackslash}p{.18\textwidth}@{}}
\caption{Gaussian comparison and complete information: hypotheses, conclusions and proof locations.}\label{tab:results}\\
\toprule
Hypothesis & Conclusion & Proof\\\midrule
A Boolean law under every positive external field
& Log-concavity $\Longleftrightarrow$ field dynamics gap $\ge 1-t$
at one fixed $0<t<1$ $\Longleftrightarrow$ complete entropy
contraction $t$ under thinning
& Theorem~\ref{thin:main}, \proofref{thin:main}\\
Finite particle counts, allowing repeated labels
& Strong log-concavity $\Longleftrightarrow$ the same gap test
under all fields for every reduced Palm law
& Theorem~\ref{thin:counts}, \proofref{thin:counts}\\
Ultra-log-concave counts with downward closed support
& Sharp weighted Wu inequality for positive matrices in every
finite dimension, including countably supported laws
& Corollary~\ref{thin:wu}, \proofref{thin:wu}\\
Asymmetric erasure under complementary log-concavity
& Sharp complete contraction $1-\min_{i\ne j}(1-a_i)(1-b_j)$
for both observation and posterior resampling, $n\ge2$
& Theorem~\ref{thin:asymmetric}, \proofref{thin:asymmetric}\\
Every centered law of sign vectors
& Subgaussianity is equivalent up to universal constants to complete
matrix and quantum coordinate information, without a defect
& Theorem~\ref{thm:centered-sign-complete-equivalence}, \proofref{thm:centered-sign-complete-equivalence}\\
A finite observable $Y\preceq_{\rm cx}N(0,\Sigma)$
& Sharp complete BKM mean--entropy inequality with factor $2$;
all matrix tests on the original labels
& Theorem~\ref{thm:gaussian-bkm-mean-entropy}, \proofref{thm:gaussian-bkm-mean-entropy}\\

Every matroid; classical information weight $0<c<1/2$
& Optimal-order physical Gaussian proxy $R^2/(1-2c)$, coefficient proxy $1/(4c)$, and simultaneous complete weight $c^2$
& Theorem~\ref{thm:all-matroid-scalar-gaussian-frontier}, \proofref{thm:all-matroid-scalar-gaussian-frontier}\\
Every matroid; any prescribed base mean
& One law: coefficient subgaussian variance $1$, physical variance proxy $\Delta^2$, complete coordinate weight $1/16$, and joint Gaussian convex order
& Theorem~\ref{thm:all-matroid-joint-gaussian}, \proofref{cor:all-matroid-one-sixteenth}\\
Fixed cardinality; physical columns in a radius-$R$ ball
& One prescribed-mean law: sharp subgaussian variance $R^2$, rank-independent Gaussian comparison, full $c_i+c_j\le1$ information region
& Theorem~\ref{thm:uniform-joint-gaussian}, \proofref{thm:uniform-joint-gaussian}\\
Products of finite alternatives; block weight $\eta<1$
& Same-law Gaussian and complete information bounds with variance proxy $R^2/(1-\sqrt\eta)$
& Theorem~\ref{thm:categorical-joint-gaussian}, \proofref{thm:categorical-joint-gaussian}\\
A fixed biased sign law; $S-\theta\cx N(0,\Sigma)$
& Complete information at every weight satisfying
$2\Sigma^{1/2}\diag(K(p_i)c_i/(1-\theta_i^2))\Sigma^{1/2}\preceq I$;
linear-in-$c$ complete frontier for bounded-bias matroid means
& Theorem~\ref{thm:biased-sign-gaussian-complete},
\proofref{cor:bounded-bias-matroid-complete}\\
Clonal classes; separable physical clique interactions
& Full complete componentwise region, endpoint weight $1/2$;
sharp $R^2$ under the scale-stable physical conditions
& Theorem~\ref{thm:clonal-physical-complete},
\proofref{cor:clonal-sharp-radius}\\
The actual physical matroid frontier law
& One common all-degree Gaussian polynomial channel,
nonuniform covariance, entropy contraction and quadratic tails
& Theorem~\ref{thm:matroid-physical-polynomial-channel},
\proofref{cor:physical-matroid-hanson-wright}\\
A Boolean generating polynomial $f$
& Log-concavity $\Longleftrightarrow$ complete occupied entropy
$\Longleftrightarrow$ noncommutative tangent bound, under every field
& Theorems~\ref{lc:complete}, \ref{lc:tangent},
\proofref{lc:homogenization}\\
Both $f$ and its complement log-concave
& Sharp complete weight $1/2$, common polynomial Gaussian channel,
complement-sensitive matrix Bennett and Bernstein bounds
& Theorem~\ref{lc:complete}, Corollaries~\ref{lc:bennett},
\ref{lc:consequences}\\
Conditional resampling under complementary log-concavity
& Sharp complete entropy decay, modified logarithmic Sobolev
constants, and spectral gap; nonuniform masks and quantum side information
& Theorem~\ref{hb:sharp}, Corollaries~\ref{hb:quantum},
\ref{hb:components}\\
Balanced quota products
& Complete source entropy and near-$\pi/2$ optimal Gaussian covariance
coexist with entropy-descent fixed points of arbitrarily large normalized volume product
& Corollary~\ref{hb:descent-obstruction},
\proofref{hb:descent-obstruction}\\
Paired Lorentzian homogenizations; variable cardinality
& Complete weight $1/2$, common all-degree comparison; random-cluster,
forest, valuated-base and nonsymmetric determinant laws
& Theorem~\ref{thm:paired-homogeneous-information},
\proofref{cor:m-matrix-complete-information}\\
Random coordinate revelation in the paired-lift class
& Sharp complete coefficients $1-(n-k)(n-k-1)/(n(n-1))$
and $\max_{i\ne j}(a_i+a_j-a_i a_j)$
& Theorem~\ref{thm:complete-random-revelation},
\proofref{thm:complete-random-revelation}\\
Gaussian blocks with prescribed marginals
& Exact complete information region and sharp Karcher
cancellation among all joint couplings
& Theorems~\ref{thm:gaussian-block-complete-region},
\ref{thm:karcher-complete-information-frontier}\\
A fixed finite law; $C_h\preceq\kappa D_h$ at every field
& Complete matrix and quantum inequalities for that law at weight $\kappa^{-2}$
& Theorem~\ref{thm:field-transfer}, \proofref{thm:field-transfer}\\
Dually Lorentzian occupation polynomial
& Explicit all-field Gaussian Gibbs law, including arbitrary matroids and Schur and Schubert polynomials
& Theorem~\ref{thm:occupation-physical-gibbs}, \proofref{thm:occupation-physical-gibbs}\\
Affine categorical observations on a polytope
& Weighted edge criterion $\Longleftrightarrow$ matrix, entropy and covariance inequalities
& \hyperref[thm:edge]{Theorem A}, \proofref{sec:finite}\\
Continuous probability-vector martingale
& Necessary and sufficient local covariance cone; all matrix tests on one law
& \hyperref[thm:local]{Theorem B}, \proofref{sec:local}\\
The common finite or continuous law
& Quantum relative entropy; sharp observation-channel coefficient; post hoc weights
& \hyperref[thm:quantum]{Theorem~\ref*{thm:quantum}}, \proofref{sec:information}\\
A binary polytope and a physical map
& Every normalized operator-monotone covariance profile, with the same matrix comparisons
& \hyperref[thm:profile]{Theorem C}, \proofref{sec:profiles}\\
All matroids; retained coordinate weight $\eta/2$
& Optimal universal covariance order $\Delta^2/(1-\eta)$; divergence at $\eta=1$
& \hyperref[thm:covariance-information]{Theorem D}, \proofref{sec:covariance-information}\\
One scalar physical feature; coordinate weight $1/4$
& Sharp hard radius $\Delta$, subgaussian variance $\Delta^2/4$,
and Gaussian convex-order variance $\pi\Delta^2/8$ on one finite law
& \hyperref[thm:scalar-physical]{Theorem F}, \proofref{thm:scalar-physical}\\
Physical rank $d$; coordinate weight $\eta/2<1/2$
& Full Gaussian convex order with variance at most $\pi d\Delta^2/[6(1-\eta)]$
& \hyperref[thm:rank-gaussian]{Theorem~\ref*{thm:rank-gaussian}}, \proofref{thm:rank-gaussian}\\
Finite-alphabet observations and a physical map through them
& Physical profiles, exact original means, matrix and quantum tests
& \hyperref[thm:categorical-profile]{Theorem E}, \proofref{sec:categorical-profile}\\
Conditional remaining physical covariance
& Bernstein tails and convex finite maxima on the same law
& \hyperref[cor:profile-bernstein]{Corollary~\ref*{cor:profile-bernstein}}, \proofref{sec:physical-bernstein}\\
One physical risk, with or without a fixed information weight
& One resolvent or a mixture of two suffices
& \hyperref[cor:optimization]{Corollary~\ref*{cor:optimization}}, \proofref{sec:optimization}\\
A common hard event of probability $\alpha$
& Prescribed-mean repair with information defect $\log(1/\alpha)$
& \hyperref[thm:repair]{Theorem~\ref*{thm:repair}}, \proofref{sec:repair}\\
\bottomrule

\end{longtable}
}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[font=\small\bfseries,text=Ink] at (3,3.6)
       {Two conditional matrices};
 \draw[rounded corners=3pt,draw=Teal,fill=Teal!5]
       (-.1,1.85) rectangle (6.1,3.15);
 \draw[rounded corners=3pt,draw=Purple,fill=Purple!5]
       (-.1,.4) rectangle (6.1,1.7);
 \node[text=Teal] at (3,2.5)
       {$M+tZ=\dfrac13
          \begin{pmatrix}2&\sqrt2\,t\\ \sqrt2\,t&1\end{pmatrix}$};
 \node[text=Purple] at (3,1.05)
       {$M-tZ=\dfrac13
          \begin{pmatrix}2&-\sqrt2\,t\\ -\sqrt2\,t&1\end{pmatrix}$};
 \node[align=center,text=Ink] at (3,-.08)
       {$q=\tr(ZT_M(Z))=\dfrac43\log2$};
 \node[align=center,text=Ink] at (3,-.9)
       {$J_M(tZ)=g(M+tZ)-g(M)$\\[3pt]
        $g(A)=\tr(A\log A)$};
 \begin{scope}[shift={(7.4,.25)},x=4.8cm,y=2.65cm]
  \draw[->,draw=Ink] (0,0)--(1.08,0) node[right] {$t$};
  \draw[->,draw=Ink] (0,0)--(0,1.08);
  \node[above,font=\scriptsize] at (.04,1.08) {normalized entropy};
  \draw[draw=Ink] (1,.018)--(1,-.018)
       node[below,font=\scriptsize] {$1$};
  \draw[draw=Ink] (.012,1)--(-.012,1)
       node[left,font=\scriptsize] {$1$};
  \node[below left,font=\scriptsize] at (0,0) {$0$};
  \draw[very thin,densely dotted,draw=Ink!35] (0,1)--(1,1);
  \draw[very thick,draw=Amber,domain=0:.999,samples=120]
       plot (\x,{\x+(1-\x)*ln(1-\x)});
  \fill[Amber] (1,1) circle[radius=.7pt];
  \def\reislamplus{((1+sqrt(1+8*\x*\x)/3)/2)}
  \def\reislamminus{((1-sqrt(1+8*\x*\x)/3)/2)}
  \draw[very thick,draw=Teal,domain=0:.999,samples=120]
       plot (\x,{(\reislamplus*ln(\reislamplus)
                 +\reislamminus*ln(\reislamminus)
                 -(2/3)*ln(2/3)-(1/3)*ln(1/3))
                    /((4/3)*ln(2))});
  \fill[Teal] (1,{(-(2/3)*ln(2/3)-(1/3)*ln(1/3))
                         /((4/3)*ln(2))}) circle[radius=.7pt];
 \end{scope}
 \node[align=left,font=\scriptsize,text=Teal] at (9.85,-.38)
       {$J_M(tZ)/q$};
 \node[align=left,font=\scriptsize,text=Amber] at (10.1,-.78)
       {$t+(1-t)\log(1-t)$};
 \draw[rounded corners=3pt,draw=Ink!25,fill=Pale]
       (-.1,-1.8) rectangle (12.75,-3.5);
 \node[align=center,text=Ink] at (6.325,-2.65)
       {$\displaystyle
        \frac1{2s^2\log2}\sum_i J_M(Z_i)
         \ \le\ \frac1{2s^2}\sum_i\langle Z_i,Z_i\rangle_M
         \ \le\ H_\mu(F)$\\[6pt]
        If $\varepsilon\cx sG$, the last inequality holds
        for every matrix function $F$.};
\end{tikzpicture}
\caption{The binary entropy bound for an explicit noncommuting
pair, followed by its complete coordinate consequence.
The two conditional matrices are positive semidefinite for
$0\le t\le1$ and have the same spectrum, so their
symmetrized entropy gap equals $g(M+tZ)-g(M)$.
The teal curve is their entropy gap divided
by the BKM quadratic form. The amber curve integrates the
individual Hessian bound $1/(1-t)$ from
\eqref{eq:generalized-relative-entropy-bkm-upper}.
Accounting for both signs together lowers its endpoint from $1$
to $\log2$ in Lemma~\ref{lem:binary-entropy-bkm-upper}.
The lower panel combines that coordinate bound with the
Gaussian first-Hermite-component estimate on the same law.}
\label{fig:centered-sign-entropy-bridge}
\end{figure}

\section{The edge and covariance criteria}
Let $P$ be a compact polytope. For finite sets $S_j$, let
\begin{equation}
 p_j:P\longrightarrow\Delta(S_j),\qquad
 p_j(v)=e_{\ell_j(v)}\quad(v\in\operatorname{vert}P),
 \label{eq:observations}
\end{equation}
be affine. The maps need not distinguish the vertices. A vertex law
$V$ with mean $x$ has label marginals $p_j(x)$ for
$Y_j=\ell_j(V)$. For an edge $e=[u,v]$, put
\begin{equation}
 B_e=\{j:\ell_j(u)\ne\ell_j(v)\},\qquad
 \mathcal C=\left\{c\ge0:\sum_{j\in B_e}c_j\le1
                       \text{ for every edge }e\right\}.
 \label{eq:weight-polytope}
\end{equation}
Zero weights mean that the observation is omitted. Throughout,
$H(\mu)=-\sum_v\mu(v)\log\mu(v)$ and
$D(\nu\Vert\mu)=\sum_v\nu(v)\log(\nu(v)/\mu(v))$.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[Pale,rounded corners] (-.35,-.6) rectangle (6.05,3.25);
 \fill[Pale,rounded corners] (6.35,-.6) rectangle (13.0,3.25);
 \node[anchor=west,font=\bfseries\color{Ink}] at (0,2.9) {A feasible edge};
 \draw[very thick,Teal] (.5,1.5)--(5.15,1.5);
 \fill[Teal] (.5,1.5) circle(.055) (5.15,1.5) circle(.055);
 \node[above] at (.5,1.6) {$u$};\node[above] at (5.15,1.6) {$v$};
 \node[below,align=center] at (.5,1.3) {$({\color{Blue}a},{\color{Purple}b},c)$};
 \node[below,align=center] at (5.15,1.3) {$({\color{Blue}a'},{\color{Purple}b'},c)$};
 \node[fill=white,rounded corners,inner sep=6pt] at (2.85,.1)
      {$c_1+c_2\le1$};
 \node[anchor=west,font=\bfseries\color{Ink}] at (6.7,2.9) {Every matrix test, one law};
 \node[align=center,text width=5.7cm] at (9.7,1.65)
   {$\displaystyle\E\tr e^{J+\sum_jc_j\log F_j(Y_j)}$\\[8pt]
    $\displaystyle\le\tr e^{J+\sum_jc_j\log\E F_j(Y_j)}$};
 \node[fill=white,rounded corners,inner sep=6pt] at (9.65,.1)
   {$U\preceq\operatorname{blockdiag}(U_{jj}/c_j)$};
 \draw[->,thick,Ink] (5.7,1.55)--(6.65,1.55);
\end{tikzpicture}
\caption{Only the observations changed by a move use its weight budget.
The same criterion controls a finite edge move and the covariance of
a continuous move. Alphabet size and matrix size do not enter.}
\label{fig:edge-matrix}
\end{figure}

\Needspace{13\baselineskip}
\begin{maintheorem}[The weighted edge criterion]\label{thm:edge}
For fixed positive weights $c_j$, the following all-start requirements
are equivalent to $c\in\mathcal C$. For every $x\in P$, there is a
vertex law $\mu_x$ with mean $x$ satisfying any one of:
\begin{align}
 \Cov\bigl((e_{Y_j})_j\bigr)
 &\preceq\operatorname{blockdiag}_j
       \frac{\diag p_j(x)-p_j(x)p_j(x)^*}{c_j};
       \label{eq:categorical-cov}\\
 \E\exp\sum_jg_j(Y_j)
 &\le\prod_j\left(\sum_a p_j(x)_a e^{g_j(a)/c_j}\right)^{c_j}
                 &&\text{for all real }g_j;\label{eq:scalar-bl}\\
 D(\nu\Vert\mu_x)&\ge\sum_jc_jD(\nu_{Y_j}\Vert p_j(x))
                 &&(\nu\ll\mu_x);\label{eq:classical-entropy}\\
 H(\mu_x)&\ge\sum_jc_jH(p_j(x));\label{eq:entropy-bound}\\
 \E\tr\exp\left(J+\sum_jc_j\log F_j(Y_j)\right)
 &\le\tr\exp\left(J+\sum_jc_j
                  \log\sum_a p_j(x)_aF_j(a)\right).
                  \label{eq:matrix-bl}
\end{align}
In \eqref{eq:matrix-bl}, the quantifiers include every matrix size,
every Hermitian $J$ and every positive definite matrix function $F_j$.

One kernel, depending only on $P$ and $x$, satisfies all these
inequalities for all admissible observations and weights together.
It makes at most $\dim F_P(x)$ moves and stays in the minimal face
$F_P(x)$. The comparisons hold conditionally after every move.
\end{maintheorem}

The same geometry appears infinitesimally. Let $Z_t$ be a continuous
martingale whose blocks $Z_j(t)$ lie in $\Delta(S_j)$ and whose
terminal blocks are $e_{Y_j}$. Write $U\,dt=d\langle Z\rangle$;
a common increasing clock can replace $dt$.

\begin{maintheorem}[The local matrix criterion]\label{thm:local}
The matrix potentials
\begin{equation}
 \Phi(z)=\tr\exp\left(J+\sum_jc_j
                      \log\sum_a z_{j,a}F_j(a)\right)
 \label{eq:matrix-potential}
\end{equation}
have nonpositive drift for all matrix tests if and only if
\begin{equation}
 \boxed{\quad
 U\preceq\operatorname{blockdiag}_j(U_{jj}/c_j).
 \quad}\label{eq:block-cone}
\end{equation}
A continuous martingale satisfying \eqref{eq:block-cone} therefore
obeys \eqref{eq:matrix-bl} at its terminal law, as well as the
conditional version at every stopping time. The conclusion permits
adaptive covariances and clocks. For a rank-one edge covariance,
\eqref{eq:block-cone} is precisely
$\sum_{j\in B_e}c_j\le1$.
\end{maintheorem}

\subsection{The cost of retaining information}
For a matroid base point $x$ with minimal face $F$, let
$H=\spanlin(F-F)$ and let $B$ map coefficient space to a real
Hilbert space. Its physical exchange diameter is
\[
 \Delta=\max_{e_i-e_j\in H}\|B(e_i-e_j)\|,
\]
with value zero for a point face. Let $\mathcal M_\eta(P,x)$ be
the mean-$x$ base laws satisfying \eqref{eq:matrix-bl} for every
matrix size and test at binary coordinate weights $\eta/2$.
Define the worst-case covariance cost
\[
 \mathfrak V(\eta)=
 \sup_{P,x,B:\,\Delta\le1}
 \inf_{\mu\in\mathcal M_\eta(P,x)}
       \|\Cov_\mu(B(X-x))\|_{\rm op}.
\]
The supremum includes all finite matroids and physical Hilbert
spaces. At $\eta=0$ the matrix requirement is vacuous.

\begin{jointtheorem}[Optimal covariance--information order]
\label{thm:covariance-information}
For every $0\le\eta<1$,
\begin{equation}
 \frac1{32\pi e(1-\eta)}\le\mathfrak V(\eta)
       \le\frac2{1-\eta}.
 \label{eq:universal-frontier}
\end{equation}
Furthermore $\mathfrak V(0)=1/4$ and $\mathfrak V(1)=+\infty$.
The upper law preserves every initial tight constraint and all
matrix and quantum comparisons at coordinate weight $\eta/2$.
It also has the physical Bernstein bounds in
Section~\ref{sec:physical-bernstein}, with its sharper initial
resolvent covariance profile retained. The lower bound requires
only the corresponding marginal entropy inequality.
\end{jointtheorem}

The proof in Section~\ref{sec:covariance-information} gives the
explicit dependence on the information weight, and a direct sum
of rank-one pairs gives the obstruction. Thus exact information
retention and the smallest physical scale are compatible only
with a quantified loss. The finite-alphabet extension in
Theorem~\ref{thm:categorical-profile} supplies joint profiles
beyond binary coordinates, including noninjective observations.
For a scalar feature, Theorem~\ref{thm:scalar-physical} gives a
finite law at coordinate weight $1/4$ with all three optimal
physical guarantees: hard radius $\Delta$, subgaussian variance
$\Delta^2/4$, and Gaussian convex-order variance $\pi\Delta^2/8$.
Theorem~\ref{thm:rank-gaussian} gives full Gaussian comparison at
every smaller-than-half coordinate weight, with variance
$\pi d\Delta^2/[6(1-\eta)]$ in physical rank $d$. Consequently,
the reciprocal-slack order is also necessary and sufficient for
scalar Gaussian convex order with all information tests retained.

\subsection{Attribution and scope}
Pipage rounding and the use of concave pessimistic estimators are
established methods. Harvey and Olver prove matrix concentration
for matroid pipage rounding by a different matrix-concavity theorem
\cite{HarveyOlver}. Lieb's trace concavity \cite{Lieb,Tropp}, its
spectral extension by Huang \cite{Huang}, and the Brascamp--Lieb
entropy dualities \cite{CCE,CarlenLieb,BSW} are the analytic inputs
used below. We prove the edge classification, its common-kernel
quantifiers and its local covariance form. The physical-profile
construction in Section~\ref{sec:profiles} uses that classification
to choose a continuous law for a second objective.
The exponential-moment lemma below uses the sharp John--Nirenberg
Bellman function of Slavin and Vasyunin \cite{SlavinVasyunin}.
Earlier fixed Lorentzian product-field laws already satisfy global
matrix-Laplace comparisons with retained variance and rank factors
\cite[Corollaries~11.5--11.6]{ErcanLorentzian}, as well as an exact
all-field quantum marginal region
\cite[Theorem~13.3 and Corollary~13.5]{ErcanLorentzian}.
The new physical tradeoff selects a law for the chosen map and
attains a covariance scale independent of rank, with Bernstein
concentration. Its full Gaussian comparison is sharp in the
scalar regime stated above and has an additional physical-rank
factor in general. The latter construction combines the
subspace covariance theorem of Bansal and Garg, in the form
\cite[Theorem~2.5]{Bansal}, with the explicit base sampler of
\cite[Section~10]{ErcanBinary}. The earlier fixed-law Gaussian
statements retain their original scope.
The common polynomial channel and its entropy calculations
use the Gaussian posterior construction of
\cite{ErcanPosteriorEntropy,ErcanCommonComparison}; the proof
below retains its stronger complementary-Lorentzian specialization.
The clonal-class endpoint composes the separable-penalty and
polarization theorems with the actual physical clique law.
The exact Gaussian information calculation combines the BKM
entropy Hessian already proved here with the positive block
completions of \cite{ErcanKarcher}.  Its optimality concerns
all joint couplings of the prescribed Gaussian marginals.

\section{A finite kernel for every admissible weight}\label{sec:finite}
\subsection{The weighted matrix concavity}
For positive definite matrices $A_j$, Hermitian $J$ and positive
weights with $\sum c_j\le1$, Lieb's theorem implies joint concavity of
\begin{equation}
 (A_j)_j\longmapsto\tr e^{J+\sum_jc_j\log A_j}.
 \label{eq:weighted-lieb}
\end{equation}
For completeness, the variational form is
\[
 \tr e^K=\sup_{R\succeq0}
       \{\tr(RK)-\tr(R\log R)+\tr R\}.
\]
With $K=J+\sum c_j\log A_j$, the expression inside the supremum is
\[
 \tr(RJ)-\sum_jc_jD_0(R\Vert A_j)
 -(1-\sum_jc_j)\tr(R\log R)+\tr R,
\]
where $D_0(R\Vert A)=\tr R(\log R-\log A)$.
Joint convexity of $D_0$ and convexity of $\tr R\log R$ make this
jointly concave in $R,(A_j)$. Partial maximization preserves
concavity. This also explains why the sum of the weights occurs.

\subsection{The walk and the converse}
At the current point $z$, choose any edge direction $d=v-u$ of its
minimal face. Move to an endpoint of the feasible line
$(z+\R d)\cap P$, with the two probabilities that preserve $z$.
Both endpoints lie in proper faces. Iteration is a finite
martingale, has at most $\dim F_P(x)$ moves, and ends at a vertex.

Put $A_j(z)=\sum_a p_j(z)_aF_j(a)$. Along the chosen line, $A_j$
is constant when $j\notin B_e$. Absorb those logarithms into $J$.
The remaining weights sum to at most one, so
\eqref{eq:weighted-lieb} makes $\Phi$ concave on the line.
The mean-preserving move decreases its conditional expectation.
At a terminal vertex $A_j(V)=F_j(Y_j)$; this proves
\eqref{eq:matrix-bl}. The moves used no observation, weight or test.
The same argument on every remaining face proves the conditional
statement and the common-kernel assertion.

Scalar tests give \eqref{eq:scalar-bl}. Differentiating twice at
zero gives \eqref{eq:categorical-cov}. The variational identity
\[
 D(\nu\Vert\mu)=\sup_g\{\E_\nu g-\log\E_\mu e^g\}
\]
shows that \eqref{eq:scalar-bl} and \eqref{eq:classical-entropy}
are equivalent, by optimizing each marginal test separately.
Tests tending to label indicators give, for every vertex $v$,
\begin{equation}
 \mu_x(v)\le\mu_x\{Y_j=\ell_j(v)\ \forall j\}
              \le\prod_jp_j(x)_{\ell_j(v)}^{c_j}.
 \label{eq:atom-bound}
\end{equation}
Averaging $-\log$ proves \eqref{eq:entropy-bound}, even if the
observations do not distinguish vertices.

For necessity, take the midpoint of an edge $[u,v]$. Its only
mean-preserving vertex law gives $u,v$ probability $1/2$ each.
Its entropy is $\log2$, whereas the $j$th marginal entropy is
$\log2$ when $j\in B_e$. The entropy requirement therefore
forces the edge criterion. For covariance, the nonzero blocks are
$d_j=e_{\ell_j(v)}-e_{\ell_j(u)}$, and the proposed domination
reduces on their one-dimensional ranges to
\[
 \one\one^*\preceq\diag_{j\in B_e}(1/c_j),
\]
which has the same criterion. The other requirements imply either
the covariance or entropy requirement, completing Theorem~\ref{thm:edge}.

\subsection{Symmetric spectral tests}\label{subsec:spectral}
The trace in \eqref{eq:matrix-bl} may be replaced by any
coordinatewise increasing, concave, symmetric function of the
eigenvalues of the positive exponential. This follows directly
from Huang's weighted-log concavity \cite[Theorem~2.6]{Huang}.
Here and below, this class includes
\[
 \varphi_k(A)=e_k(\lambda(A))^{1/k},\qquad1\le k\le d,
\]
where $e_k$ is the elementary symmetric polynomial.
It also follows from trace comparisons for every added Hermitian
$J$, a fact useful for continuous processes. For every $k$,
Huang's variational formula \cite[Lemma~2.9]{Huang} writes the
sum of the $k$ smallest eigenvalues of $e^Z$ as
$\inf_L\tr e^{L+Z}$ over the stated rank-penalty family.
Thus a trace comparison for all $L+J$ bounds every such expected
sum. Each lower partial sum of the expected spectrum is bounded
by the corresponding sum of the comparison spectrum. Increasing
concave symmetric functions respect these inequalities; Jensen's
inequality then gives the assertion for $\varphi$.

\section{Continuous martingales and their covariance cone}\label{sec:local}
\subsection{The Hessian calculation}
First use binary coordinates. Set
\[
 A_i(z)=(1-z_i)F_i(0)+z_iF_i(1),\quad B_i=F_i(1)-F_i(0),\quad
 K=J+\sum_ic_i\log A_i.
\]
Let $L_i=D\log A_i[B_i]$, $M_i=D^2\log A_i[B_i,B_i]$.
The Hessian of the convex function $K\mapsto\tr e^K$ gives a
positive semidefinite Gram matrix
\[
 G_{ij}=D^2\tr e^K[L_i,L_j].
\]
Freeze $K-\log A_i$ and apply coefficient-one Lieb concavity to
$A_i+tB_i$. Its second derivative says
\begin{equation}
 G_{ii}+\tr(e^KM_i)\le0.\label{eq:liebhessian}
\end{equation}
Writing $C=\diag(c_i)$, the covariance inequality gives
$CUC\preceq\diag(c_iU_{ii})$. Its trace pairing with $G\succeq0$
therefore yields
\begin{align*}
 D^2\Phi[U]
 &=\langle CUC,G\rangle+\sum_ic_iU_{ii}\tr(e^KM_i)\\
 &\le\sum_ic_iU_{ii}\{G_{ii}+\tr(e^KM_i)\}\le0.
\end{align*}
The matrices $F_i(0),F_i(1)$ need not commute. Their noncommuting
logarithmic derivatives occur inside the coefficient-one
inequality \eqref{eq:liebhessian}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[draw=Teal,very thick,rounded corners,fill=Pale,text width=5.6cm,
       align=center,inner sep=10pt] (gram) at (0,0)
 {$G_{ij}=D^2\tr e^K[L_i,L_j]\succeq0$\\[6pt]
  $\langle CUC,G\rangle\le\sum_i c_iU_{ii}G_{ii}$};
 \node[draw=Purple,very thick,rounded corners,fill=Pale,text width=5.6cm,
       align=center,inner sep=10pt] (lie) at (7.0,0)
 {$A\mapsto\tr e^{H+\log A}$ is concave\\[6pt]
  $G_{ii}+\tr(e^KM_i)\le0$};
 \node[draw=Ink,thick,rounded corners,fill=white,inner sep=9pt] (drift)
       at (3.5,-2.05)
 {$\displaystyle D^2\Phi[U]\le
      \sum_i c_iU_{ii}\{G_{ii}+\tr(e^KM_i)\}\le0$};
 \draw[->,thick,Teal] (gram.south)--(drift.north west);
 \draw[->,thick,Purple] (lie.south)--(drift.north east);
\end{tikzpicture}
\caption{The covariance cone bounds the positive exponential Hessian
by its diagonal blocks. Lieb concavity cancels each block against
the second derivative of the logarithm. This is the step that
permits arbitrary positive matrix functions.}
\label{fig:hessian}
\end{figure}

For categorical coordinates, index the logarithmic derivatives by
$(j,a)$. Within block $j$, coefficient-one Lieb concavity makes
its full Hessian negative semidefinite. Pair that block with
$U_{jj}\succeq0$. The Gram matrix remains positive, while
\[
 CUC\preceq\operatorname{blockdiag}_j(c_jU_{jj}),
 \qquad C=\operatorname{blockdiag}_j(c_jI).
\]
The same calculation proves sufficiency of \eqref{eq:block-cone}.
For necessity, take scalar matrix tests that equal one at the
current point, with arbitrary scalar directional derivatives
$v_{j,a}$. Their second-order drift is the quadratic form of
$CUC-\operatorname{blockdiag}_j(c_jU_{jj})$.
Every admissible tangent direction is tested. Constants in a
simplex block lie in the kernel of both sides. Nonpositivity for
all tests gives the cone inequality.

Every $A_j$ remains uniformly positive on the compact product of
simplices, so $\Phi$ and its derivatives are bounded. Localization
and optional stopping prove Theorem~\ref{thm:local}, including
boundary faces and arbitrary increasing clocks.
At a rank-one covariance $dd^*$, each changed block has rank one.
Restricting to these ranges reduces the cone to the same
$\one\one^*\preceq\diag(1/c_j)$ calculation as before.

\subsection{Discrete approximations}\label{subsec:mesh}
The local theorem also passes through a vanishing martingale mesh.
Suppose each centered step $\Delta Z$ has length at most $h$ and
conditional covariance in the cone. For a fixed $C^3$ matrix
potential on the compact domain,
\[
 \E[\Phi(Z+\Delta Z)-\Phi(Z)\mid Z]
 \le C_\Phi h\,\E[\|\Delta Z\|^2\mid Z].
\]
For a cube martingale the sum of the expected squared increments
is at most $n$, by the martingale isometry. Continuous phases and
finite mean-preserving edge moves decrease the same potential.
Hence the total error is at most $C_\Phi hn$. A convergent
subsequence of terminal laws on the finite vertex set retains
all tests: the subsequence is chosen for the laws, after which
each fixed continuous test passes to the limit. No countability
restriction on the family of matrix tests is needed.

\section{Information and matrix consequences on the same law}
\label{sec:information}
\subsection{Quantum relative entropy}
For positive matrices of equal trace, write
$D(R\Vert S)=\tr R(\log R-\log S)$ with its usual support
convention. A classical--quantum state has positive blocks
$\rho_v$, with $\tr\sum_v\rho_v=1$. Its quantum marginal is
$\rho_Q=\sum_v\rho_v$.

\begin{theorem}[Quantum information]\label{thm:quantum}
Every law satisfying \eqref{eq:matrix-bl}, finite or continuous,
satisfies
\begin{equation}
 D(\rho_{VQ}\Vert\mu\otimes\rho_Q)
 \ge\sum_jc_jD(\rho_{Y_jQ}\Vert p_j(x)\otimes\rho_Q)
 \label{eq:quantum-bl}
\end{equation}
for every finite quantum system and every state supported on
$\supp\mu$. If the classical marginal is $\mu$, then
\begin{equation}
 \sum_jc_jI(Y_j:Q)\le I(V:Q).
 \label{eq:mutual-information}
\end{equation}
The all-start existence of \eqref{eq:quantum-bl} is equivalent
to the weighted edge criterion.
\end{theorem}
\begin{proof}
Delete labels of zero marginal probability. For positive blocks,
set $\rho_{j,a}=\sum_{v:\ell_j(v)=a}\rho_v$ and use
\[
 F_j(a)=\rho_{j,a}/p_j(x)_a,\qquad
 J=(1-\sum_jc_j)\log\rho_Q.
\]
The right side of \eqref{eq:matrix-bl} is $\tr\rho_Q=1$.
Gibbs' variational formula, with reference $\mu\otimes\rho_Q$,
then gives \eqref{eq:quantum-bl}. This is the matrix
Brascamp--Lieb entropy duality \cite{CarlenLieb,BSW} in the
present finite setting. For singular blocks, replace
$\rho_v$ by $(1-\delta)\rho_v+\delta\mu(v)I/d$ and let
$\delta\downarrow0$. Entropy and cross-entropy converge on the
fixed finite supports. Setting the quantum system to dimension
one gives \eqref{eq:classical-entropy}, which proves necessity.
For classical marginal $\mu$, the divergences in
\eqref{eq:quantum-bl} are the displayed mutual informations.
\end{proof}

The reference quantum marginal in \eqref{eq:quantum-bl} is the
input's own marginal. The statement also permits an input
coherent in the vertex register: dephase that register first.
The coordinate observations and quantum marginal stay the same,
while data processing can only decrease the input divergence.

\begin{corollary}[Sharp coordinate-observation contraction]
\label{cor:channel}
Choose $J_0\sim\pi$ independently and reveal $(J_0,Y_{J_0})$.
For the common finite kernel, the best contraction coefficient
uniformly over all prescribed means is
\begin{equation}
 t_\pi=\max_e\sum_{j\in B_e}\pi_j.
 \label{eq:channel-constant}
\end{equation}
More precisely, output relative entropy relative to the observed
reference $\mu\otimes\rho_Q$ is at most $t_\pi$ times the input
relative entropy. The same kernel works for every $\pi$.
\end{corollary}
\begin{proof}
For $t_\pi>0$, use $c_j=\pi_j/t_\pi$ in
\eqref{eq:quantum-bl}; zero weights follow by limits.
The output divergence is $\sum_j\pi_j$ times the corresponding
marginal divergence. If $t_\pi=0$, every observed label is
constant and the output divergence is zero. At the midpoint of
an edge attaining the maximum, take a point mass on one endpoint
and a trivial quantum system. Input divergence is $\log2$ and
output divergence is $t_\pi\log2$, proving sharpness.
\end{proof}

\subsection{Weights chosen after rounding}
Because one law works for every $c\in\mathcal C$, its entropy
satisfies the linear-programming identity
\begin{equation}
 H(\mu_x)\ge\max_{c\in\mathcal C}\sum_jc_jH(p_j(x))
 =\min_{\lambda_e\ge0}
 \left\{\sum_e\lambda_e:
       \sum_{e:j\in B_e}\lambda_e\ge H(p_j(x))\right\}.
 \label{eq:entropy-lp}
\end{equation}
Observations constant on $P$ have zero entropy and may be removed.
For every fixed scalar test, the right side of
\eqref{eq:scalar-bl} can likewise be minimized over $c$ after
the law has been chosen.

In the binary case write
\begin{equation}
 b(p)=\frac{1-2p}{2\log((1-p)/p)},\quad b(1/2)=1/4,
 \quad b(0)=b(1)=0.
 \label{eq:bernoulli-scale}
\end{equation}
The optimal Bernoulli exponential inequality \cite{Schlemm} is
\[
 (1-p)e^{-pt}+pe^{(1-p)t}\le e^{b(p)t^2/2}.
\]
Thus the common law satisfies
\begin{equation}
 \E e^{\langle\theta,X-x\rangle}
 \le\prod_i\{(1-x_i)e^{-x_i\theta_i/c_i}
             +x_ie^{(1-x_i)\theta_i/c_i}\}^{c_i}
 \le e^{\frac12\sum_i b(x_i)\theta_i^2/c_i}.
 \label{eq:bias-mgf}
\end{equation}
Since $X-x\in H$, minimize the last quadratic form over
$\theta+H^\perp$. Its covariance matrix is
\begin{equation}
 D_{b,H}=\short_H\diag(b(x_i)/c_i),
 \label{eq:short-bias}
\end{equation}
the largest positive matrix below the diagonal matrix with range
in $H$. The subgaussian convex-order theorem of Liu and van Handel, in the
form proved by Song and Talagrand \cite[Theorem~0.1]{SongTalagrand} gives
$X-x\cx C_{\rm sg}N(0,D_{b,H})$.
The scale $b(p)\asymp1/\log(1/\min(p,1-p))$ near the boundary
is forced by each Bernoulli marginal.

For $a_i\ge0$, the weight optimization has a useful dual form:
\begin{equation}
 \inf_{c\in\mathcal C,\ c_i>0}\sum_i\frac{a_i}{c_i}
 =\max_{\pi\in\Delta(\text{edges})}
      \left(\sum_i\sqrt{a_i\PP_\pi\{i\in B_e\}}\right)^2.
 \label{eq:weight-dual}
\end{equation}
Indeed, introduce multipliers $\lambda_e$ for the edge
inequalities. Minimizing in $c_i$ gives
\[
 2\sum_i\sqrt{a_i\sum_{e:i\in B_e}\lambda_e}-\sum_e\lambda_e.
\]
Write $\lambda=t\pi$ and maximize in $t\ge0$.
Strict feasible positive weights give strong duality; vanishing
$a_i$ follow by limits. Apply \eqref{eq:weight-dual} with
$a_i=b(x_i)\theta_i^2$.

\subsection{Noncommutative exponential bounds}
For Hermitian matrices $T_i$ and every fixed Hermitian $J$,
choose $F_i(s)=e^{sT_i/c_i}$ in the matrix comparison. Then
\begin{align}
 \E\tr e^{J+\sum_i(X_i-x_i)T_i}
 &\le\tr\exp\left(J+\sum_i
   \{c_i\log[(1-x_i)I+x_ie^{T_i/c_i}]-x_iT_i\}\right)\\
 &\le\tr\exp\left(J+\frac12\sum_i\frac{b(x_i)}{c_i}T_i^2\right).
 \label{eq:matrix-mgf}
\end{align}
The second inequality follows by scalar functional calculus for
each $T_i$, then monotonicity of the trace exponential. Both
inequalities hold for every increasing concave symmetric
spectral test from Section~\ref{subsec:spectral}.

For $Y=\sum_i(X_i-x_i)A_i\in\mathbb F^{a\times b}$, apply
\eqref{eq:matrix-mgf} to the self-adjoint dilations
$\left(\begin{smallmatrix}0&A_i\\A_i^*&0\end{smallmatrix}\right)$.
This keeps the left and right variance matrices
\[
 V_L=\sum_i\frac{b(x_i)}{c_i}A_iA_i^*,\qquad
 V_R=\sum_i\frac{b(x_i)}{c_i}A_i^*A_i
\]
together. In particular,
\begin{equation}
 \PP\{\|Y\|_{\op}\ge t\}
 \le\inf_{\theta>0}
 \frac{\tr e^{\theta^2V_L/2}+\tr e^{\theta^2V_R/2}-(a+b)}
      {2\cosh(\theta t)-2}.
 \label{eq:rectangular-tail}
\end{equation}
For $1\le k\le\min(a,b)$, the spectral extension also gives
\begin{equation}
 \PP\left\{\sum_{j=1}^k s_j(Y)\ge t\right\}
 \le\inf_{\theta>0}e^{-\theta t/k}
 e_k\!\left(\lambda\left(e^{\theta^2(V_L\oplus V_R)/2}\right)\right)^{1/k}.
 \label{eq:kyfan-tail}
\end{equation}
Here the $k$ largest dilation eigenvalues are the first $k$
singular values of $Y$, and their exponential product is one
summand of $e_k$. These are simultaneous comparisons of one law;
the physical matrices and target ranks are selected afterward.

\begin{corollary}[Hilbert--Schmidt coefficients]\label{cor:compact-tail}
Let $A_i:\mathcal H_R\to\mathcal H_L$ be Hilbert--Schmidt
operators, and put $Y=\sum_i(X_i-x_i)A_i$ and
$V_L=\sum_i b(x_i)A_iA_i^*/c_i$,
$V_R=\sum_i b(x_i)A_i^*A_i/c_i$.
Every common finite or continuous law above satisfies
\begin{equation}\label{eq:compact-cosh}
 2\E\sum_{k\ge1}\{\cosh(\theta s_k(Y))-1\}
 \le\tr(e^{\theta^2V_L/2}-I)+\tr(e^{\theta^2V_R/2}-I).
\end{equation}
Both sides are finite. Dividing the right side by
$2(\cosh(\theta t)-1)$ and minimizing over $\theta>0$ bounds
$\PP(\|Y\|_{\op}\ge t)$. This retains the full variance spectra
when either Hilbert space is infinite dimensional.
\end{corollary}
\begin{proof}
Compress the finite coefficient tuple by finite-rank domain and
range projections tending strongly to the identities on its
separable support. The compressed coefficients tend in $S_2$
to $A_i$, and their variance operators tend in $S_1$, since
\[
 \|CC^*-BB^*\|_{S_1}\le
       (\|C\|_{S_2}+\|B\|_{S_2})\|C-B\|_{S_2}.
\]
Their operator norms remain bounded. Duhamel's formula gives
$\|e^{uV}-e^{uW}\|_{S_1}\le ue^{uM}\|V-W\|_{S_1}$ for
positive $V,W$ of norm at most $M$. Hence both traces converge.
Each numbered singular value of the compressed output converges;
Fatou's lemma gives \eqref{eq:compact-cosh}. Finiteness follows
from $\cosh(\theta s)-1\le C_{\theta,M}s^2$ on bounded intervals
and $\tr(e^{uV}-I)\le ue^{u\|V\|}\tr V$.
\end{proof}

If a realization splits as $A_i=B_i\oplus C_i$, its two variance
operators split in the same way. The numerator in
\eqref{eq:compact-cosh} is the sum of the two nonnegative
numerators. Thus passing to a common norm-preserving reducing
summand improves every one of these bounds together, at every
amplification, without changing the rounding law.

\section{Physical covariance profiles on every binary polytope}
\label{sec:profiles}
The finite classification provides a diagonal lower bound for a
shorted covariance. That bound permits a continuous process to
control a physical map while retaining the matrix inequalities.

For a binary polytope $P$, fix positive admissible weights $c_i$
and a linear map $B:\R^n\to E$ to a finite-dimensional real
Hilbert space. On a face with tangent $H$, define
\begin{equation}
 D_c(z)=\diag\{z_i(1-z_i)/c_i\},\quad
 Q(z)=\short_H D_c(z),\quad S(z)=BQ(z)B^*.
 \label{eq:profile-short}
\end{equation}
Fixed coordinates are deleted. Let $\lambda>0$ satisfy, at every
relative interior point of every face under consideration,
\begin{equation}
 \frac{\|BQ(z)e_i\|^2}{Q(z)_{ii}}\le\lambda
 \qquad(i\text{ active}).\label{eq:profile-lambda}
\end{equation}
One may always take $\lambda=\|B\|^2/(4\min_i c_i)$; a smaller
bound retains more of the physical geometry.

\begin{maintheorem}[Physical profiles with matrix comparisons]
\label{thm:profile}
Let $f:[0,\infty)\to[0,\infty)$ be operator monotone, with
$f(0)=0$ and $f'(0+)=1$. Put $\gamma=f'(\lambda)>0$.
Every $x\in P$ is the mean of a vertex law for which
\begin{equation}
 \boxed{\quad
 \Cov(B(X-x))\preceq\gamma^{-1}f(S(x)).
 \quad}\label{eq:physical-profile}
\end{equation}
The same law satisfies every matrix, quantum, entropy and
Bernoulli comparison above at weights $c_i\gamma$.
It is generated by a continuous martingale and obeys the
conditional versions on every remaining face. In particular,
\begin{equation}
 H(\mu_x)\ge\gamma\sum_ic_i h(x_i),\qquad
 \E\tau\le\frac2\gamma\sum_i h(x_i),
 \label{eq:profile-entropy-clock}
\end{equation}
where $h(p)=-p\log p-(1-p)\log(1-p)$.
\end{maintheorem}

\subsection{The shorted-matrix drift}
For fixed $H$, the variational formula
\begin{equation}
 v^*Qv=\inf_{w\in H^\perp}(v+w)^*D_c(v+w)
 \label{eq:short-variational}
\end{equation}
proves monotonicity and concavity in $D_c$.
If the rows of $A_0$ span $H^\perp$ on the active coordinates,
\[
 Q=D_c-D_cA_0^*(A_0D_cA_0^*)^{-1}A_0D_c=R D_cR^*,
 \quad R=I-D_cA_0^*(A_0D_cA_0^*)^{-1}A_0.
\]
Differentiation gives $DQ[D_1]=RD_1R^*$. Consequently, for every
tangent $h$,
\begin{equation}
 -\tfrac12D^2Q[h,h]\succeq
 R\diag(h_i^2/c_i)R^*.\label{eq:short-hessian}
\end{equation}
The additional second derivative from the concavity in $D_c$
has the same sign.

The finite kernel of Theorem~\ref{thm:edge}, started at $z$,
has covariance $C_z$ with range in $H$, diagonal
$z_i(1-z_i)$ and $C_z\preceq D_c(z)$. By the defining maximal
property of the shorted matrix, $C_z\preceq Q(z)$. Thus
\begin{equation}
 Q(z)_{ii}\ge z_i(1-z_i).\label{eq:short-diagonal}
\end{equation}
This step uses only the feasible edge weights. No matroid
representation of $H$ is required.
Also $Q\preceq D_c\preceq I/(4\min c_i)$, which proves the
stated general choice of $\lambda$ by $Q^2\preceq\|Q\|Q$.

\subsection{Choosing the covariance}
The normalized L\"owner representation \cite[Corollary~5.1]{Hansen}
is
\begin{equation}
 f(t)=b_0t+\int_{(0,\infty)}\frac{at}{a+t}\,\nu(da),
 \qquad b_0+\nu((0,\infty))=1.\label{eq:loewner}
\end{equation}
It shows that $f$ is operator concave and analytic on
$(0,\infty)$, while $f'$ is positive, decreasing, convex and at
most one. Choose the tangent covariance
\begin{equation}
 U=Q^{1/2}f'(Q^{1/2}B^*BQ^{1/2})Q^{1/2}.
 \label{eq:chosen-U}
\end{equation}
Jensen's inequality for the scalar spectral measure at
$Q^{1/2}e_i$, followed by \eqref{eq:profile-lambda} and
\eqref{eq:short-diagonal}, gives
\[
 U_{ii}\ge Q_{ii}f'\left(\frac{\|BQe_i\|^2}{Q_{ii}}\right)
       \ge\gamma z_i(1-z_i).
\]
Since $U\preceq Q\preceq D_c$, it follows that
\begin{equation}
 U\preceq\diag\{U_{ii}/(c_i\gamma)\}.
 \label{eq:profile-cone}
\end{equation}
Thus the local matrix theorem applies at the stated weights.

Set $\Psi(z)=f(S(z))$. Operator concavity, positivity of the
Fr\'echet derivative of an operator-monotone function, and
\eqref{eq:short-hessian} give
\begin{align}
 -\tfrac12D^2\Psi[U]
 &\succeq Df(S)[BR\diag(U_{ii}/c_i)R^*B^*]\
 &\succeq\gamma Df(S)[S]
  =\gamma Sf'(S)=\gamma BUB^*.
 \label{eq:profile-drift}
\end{align}
The last identity follows by singular-value decomposition of
$BQ^{1/2}$. It is the reason for the choice \eqref{eq:chosen-U}:
the derivative paid by the potential is the physical covariance
accumulated by the process.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
 \node[draw=Teal,thick,rounded corners,fill=Pale,text width=5.5cm,
       inner sep=9pt,align=center] (state) at (0,0)
 {$Q=\short_H\diag\{z_i(1-z_i)/c_i\}$\\[5pt]
  $Q_{ii}\ge z_i(1-z_i)$};
 \node[draw=Purple,thick,rounded corners,fill=Pale,text width=5.8cm,
       inner sep=9pt,align=center] (motion) at (7,0)
 {$U=Q^{1/2}f'(Q^{1/2}B^*BQ^{1/2})Q^{1/2}$\\[5pt]
  $U\preceq\diag\{U_{ii}/(c_i\gamma)\}$};
 \node[draw=Ink,thick,rounded corners,inner sep=9pt] (budget) at (3.5,-2)
 {$\displaystyle f(BQ_tB^*)+\gamma\int_0^t BU_sB^*\,ds
       \quad\text{has nonpositive matrix drift}$};
 \draw[->,thick] (state.east)--(motion.west);
 \draw[->,thick] (state.south)--(budget.north west);
 \draw[->,thick] (motion.south)--(budget.north east);
\end{tikzpicture}
\caption{A shorted covariance respects the feasible tangent. Its
concave physical potential pays for the entire remaining quadratic
variation, while the same covariance satisfies the matrix-information
criterion. The conclusion is a covariance profile.}
\label{fig:physical-budget}
\end{figure}

\subsection{Faces, termination and conditional bounds}
On a fixed relative interior, $Q$ is positive definite on $H$.
The matrix $S$ has fixed range $B(H)$, and the Gram matrix in
\eqref{eq:chosen-U} has constant rank. Its positive spectral
calculus and its kernel projection are smooth locally, including
when $f''(0+)$ is infinite. Run the diffusion with covariance $U$
until it reaches a smaller face and restart with that tangent.
The coefficients are bounded, and standard localization gives a
continuous solution up to each face boundary.

Binary entropy has drift
\[
 -\frac12\sum_i\frac{U_{ii}}{z_i(1-z_i)}\le-\gamma m/2,
\]
where $m\ge1$ on a nontrivial face. Stop on compact subfaces and
use the nonnegative entropy as a clock. Letting the compact sets
increase proves the expected time bound in
\eqref{eq:profile-entropy-clock}; it also proves finite boundary
hitting time. There are at most $\dim F_P(x)$ face drops. Bounded
martingale convergence preserves the initial mean.

At a face change, shorting to the smaller tangent decreases $Q$.
For a possibly singular boundary value, $D_c(z_t)\succeq
(1-\varepsilon)D_c(z_{\partial})$ near the boundary on its
positive coordinates. Hence monotonicity gives
$\liminf Q_{\rm old}\succeq\short_{H_{\rm new}}D_c(z_{\partial})$.
Operator monotonicity and continuity therefore decrease $f(S)$. Equation
\eqref{eq:profile-drift} therefore says that
$\Psi(Z_t)+\gamma\int_0^t BU_sB^*ds$ is a matrix
supermartingale. At a vertex $\Psi=0$. The martingale isometry,
tested against every physical vector, proves
\eqref{eq:physical-profile}. Restarting after a stopping time
proves the conditional bound with the current point and face.
The local matrix theorem and its entropy consequence finish
Theorem~\ref{thm:profile}.

Alternatively, approximate the probability measure in
\eqref{eq:loewner} by finite mixtures of resolvents, with the
linear term represented by an atom at infinity. A subsequence
of finite vertex laws retains the mean, physical covariance and
every matrix test. This argument gives all terminal assertions
without requiring convergence of the diffusions.

\subsection{Matroid bases and an intrinsic exchange bound}
Let $P$ be a matroid base polytope and let $\Delta$ bound
$\|B(e_i-e_j)\|$ for exchanges in the initial face. Take $c_i=1/2$.
Write $D_0=\diag(z_i(1-z_i))$ and $Q_0=\short_H D_0$; then
$Q=2Q_0$. On a connected component $C$ of the face matroid,
$H$ is the zero-sum space. If $d_i=z_i(1-z_i)$ and
$s_C=\sum_{i\in C}d_i$, then
\[
 BQ_0e_i=d_i\sum_{j\in C\setminus\{i\}}
                \frac{d_j}{s_C}B(e_i-e_j),\qquad
 (Q_0)_{ii}=d_i(1-d_i/s_C).
\]
Consequently $\|BQ_0e_i\|\le\Delta(Q_0)_{ii}$ and
\[
 \frac{\|BQe_i\|^2}{Q_{ii}}
       \le2\Delta^2(Q_0)_{ii}\le\Delta^2/2.
\]
When $\Delta=0$, the physical map is constant on the face and
the finite edge law gives zero physical error. For $\Delta>0$,
take $\lambda=\Delta^2/2$. A resolvent
$f(t)=\lambda t/(\lambda+t)$ has $\gamma=1/4$, and gives
\begin{equation}
 \Cov(B(X-x))\preceq
 4\lambda S_x(\lambda I+S_x)^{-1}\preceq2\Delta^2I,
 \qquad S_x=2BQ_0(x)B^*.
 \label{eq:matroid-cap}
\end{equation}
The same law retains all matrix and quantum inequalities at
weight $1/8$, including $H(\mu_x)\ge\tfrac18\sum_i h(x_i)$.
All original tight base constraints remain fixed.

One can also keep the larger information weight $2/9$.
Write $S_0=BQ_0(x)B^*$ and choose
$f(t)=\Delta^2t/(\Delta^2+t)$, so $\gamma=4/9$. Then
\begin{equation}
 \Cov(B(X-x))\preceq
 \frac92\Delta^2 S_0(\Delta^2I+2S_0)^{-1}
 \preceq\frac94\Delta^2I,
 \qquad\text{information weight }\frac29.
 \label{eq:retained-profile}
\end{equation}
This law retains all the matrix, quantum, entropy and conditional
comparisons of Theorem~\ref{thm:profile}.

The continuous profile $f(t)=a\log(1+t/a)$ also satisfies the
hypotheses, since
\[
 a\log(1+t/a)=\int_a^\infty\frac{st}{s+t}\frac{a}{s^2}\,ds.
\]
For every binary polytope it gives
\[
 \Cov(B(X-x))\preceq(a+\lambda)\log(I+S_x/a),
 \qquad\text{information weights }\frac{c_i a}{a+\lambda}.
\]

\subsection{Coupled covariance capacities}
Parallel addition also combines a feasible covariance with a
posterior covariance on one process. For positive matrices,
$A:B=(A^{-1}+B^{-1})^{-1}$; positive regularization defines
the singular case \cite{AndersonDuffin}.

\begin{proposition}[A conditional covariance budget]\label{prop:parallel}
Let $Z$ be a continuous cube martingale with covariance density
$U$, and put $D_t=\diag(Z_i(t)(1-Z_i(t)))$.
Let $H_t$ be its current feasible-face tangent, with
$\ran U_t\subset H_t\subset\ran D_t$, and
$U_t\preceq\kappa\diag U_t$. Suppose $H_t$ decreases at finitely
many face changes. Let $T_t\succ0$ be a continuous matrix
semimartingale on the same stopped interval, with drift at most
$-U_t\,dt$. Its noise may be correlated with $Z$. For $a,b>0$, put
\[
 Q_t=\short_{H_t}\bigl((D_t/a):(T_t/b)\bigr).
\]
Then, for stopping times $\sigma\le\tau$,
\begin{equation}
 -\operatorname{drift}Q_t\succeq\frac{U_t}{a\kappa+b}\,dt,
 \qquad
 \E[(Z_\tau-Z_\sigma)(Z_\tau-Z_\sigma)^*
          \mid\mathcal F_\sigma]\preceq(a\kappa+b)Q_\sigma.
 \label{eq:parallel-budget}
\end{equation}
Every $a,b>0$ works on this same process.
\end{proposition}
\begin{proof}
On a fixed face, let $J$ embed its tangent isometrically. Then
\[
 Q=J[J^*(aD^\dagger+bT^{-1})J]^{-1}J^*,\qquad
 v^*Qv=\inf_{P_H(u+w)=P_Hv}
       \{a^{-1}u^*Du+b^{-1}w^*Tw\}.
\]
Here $D^\dagger$ inverts the active coordinates, while $T^{-1}$
is compressed from the full matrix. The variational formula
proves joint operator concavity, so it includes all correlated
quadratic-variation terms. Since the drift of $D$ is
$-\diag U$, differentiation gives
\[
 -\operatorname{drift}Q\succeq
 aQD^\dagger\diag U D^\dagger Q+bQT^{-1}UT^{-1}Q.
\]
Set $R=aQD^\dagger$ and $S=bQT^{-1}$. The inverse formula
gives $(R+S)|_H=I_H$. Weighted Cauchy--Schwarz and
$U\preceq\kappa\diag U$ imply
\[
 U\preceq(a\kappa+b)
 \left\{\frac{RUR^*}{a\kappa}+\frac{SUS^*}{b}\right\}
 \preceq(a\kappa+b)
 \left\{\frac{R\diag U R^*}{a}+\frac{SUS^*}{b}\right\}.
\]
This proves the drift bound. Fixed coordinates have zero
quadratic variation; regularization and restriction to the next
tangent preserve the inequality. Thus
$Q+\int U/(a\kappa+b)$ is a nonnegative matrix local
supermartingale. Conditional localization, Fatou and the
martingale isometry prove the stopping-time assertion.
\end{proof}

For a physical map $B$, set $S_t=BQ_tB^*$.
Operator concavity and monotonicity give
$-\operatorname{drift}f(S_t)\succeq
Df(S_t)[BU_tB^*]dt/(a\kappa+b)$.
For $f(s)=\ell s/(\ell+s)$ this is
\begin{equation}
 \E\left[\int_\sigma^\tau
 \ell^2(\ell I+S_t)^{-1}BU_tB^*(\ell I+S_t)^{-1}dt
 \,\middle|\,\mathcal F_\sigma\right]
 \preceq(a\kappa+b)\ell S_\sigma(\ell I+S_\sigma)^{-1}.
 \label{eq:filtered-budget}
\end{equation}
Hence the adapted stochastic integral
$\int\ell(\ell I+S_t)^{-1}B\,dZ_t$ has a conditional
covariance bound across all face changes. A posterior with
$d\Sigma_t=\text{martingale part}-\varepsilon^2U_tdt$
fits the proposition through $T_t=\Sigma_t/\varepsilon^2$.
For a singular posterior use $T_t=\Sigma_t/\varepsilon^2+\delta I$
and let $\delta\downarrow0$ after stopping and localization.

\section{Physical profiles for finite-alphabet observations}
\label{sec:categorical-profile}

The physical construction extends to the observations of
\eqref{eq:observations}. The physical affine map is assumed to factor
through their combined map: its error is
$B(p(v)-p(x))$ for a linear map $B$ to a real Hilbert space.
The observations need not distinguish the original vertices.
Fix positive admissible weights $c_j$ and the initial minimal face
$F_0=F_P(x)$. On a face $F\subseteq F_0$, write
\[
 H_F=\spanlin(p(F)-p(F)),\qquad
 C_j(z)=\diag z_j-z_jz_j^*,\qquad
 D(z)=\operatorname{blockdiag}_j(C_j(z)/c_j),
\]
and put
\begin{equation}
 Q_F(z)=\short_{H_F}D(z),\qquad S_F(z)=BQ_F(z)B^*.
 \label{eq:categorical-short}
\end{equation}
Inactive labels and constant simplex directions are deleted.
Suppose $\lambda>0$ satisfies, at every relative-interior point
of every relevant face,
\begin{equation}
 (Q_FB^*BQ_F)_{jj}\preceq\lambda(Q_F)_{jj}.
 \label{eq:categorical-lambda}
\end{equation}
One may always take $\lambda=\|B\|^2/(2\min_jc_j)$.
Indeed $\|C_j(z)\|\le1/2$, $Q_F\preceq D$, and
$Q_F^2\preceq\|Q_F\|Q_F$. This bound has no alphabet-cardinality
factor.

\begin{jointtheorem}[Categorical physical profiles and concentration]
\label{thm:categorical-profile}
Let $f$ be nonnegative and operator monotone, with $f(0)=0$ and
$f'(0+)=1$, and set $\gamma=f'(\lambda)>0$.
There is a vertex law $V$ on the original polytope such that
$\E V=x$, $V\in F_0$, and
\begin{equation}
 \Cov(B(p(V)-p(x)))\preceq
 R_x:=\gamma^{-1}f(S_{F_0}(p(x))).
 \label{eq:categorical-profile}
\end{equation}
The same law satisfies \eqref{eq:matrix-bl} and
\eqref{eq:quantum-bl} at weights $c_j\gamma$. In particular,
\[
 H(V)\ge\gamma\sum_jc_jH(p_j(x)),\qquad
 \gamma\sum_jc_jI(Y_j:Q)\le I(V:Q).
\]
All these comparisons, and the remaining physical covariance
bound, hold conditionally after every stopping time of its
continuous construction.

If $f$ is bounded, set
\[
 \Gamma=\frac{f(\infty)}{\gamma}P_{B(H_{F_0})}.
\]
For every $\theta$ with $\theta^*\Gamma\theta<1$,
\begin{equation}
 \log\E e^{\langle\theta,B(p(V)-p(x))\rangle}
 \le
 \frac{\theta^*R_x\theta}
      {2(1-\sqrt{\theta^*\Gamma\theta})}.
 \label{eq:categorical-bernstein}
\end{equation}
The conditional version uses the current covariance profile.
Every matrix size, matrix test, quantum encoding and physical
direction uses this one law. The observations, weights, physical
map and profile are chosen before constructing it.
\end{jointtheorem}

\subsection{Block lower bounds and resolvent compression}
The finite kernel of Theorem~\ref{thm:edge}, started at the current
point, has observation covariance $C$ with
\[
 \ran C\subseteq H_F,\qquad C\preceq D,\qquad C_{jj}=C_j(z).
\]
The last equality holds because each terminal block is one-hot.
The maximal property of shorting gives
\begin{equation}
 Q_{jj}\succeq C_j(z).
 \label{eq:categorical-block-lower}
\end{equation}
This argument does not require injective observations.

On a fixed face, write $Q=RDR^*$ as in
\eqref{eq:short-variational}. Its derivative is $DQ[D_1]=RD_1R^*$.
Since
$-\frac12D^2D[h,h]=\operatorname{blockdiag}_j(h_jh_j^*/c_j)$,
concavity of shorting gives
\begin{equation}
 -\tfrac12D^2Q[h,h]\succeq
 R\operatorname{blockdiag}_j(h_jh_j^*/c_j)R^*.
 \label{eq:categorical-hessian}
\end{equation}
Set
\[
 T=Q^{1/2}B^*BQ^{1/2},\qquad
 U=Q^{1/2}f'(T)Q^{1/2}.
\]
For a block $j$, let $E_j$ be its coordinate embedding and restrict
inverses to the support of $Q_{jj}$. The map
$V_j=Q^{1/2}E_jQ_{jj}^{-1/2}$ is an isometry and
$V_j^*TV_j\preceq\lambda I$. Inverse compression and the Schwarz
inequality for compression yield, for $a>0$,
\begin{align*}
 V_j^*(aI+T)^{-1}V_j
 &\succeq(aI+V_j^*TV_j)^{-1}\succeq(a+\lambda)^{-1}I,\\
 V_j^*(aI+T)^{-2}V_j
 &\succeq\bigl(V_j^*(aI+T)^{-1}V_j\bigr)^2
       \succeq(a+\lambda)^{-2}I.
\end{align*}
The final squaring uses a scalar lower bound. Integrating this
inequality in \eqref{eq:loewner} proves
\begin{equation}
 U_{jj}\succeq f'(\lambda)Q_{jj}\succeq\gamma C_j(z).
 \label{eq:categorical-U-lower}
\end{equation}
This is a block replacement for scalar Jensen; it does not require
$f'$ to be operator convex. Since $0<f'\le1$,
\[
 U\preceq Q\preceq D
 \preceq\operatorname{blockdiag}_j(U_{jj}/(c_j\gamma)).
\]
Theorem~\ref{thm:local} therefore gives every matrix comparison at
weights $c_j\gamma$.

\subsection{Physical drift, face changes and termination}
Put $\Psi=f(S)$. Operator concavity, positivity of $Df(S)$,
\eqref{eq:categorical-hessian} and
\eqref{eq:categorical-U-lower} give
\begin{align}
 -\tfrac12D^2\Psi[U]
 &\succeq Df(S)\left[
 BR\operatorname{blockdiag}_j(U_{jj}/c_j)R^*B^*\right]\notag\\
 &\succeq\gamma Df(S)[S]
   =\gamma Sf'(S)=\gamma BUB^*.
 \label{eq:categorical-drift}
\end{align}
The last identity follows from a singular-value decomposition of
$BQ^{1/2}$.

Suppose first that $p$ is injective on the affine hull of the
current face. Work on its observation image and lift by the affine
inverse. On a fixed relative interior $Q$ is positive on $H_F$,
and $T$ has constant rank. The covariance $U$ is bounded and
locally smooth, so localization constructs the diffusion until a
smaller face is reached. Restart with that face.

The categorical entropy
$\mathcal H(z)=-\sum_{j,a}z_{j,a}\log z_{j,a}$ has drift
\[
 -\frac12\sum_{j,a}\frac{U_{ja,ja}}{z_{j,a}}
 \le-\frac{\gamma}{2}\sum_j(s_j-1),
\]
where $s_j$ counts active labels. The last sum is positive on
every nontrivial observation face. Stopping on compact subfaces,
using $\mathcal H\ge0$, and taking limits gives finite boundary
hitting and a total expected observation-diffusion clock at most
$2\mathcal H(p(x))/\gamma$. There are at most $\dim F_0$ face drops.

At a boundary $z_b$, eventually
$C_j(z)\succeq(1-\epsilon)C_j(z_b)$ for every fixed $\epsilon>0$.
Indeed $z_j=(1-\epsilon)z_{b,j}+\epsilon r_j$ for a probability
vector $r_j$, and covariance under a mixture has an additional
positive term. Monotonicity of shorting and restriction to the
smaller tangent give a lower limiting old $Q$ at least the new
$Q$. Thus $f(S)$ cannot jump upward. It follows from
\eqref{eq:categorical-drift} that
\[
 f(S(Z_t))+\gamma\int_0^t BU_sB^*\,ds
\]
is a matrix supermartingale through all face phases.
At a vertex $Q=0$. Conditional optional stopping and the
martingale isometry give \eqref{eq:categorical-profile} and
its remaining-covariance version. The local matrix criterion and
Theorem~\ref{thm:quantum} give the information conclusions.

\subsection{Noninjective observations preserve the original mean}
In the fibre $F_0\cap\{y:p(y)=p(x)\}$, perform a continuous
mean-preserving finite face walk to a fibre vertex $y$.
Successive Brownian exits along fibre lines realize such a walk.
Every observation and the physical feature stay constant.
If $F_y$ is the minimal original face at $y$, then
$\ker p\cap\spanlin(F_y-F_y)=\{0\}$: otherwise
$y\pm\epsilon h$ would contradict fibre extremality.

Run the preceding diffusion on $p(F_y)$ and lift by its affine
inverse. Its terminal point is an original vertex, and its
conditional original mean is $y$. Averaging yields $\E V=x$.
Since $H_{F_y}\subseteq H_{F_0}$, shorting and operator monotonicity
give the common initial bound in \eqref{eq:categorical-profile}.
All branches have the same initial probabilities $p(x)$, so their
matrix comparisons average to the required inequality.
The quantum register in \eqref{eq:quantum-bl} remains the original
vertex register, even if several vertices have identical labels.

During the fibre phase the physical process is constant. Its
remaining covariance bound holds because every later observation
tangent is smaller. During the image diffusion that bound holds
by restart. Thus it holds at every stopping time of the continuous
physical process. Corollary~\ref{cor:profile-bernstein} below proves
\eqref{eq:categorical-bernstein} and completes the theorem.

\section{Physical concentration on the same information law}
\label{sec:physical-bernstein}

The conditional covariance profiles have a stronger consequence
than second moments. The analytic input is the sharp
John--Nirenberg Bellman function of Slavin and Vasyunin
\cite[Theorems~1c--2c and (3.5)]{SlavinVasyunin}. We give its
martingale proof with the initial variance retained.

\begin{lemma}[Conditional exponential moments]
\label{lem:profile-bmo}
Let $M$ be a real continuous square-integrable martingale with
$M_0=0$ and terminal value $M_\infty$. Suppose, after every stopping
time $\tau$,
\[
 C_\tau=\E[(M_\infty-M_\tau)^2\mid\mathcal F_\tau]\le b^2.
\]
Put $v=\E M_\infty^2$. For $|t|b<1$,
\begin{equation}
 \E e^{tM_\infty}
 \le\frac{1-|t|\sqrt{b^2-v}}{1-|t|b}
       e^{|t|\sqrt{b^2-v}-|t|b}
 \le\exp\left(\frac{t^2v}{2(1-|t|b)}\right).
 \label{eq:profile-bmo}
\end{equation}
The conditional assertion uses $C_\tau$ in place of $v$ and
$M_\infty-M_\tau$ in place of $M_\infty$.
A known upper variance bound $v_0\le b^2$ may replace $v$.
Zero-variance cases have zero correction.
\end{lemma}
\begin{proof}
The case $t=0$ is immediate, so assume $t\ne0$.
Let $L_s=\E[M_\infty^2\mid\mathcal F_s]$ and
$C_s=L_s-M_s^2$. Then $0\le C_s\le b^2$ and
$dC=dN-d\langle M\rangle$, with $N$ locally square integrable
after localization. It may have jumps.
Fix $B>b$ with $|t|B<1$ and define
\[
 r(c)=|t|\sqrt{B^2-c},\qquad
 g(c)=\frac{1-r(c)}{1-|t|B}e^{r(c)-|t|B}
 \quad(0\le c\le b^2).
\]
The function is positive and smooth, $g(0)=1$, and
\[
 g'=\frac{t^2g}{2(1-r)}>0,\qquad
 g''=-\frac{t^4g}{4r(1-r)}<0,\qquad
 (t^2g-2g')g''=t^2(g')^2.
\]
Hence
\[
 \begin{pmatrix}t^2g-2g'&tg'\\tg'&g''\end{pmatrix}\preceq0.
\]
It\^o's formula shows that the continuous drift of
$e^{tM_s}g(C_s)$ is nonpositive, by pairing this matrix with the
positive covariance matrix of the continuous parts of $(M,N)$.
Concavity of $g$ makes every jump correction nonpositive.
The positive local supermartingale is a supermartingale.
Stopping when $M$ and the quadratic variations are bounded
justifies the calculation; conditional Fatou removes these stops.
No exponential-martingale uniform integrability is assumed.

As $s\to\infty$, $M_s\to M_\infty$ and $L_s\to M_\infty^2$,
so $C_s\to0$. Fatou and concavity of $g$ give
\[
 \E e^{tM_\infty}\le\E g(C_0)
       \le g(\E C_0)=g(v).
\]
This also handles a nontrivial initial sigma-field. Let $B\downarrow b$.
Finally,
\[
 \frac{d}{dc}\log g(c)
 =\frac{t^2}{2(1-|t|\sqrt{b^2-c})}
 \le\frac{t^2}{2(1-|t|b)}.
\]
Integration gives the second bound. Restarting proves the
conditional statement.
\end{proof}

The hypothesis bounds
$\E[\langle M\rangle_\infty-\langle M\rangle_\tau
\mid\mathcal F_\tau]$, rather than the future quadratic variation
pathwise. Its exponential-moment interval is sharp when $v>0$. Brownian
motion stopped at a drawdown $b$, with initial virtual drawdown
$d=\sqrt{b^2-v}$, has terminal value
$d-b+Y$, where $Y=0$ with probability $d/b$ and otherwise is
exponential of mean $b$. The conditional remaining variance is
$b^2-d_s^2\le b^2$, and its positive moment-generating function is
$(1-td)e^{td-tb}/(1-tb)$. Brownian hitting probabilities and the
strong Markov property give this distribution. It attains the
first bound in \eqref{eq:profile-bmo} and diverges at $t=1/b$.
This establishes sharpness of the analytic hypothesis, without
asserting optimal tails for the particular rounding diffusion.

\begin{corollary}[Physical Bernstein profiles]
\label{cor:profile-bernstein}
Let a continuous Hilbert-space martingale $Y_t$ converge in $L^2$
to $Y_\infty$ and satisfy $Y_0=0$
and, after every stopping time,
\[
 \E[(Y_\infty-Y_\tau)(Y_\infty-Y_\tau)^*
       \mid\mathcal F_\tau]\preceq R_\tau\preceq\Gamma,
\]
where $\Gamma$ and $R_0$ are deterministic. Then
\begin{equation}
 \log\E e^{\langle\theta,Y_\infty\rangle}
 \le\frac{\theta^*R_0\theta}
           {2(1-\sqrt{\theta^*\Gamma\theta})},
 \qquad \theta^*\Gamma\theta<1.
 \label{eq:physical-bernstein}
\end{equation}
The conditional version uses $R_\tau$.
For $v_u=u^*R_0u$ and $b_u=\sqrt{u^*\Gamma u}$,
\begin{align}
 \PP\{|\langle u,Y_\infty\rangle|
       >\sqrt{2v_ut}+b_ut\}&\le2e^{-t},\label{eq:physical-tail}\\
 \PP\{|\langle u,Y_\infty\rangle|\ge s\}
 &\le2\exp\left(-\frac{s^2}{2(v_u+b_us)}\right).
 \notag
\end{align}
Here $t,s>0$. Singular profiles are permitted; when
$v_u+b_us=0$, the second right-hand side is interpreted as zero.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:profile-bmo} to the scalar martingale
$\langle u,Y_t\rangle$. Exponential Markov optimization gives the
tails. No inverse of a covariance matrix is needed. A direction
with zero actual variance has zero terminal correction.
\end{proof}

For the binary law of Theorem~\ref{thm:profile} and the categorical
law of Theorem~\ref{thm:categorical-profile}, the required remaining
profile is $R_\tau=\gamma^{-1}f(S(Z_\tau))$. If $f$ is bounded,
one may take
$\Gamma=(f(\infty)/\gamma)P_{B(H_0)}$. Every matrix and quantum test
remains on the same law. An unbounded profile can use any finite
deterministic envelope for its remaining profiles.

For matroids and $a=\lambda=\Delta^2/2$, this gives information
weight $1/8$, initial profile
$4\lambda S_x(\lambda I+S_x)^{-1}$, and Bernstein scale
$\sqrt2\,\Delta$. At information weight $2/9$, the retained
profile \eqref{eq:retained-profile} has Bernstein scale
$3\Delta/2$.

\begin{corollary}[Finite physical objectives]
\label{cor:physical-maxima}
For directions $u_1,\ldots,u_N$ chosen after the law, put
$v_j=u_j^*R_0u_j$, $b_j=\sqrt{u_j^*\Gamma u_j}$,
$v_*=\max_jv_j$ and $b_*=\max_jb_j$.
With probability at least $1-\delta$, every $j$ satisfies
\[
 |\langle u_j,Y_\infty\rangle|
 \le\sqrt{2v_j\log(2N/\delta)}+b_j\log(2N/\delta).
\]
Moreover the convex objective obeys
\begin{equation}
 \E\max_{j\le N}|\langle u_j,Y_\infty\rangle|
 \le\sqrt{2v_*\log(2N)}+b_*\log(2N).
 \label{eq:physical-maxima}
\end{equation}
\end{corollary}
\begin{proof}
The confidence bound is a union bound in
\eqref{eq:physical-tail}. For the expectation, sum the $2N$ signed
exponentials and minimize
$\log(2N)/t+v_*t/(2(1-b_*t))$.
Taking $t=s/(1+b_*s)$ with
$s=\sqrt{2\log(2N)/v_*}$ gives the assertion; zero-variance cases
follow directly.
\end{proof}
Second moments alone give a union-bound confidence cost
proportional to $\sqrt{N/\delta}$. The new bound depends on
$\sqrt{\log(2N/\delta)}$ and $\log(2N/\delta)$, with the initial
physical profile and all information comparisons retained.

\section{The optimal covariance--information tradeoff}
\label{sec:covariance-information}

\subsection{Upper bound and exact profile optimization}
For a matroid, write
\[
 Q(z)=2\short_{H_z}\diag(z_i(1-z_i)),\qquad S(z)=BQ(z)B^*.
\]
The exchange estimate gives $\lambda=\Delta^2/2$.
For $f_a(t)=at/(a+t)$, set
\begin{equation}
 \gamma=\left(\frac a{a+\lambda}\right)^2,\qquad
 R_x=\frac a\gamma S(x)(aI+S(x))^{-1},\qquad
 \beta=\frac a\gamma=\frac{(a+\lambda)^2}{a}.
 \label{eq:frontier-resolvent}
\end{equation}
The law has physical covariance at most $R_x\preceq\beta I$,
all matrix and quantum comparisons at coordinate weight $\gamma/2$,
and the Bernstein bounds with this initial profile and cap.

If $0\le\eta\le1/4$, choose $a=\lambda$. Then
$\gamma=1/4$ and $\beta=4\lambda=2\Delta^2$.
The local covariance criterion also retains every smaller
weight $\eta/2$. If $1/4\le\eta<1$, choose
\[
 a=\frac{\lambda\sqrt\eta}{1-\sqrt\eta},\qquad
 \gamma=\eta,\qquad
 \beta=\frac{\lambda}{\sqrt\eta(1-\sqrt\eta)}
 =\frac{\Delta^2}{2(1-\eta)}
                 \left(1+\frac1{\sqrt\eta}\right)
 \le\frac{3\Delta^2}{2(1-\eta)}.
\]
This proves the upper bound in
Theorem~\ref{thm:covariance-information}. A zero physical tangent
has zero error. At $\eta=0$, apply the sharp half-edge shape theorem
\cite[Theorem~A, proved in Section~2]{ErcanBinary}.
For $\Sigma=(\Delta^2/4)I$, every physical edge $d$ satisfies
$(Bd)(Bd)^*\preceq4\Sigma$. The theorem gives a prescribed-mean
law with covariance at most $\Sigma$. A single edge of physical
length $\Delta$ at its midpoint forces variance $\Delta^2/4$,
proving the exact endpoint.

\begin{proposition}[Optimal uniform profile cap]
\label{prop:uniform-profile-frontier}
Fix $\lambda>0$. Among bounded normalized nonnegative
operator-monotone profiles with $f'(\lambda)\ge\eta$, the smallest
certified cap $f(\infty)/f'(\lambda)$ is
\begin{equation}
 \begin{cases}
 4\lambda,&0\le\eta\le1/4,\\[2pt]
 \lambda/(\sqrt\eta(1-\sqrt\eta)),&1/4\le\eta<1.
 \end{cases}
 \label{eq:uniform-profile-frontier}
\end{equation}
The single resolvents just displayed attain it.
\end{proposition}
\begin{proof}
In the bounded normalized Loewner representation,
$f(t)=\int at/(a+t)\,\nu(da)$ with $\nu$ a probability and
$\int a\,d\nu<\infty$. Put $q=(a/(a+\lambda))^2$ and
$k(q)=\sqrt q/(1-\sqrt q)$.
Then $\gamma=f'(\lambda)=\E q$ and
$f(\infty)=\lambda\E k(q)$.
The convex function
\[
 \ell(q)=
 \begin{cases}4q,&q\le1/4,\\k(q),&q\ge1/4\end{cases}
\]
lies below $k$: the inequality $k(q)\ge4q$ is
$(2\sqrt q-1)^2\ge0$, the values and derivatives match at $1/4$,
and
$k''(q)=(3\sqrt q-1)/(4q^{3/2}(1-\sqrt q)^3)>0$
thereafter. Jensen gives
$f(\infty)/\gamma\ge\lambda\ell(\gamma)/\gamma$.
This equals $4\lambda$ below $1/4$ and increases thereafter.
Minimize over $\gamma\ge\eta$ and use the stated point masses.
\end{proof}
This is exact optimization of the cap proved by the profile
method. The next lower bound concerns every admissible rounding
law, with no profile assumption.

\subsection{Entropy forces the reciprocal-slack cost}
Take the direct sum of $n$ rank-one matroids on pairs. Write its
bases as
\[
 Z=(X_1,1-X_1,\ldots,X_n,1-X_n),\quad X\in\{0,1\}^n,
\]
prescribe every marginal to be $1/2$, and take the scalar
physical feature $B(Z)=\sum_iX_i$. Its exchange diameter is one.
If the law retains coordinate information weight $\eta/2$, then
\begin{equation}
 H(X)=H(Z)\ge\eta n\log2.
 \label{eq:frontier-entropy}
\end{equation}
Let $S=\sum_iX_i$, $v=\operatorname{Var}S$, $\delta=1-\eta$,
and take $n=2m$. Conditional counting gives
\[
 H(X)\le H(S)+\log\binom{2m}{m}.
\]
If $U$ is independent uniform noise on an interval of length one,
then $h(S+U)=H(S)$ and $\operatorname{Var}(S+U)=v+1/12$.
Nonnegative relative entropy to the Gaussian of this variance
gives $H(S)\le\frac12\log(2\pi e(v+1/12))$.
Finally,
\[
 \frac{\binom{2m}{m}}{4^m}
 =\prod_{j=1}^m(1-1/(2j))
 \le e^{-\frac12\sum_{j=1}^m1/j}\le(m+1)^{-1/2}.
\]
Together these yield
\begin{equation}
 v+\frac1{12}\ge\frac{m+1}{2\pi e}\,2^{-4\delta m}.
 \label{eq:frontier-entropy-variance}
\end{equation}
For $0<\delta\le1/(8\pi e)$ choose
$m=\lfloor1/(4\delta)\rfloor$. Then
$2^{-4\delta m}\ge1/2$ and $m+1>1/(4\delta)$, so
\[
 v\ge\frac1{16\pi e\delta}-\frac1{12}
       \ge\frac1{32\pi e\delta}.
\]
For $\delta\ge1/(8\pi e)$, a single pair at its midpoint has
forced variance $1/4\ge1/(32\pi e\delta)$.
This proves the lower bound in
Theorem~\ref{thm:covariance-information}.

At $\eta=1$, \eqref{eq:frontier-entropy} forces the uniform
product law on the $n$ bits. Its physical variance is $n/4$,
so the universal cap is infinite. Thus the lower bound uses only
Shannon entropy, while the upper law retains every noncommuting
matrix and quantum test. It establishes the same reciprocal-slack
order for these stronger requirements.

\subsection{Sharp scalar physical guarantees on one finite law}

\begin{jointtheorem}[Sharp scalar physical scales with information]
\label{thm:scalar-physical}
Let $x$ belong to a matroid base polytope, let $F$ be its minimal
face, and let $b$ be a scalar linear physical feature of exchange
diameter $\Delta$. There is a vertex law $X$ in $F$, of mean $x$,
such that, for $Y=b(X-x)$,
\begin{equation}
 |Y|\le\Delta,\qquad
 \E e^{tY}\le e^{t^2\Delta^2/8}\quad(t\in\R),\qquad
 Y\cx N(0,\pi\Delta^2/8).
 \label{eq:scalar-sharp-joint}
\end{equation}
The same law satisfies every matrix and quantum comparison at
uniform binary coordinate weight $1/4$, and at every smaller
uniform weight. A finite mean-preserving sampler uses at most
$\dim F$ binary choices on each path. All three constants in
\eqref{eq:scalar-sharp-joint} are optimal uniformly over prescribed
means, including under the information requirement.
\end{jointtheorem}
\begin{proof}
Intersect the face with the physical fibre,
\[
 Q=F\cap\{z:bz=bx\}.
\]
Every matroid face $G$ has at most $2\dim G$ varying coordinates:
its tangent is the direct sum of zero-sum spaces on its nonsingleton
matroid components, and a component of size $k\ge2$ contributes
$k$ varying coordinates and dimension $k-1$.

Let $z$ lie in the relative interior of an edge of $Q$, and let
$G$ be its minimal original face. Locally at $z$, the fibre has
tangent $H_G\cap\ker b$. Hence
$\dim G-\rank(b|_{H_G})=1$, which implies $\dim G\le2$.
Every edge direction of $Q$ therefore changes at most four
original coordinates. At a vertex $y$ of $Q$ the same argument
gives $\dim F_P(y)\le1$.

Starting from $x$, use the finite edge-direction walk inside $Q$:
at a nonvertex choose an edge direction of its current minimal
$Q$-face and move to the two maximal endpoints of the line through
the current point, with mean-preserving probabilities. Each move
changes at most four coordinates. The weighted Lieb concavity
from Section~\ref{sec:finite} shows that every matrix potential
at coordinate weight $1/4$ decreases conditionally, since the
changed weights sum to at most one. This statement holds for all
matrix sizes and tests on the same walk. It also holds at every
smaller uniform weight.

The walk ends at a fibre vertex $y$. Its minimal original face
is a vertex or an edge. In the latter case, finish with the unique
mean-$y$ law on the two endpoints. This last move changes two
coordinates, so it preserves the same information comparisons.
Quantum entropy follows from Theorem~\ref{thm:quantum}.
Throughout the first phase $by=bx$. Conditionally on $y$, the
final scalar error is centered and has support in an interval of
length at most $\Delta$. It therefore has absolute value at most
$\Delta$. For its logarithmic moment function, the second
derivative is a tilted variance, at most $\Delta^2/4$; integrating
twice from zero proves the exponential bound. The diameter
comparison \cite[Section~3, theorem ``Diameter comparison'']{ErcanBinary}
gives the stated Gaussian convex order conditionally on $y$.
Averaging preserves each bound with the same centered comparator.

If $b$ is nonconstant on $F$, then $\dim Q=\dim F-1$; the
fibre walk uses at most this many choices and its completion at
most one more. If $b$ is constant on $F$, then $Q=F$ and no
completion is required. Thus the asserted finite bound holds.

A single edge with its midpoint prescribed forces a symmetric
two-point law of variance $\Delta^2/4$, proving the subgaussian
lower bound. Its absolute first moment is $\Delta/2$, while
$\E|N(0,v)|=\sqrt{2v/\pi}$, forcing Gaussian convex-order
variance at least $\pi\Delta^2/8$. Finally, prescribe a point
at fraction $p>0$ along the same edge. One forced outcome has
physical error $(1-p)\Delta$; letting $p\downarrow0$ proves the
uniform sharpness of the hard radius. These edge laws satisfy
the information requirement by the weighted edge criterion.
\end{proof}

Let $\mathfrak V_1(\eta)$ denote the covariance frontier with the
physical space restricted to $\R$. Define $\mathfrak S_1(\eta)$
and $\mathfrak G_1(\eta)$ by replacing the variance in that
definition by the least subgaussian variance proxy and the least
Gaussian convex-order variance, respectively. Thus the law is
still optimized within $\mathcal M_\eta(P,x)$, and the supremum
still includes every matroid, prescribed mean and scalar feature
of exchange diameter at most one. The theorem proves the exact
values
\begin{equation}
 \mathfrak V_1(\eta)=\mathfrak S_1(\eta)=\frac14,
 \qquad \mathfrak G_1(\eta)=\frac\pi8
 \qquad(0\le\eta\le1/2).
 \label{eq:scalar-flat-frontier}
\end{equation}
These equalities do not assert that $[0,1/2]$ is the maximal
interval on which the frontiers have these values.

\Needspace{15\baselineskip}
\subsection{Full Gaussian comparison in physical rank $d$}

\begin{theorem}[Gaussian comparison with exact matrix information]
\label{thm:rank-gaussian}
Let $F=F_P(x)$ be a matroid base face with $m$ varying coordinates,
let $H=\spanlin(F-F)$, and let $B$ have physical rank
$d=\rank(B|_H)\ge1$ and exchange diameter $\Delta$. For
$0<\eta<1$, set $\delta=1-\eta$ and
$r=\min\{m,\lfloor2d/\delta\rfloor\}$. There is one law
$\mu\in\mathcal M_\eta(P,x)$, supported on the vertices of $F$,
such that
\begin{equation}
 B(X-x)\cx N\left(0,\frac{\pi r\Delta^2}{12}P_{B(H)}\right)
 \cx N\left(0,\frac{\pi d\Delta^2}{6\delta}P_{B(H)}\right).
 \label{eq:rank-gaussian}
\end{equation}
Every matrix and quantum comparison at coordinate weight
$\eta/2$ holds on this same law. If $d=0$, a standard base edge
walk gives these comparisons and physical error zero.
\end{theorem}
\begin{proof}
For each face $G\subseteq F$ with $s>2d/\delta$ varying
coordinates, work on those coordinates and choose a constant
covariance in $H_G\cap\ker B$. The component dimension formula
used above gives
\[
 \dim(H_G\cap\ker B)\ge s/2-d.
\]
Put $\kappa=2/\eta$ and
$\zeta_G=(\delta/2-d/s)/2>0$. Then
$1/\kappa+\zeta_G\le1/2-d/s$.
The subspace covariance theorem
\cite[Theorem~2.5]{Bansal} supplies a positive semidefinite matrix
$U_G$ such that
\begin{equation}
 \ran U_G\subseteq H_G\cap\ker B,\quad
 (U_G)_{ii}\le1,\quad
 \tr U_G\ge\zeta_Gs>0,\quad
 U_G\preceq\frac2\eta\diag U_G.
 \label{eq:rank-fibre-cone}
\end{equation}
Choose one such matrix for each of the finitely many faces.

From the current point $z\in\operatorname{relint}G$, run
Brownian motion with constant covariance $U_G$ to its first
relative-boundary hit $\tau$. Its stopped paths stay in the
bounded face, and the martingale isometry gives
\[
 (\tr U_G)\E(\tau\wedge T)
 =\E\|Z_{\tau\wedge T}-z\|^2\le\operatorname{diam}(G)^2.
\]
Thus $\E\tau<\infty$, and optional stopping preserves the
conditional mean. The physical feature remains exactly $Bx$.
The covariance cone \eqref{eq:rank-fibre-cone} and
Theorem~\ref{thm:local} make every matrix potential at coordinate
weight $\eta/2$ a supermartingale. Its boundedness on the compact
polytope justifies optional stopping without any approximation
defect. Restart on the new minimal face. Each restart strictly
decreases face dimension. This phase therefore reaches a face
$G$ with at most $r$ varying coordinates, after finitely many
face drops and with finite expected total clock.

For completion from its random point $z$, use the explicit base
sampler of \cite[Section~10, theorem ``Explicit Gaussian covariance
on every integral base'']{ErcanBinary}. It gives mean $z$ and
coefficient convex order $N(0,(\pi/3)P_{H_G})$. Its finite
approximations consist solely of mean-preserving moves in
two-coordinate exchange directions. Weighted Lieb concavity
therefore preserves all matrix tests at every uniform coordinate
weight at most $1/2$, including the required $\eta/2$.

For completeness, these completions can be selected measurably
at the random point $z$. For any fixed positive variance slack,
use the finite residual-and-dyadic sampler in the cited proof,
with its number of dyadic levels chosen uniformly using $m$.
Choose minimizers and exchange partners lexicographically. All
floors, finite minima, endpoint probabilities and finite choices
are Borel functions of $z$. Thus it defines a probability kernel,
with coefficient covariance comparator at most
$(1+\epsilon)(\pi/3)P_{H_G}$ and exact information comparisons.
Compose with the Brownian phase, then let $\epsilon\downarrow0$
along a convergent subsequence of laws on the fixed finite vertex
set. Matrix tests and means pass to the limit. Convex order passes
first for polyhedral convex functions of linear growth; a finite
maximum of supporting affine functions at the terminal images
then gives every finite convex test.

It remains to bound the physical completion covariance. For a
unit vector $u\in B(H)$, write $b_i=\langle u,Be_i\rangle$.
On each varying matroid component $C$ of $G$, the range of the
$b_i$ is at most $\Delta$, and $P_{H_G}$ subtracts their
component average $\bar b_C$. The scalar variance bound gives
\[
 u^*BP_{H_G}B^*u
 =\sum_C\sum_{i\in C}(b_i-\bar b_C)^2
 \le\frac{s\Delta^2}{4}\le\frac{r\Delta^2}{4}.
\]
Consequently every conditional completion has the first fixed
Gaussian comparator in \eqref{eq:rank-gaussian}. Since $Bz=Bx$
throughout the first phase, all these conditional comparisons
have the same physical center. Averaging proves the first
comparison. Adding an independent Gaussian proves the second.
The matrix-to-quantum implication completes the proof.
\end{proof}

Combining the scalar case $d=1$ with
\eqref{eq:scalar-flat-frontier} and the entropy obstruction
\eqref{eq:frontier-entropy-variance} gives, for $0\le\eta<1$,
\begin{equation}
 \frac1{32\pi e(1-\eta)}
 \le\mathfrak S_1(\eta)\le\mathfrak G_1(\eta)
 \le\frac\pi{6(1-\eta)},
 \qquad
 \mathfrak S_1(1)=\mathfrak G_1(1)=+\infty.
 \label{eq:scalar-gaussian-frontier}
\end{equation}
The same entropy lower bound applies to $\mathfrak V_1$.
Thus the scalar Gaussian and subgaussian information frontiers
have the optimal reciprocal-slack order, and their initial
interval has the exact distinct values in
\eqref{eq:scalar-flat-frontier}.

\subsection{Physical shapes and the remaining Gaussian question}
If every physical half-edge is contained in an ellipsoid
$\Sigma^{1/2}B_2$, whiten on $\ran\Sigma$. The exchange diameter
is at most two. For every $\eta<1$, one law therefore has
coordinate matrix and quantum weight $\eta/2$ and
\[
 \Cov(B(X-x))\preceq\frac8{1-\eta}\Sigma,
\]
with the corresponding initial resolvent profile and Bernstein
ellipsoid. Kernel directions vanish. The reciprocal-slack order
is necessary even for scalar physical shapes.

Theorem~\ref{thm:rank-gaussian} further gives Gaussian convex order
with covariance $2\pi d\Sigma/[3(1-\eta)]$, where
$d=\rank(B|_H)$ after whitening. The scalar case has the sharper
exact range in Theorem~\ref{thm:scalar-physical}.
Theorem~\ref{thm:all-matroid-joint-gaussian} below gives a
rank-independent complete-information law for $0<\eta<1/2$,
while Theorem~\ref{thm:all-matroid-scalar-gaussian-frontier}
proves the full scalar-information frontier.
The remaining complete-information target is a rank-independent
Gaussian comparator of variance order $\Sigma/(1-\eta)$,
with a universal constant, throughout $0<\eta<1$ at
coordinate weight $\eta/2$. The following reduction identifies
a sufficient hard-body statement while
retaining every information test.

\begin{proposition}[A common Gaussian law from hard-body laws]
\label{prop:joint-gaussian-minimax}
Fix a matroid instance, a physical map to $\R^d$, a weight $\eta$,
and $C>0$. Suppose that for every closed symmetric convex set
$K\subseteq\R^d$ of standard Gaussian measure at least $1/2$,
there is $\mu_K\in\mathcal M_\eta(P,x)$ with
$B(X-x)\in CK$ almost surely. Then one
$\mu\in\mathcal M_\eta(P,x)$ satisfies
\[
 B(X-x)\cx4C G_d.
\]
The premise and conclusion concern exact information inequalities
with the prescribed mean.
\end{proposition}
\begin{proof}
The set $\mathcal M_\eta(P,x)$ is compact and convex in the
probability simplex on finitely many vertices: the mean conditions
are closed and every fixed matrix-test inequality is affine in
the law. Let $\phi$ be a finite convex function with
$\E\phi(G_d)<\infty$. Subtract a supporting affine function at
zero, which changes both centered expectations equally, to obtain
$\phi\ge0$ and $\phi(0)=0$. The set
\[
 K_\phi=\{z:\phi(z)+\phi(-z)\le4\E\phi(G_d)\}
\]
is closed, symmetric and convex. Markov's inequality gives
Gaussian measure at least $1/2$; if the expectation vanishes,
$\phi$ vanishes identically and the test is automatic. The law
supplied by the premise therefore satisfies
\[
 \E_{\mu_{K_\phi}}\phi\bigl(B(X-x)/(4C)\bigr)
 \le\tfrac14\E_{\mu_{K_\phi}}\phi\bigl(B(X-x)/C\bigr)
 \le\E\phi(G_d).
\]
Apply this argument also to every nonnegative linear combination
of a finite collection of normalized convex tests. If no law
satisfied that collection simultaneously, separation of its
compact convex vector of expectation differences from the
negative orthant would produce nonnegative coefficients whose
combined expectation difference is strictly positive for every
law. The preceding construction contradicts that separation.
Thus every finite collection is feasible. The finite-intersection
property in the compact set $\mathcal M_\eta(P,x)$ gives one law
for all convex tests. Tests with infinite Gaussian expectation
are automatic. Rescaling proves the assertion.
\end{proof}

The existing joint physical/coefficient Gaussian and hard-body
rounding law in the binary companion does not provide the exact
information premise of Proposition~\ref{prop:joint-gaussian-minimax}
after hard-event selection and mean repair. Its Gaussian and hard
support guarantees retain their stated scope. The fixed-law Lorentzian
concentration results of \cite[Corollaries~11.5--11.6]{ErcanLorentzian}
retain their global matrix-Laplace bounds and rank-dependent
variance. Their all-field quantum marginal region
\cite[Theorem~13.3 and Corollary~13.5]{ErcanLorentzian}
also remains separate. Here the law is selected for a prescribed
physical map, and the covariance scale is independent of rank.

\section{One or two resolvents suffice}\label{sec:optimization}
Fix a positive linear functional $\Lambda$ on the physical
covariance matrices. For $a\in[0,\infty]$, put
\[
 q(a)=\left(\frac a{a+\lambda}\right)^2,\qquad
 R(a)=\Lambda\{aS_x(aI+S_x)^{-1}\}.
\]
The endpoint values are $(q(0),R(0))=(0,0)$ and
$(q(\infty),R(\infty))=(1,\Lambda(S_x))$.

\begin{corollary}[Optimizing the profile]\label{cor:optimization}
Among the profiles in Theorem~\ref{thm:profile}, the infimum of
the proved bound on $\Lambda(\Cov(B(X-x)))$ is
\[
 \inf_{a\in(0,\infty]}R(a)/q(a).
\]
One resolvent or the linear endpoint attains or approaches it.
If $\gamma\in(0,1]$ is fixed, the best bound is
\begin{equation}
 \frac1\gamma\min_{\pi}
 \left\{\int R(a)\,\pi(da):\pi\text{ a probability measure},
                           \ \int q(a)\,\pi(da)=\gamma\right\}.
 \label{eq:two-resolvents}
\end{equation}
An optimizing measure in this compact problem uses at most two
points. Endpoint zero is interpreted as a limit of admissible
positive-parameter profiles with the same $\gamma$.
\end{corollary}
\begin{proof}
Representation \eqref{eq:loewner} makes the risk bound
$\int R\,d\pi/\int q\,d\pi$. Reweight by $q$ to express it as
an average of $R/q$, proving the first assertion. At fixed
$\gamma$, the denominator is fixed. Since $q$ is a continuous
increasing bijection onto $[0,1]$, the numerator minimum is the
lower convex envelope of $R\circ q^{-1}$ at $\gamma$.
A supporting chord uses at most two points. If a positive mass
is placed at zero, the other point has $q>\gamma$. Replace zero
by a small positive point and adjust the two masses to retain
the $q$-moment. Terminal-law compactness preserves the limiting
covariance and every matrix comparison at weights $c_i\gamma$.
The limiting function may have lost part of its derivative at
zero, so the assertion concerns the limiting law.
\end{proof}

A uniform scalar cap also has a closed answer within this method:
\[
 \inf_a\frac{a}{q(a)}
 =\inf_a\frac{(a+\lambda)^2}{a}=4\lambda,
 \qquad a=\lambda,\quad\gamma=1/4.
\]
For a mixture, a finite cap is
$\int a\,d\pi/\int q\,d\pi$, and the pointwise inequality
$a/q(a)\ge4\lambda$ proves that no mixture improves this
profile bound.

\section{Rank-independent Gaussian laws with complete information}
\label{sec:joint-gaussian}

The Gaussian and information conclusions can be retained on one law
without a physical-rank factor for arbitrary products of finite
alphabets.  For a fixed-cardinality constraint, the entire sharp
information region is compatible with the optimal universal physical
subgaussian constant.  We first give a fixed-law transfer theorem
that permits the Gaussian construction and the matrix comparison to
be proved separately for the same explicit law.

\subsection{A fixed-law transfer from external-field covariance}

Let $\Omega\subseteq\prod_{i=1}^m S_i$ be finite, let $\mu$ be
positive on $\Omega$, and write $V_i=e_{Y_i}$ for its one-hot
blocks.  For a field $h=(h_{i,a})$, set
\[
 \mu_h(y)=\frac{\mu(y)\exp(\sum_i h_{i,y_i})}
 {\sum_{z\in\Omega}\mu(z)\exp(\sum_i h_{i,z_i})}.
\]
For any law in this family, use the notation
\[
 p_i=\E V_i,\qquad C=\Cov(V),\qquad
 D=\bigoplus_i D_i,\qquad D_i=\diag(p_i)-p_ip_i^*.
\]

\begin{theorem}[Complete inequalities for a fixed law]
\label{thm:field-transfer}
Suppose that, for every external field,
\begin{equation}
 C_h\preceq\kappa D_h,\qquad \kappa\ge1.
 \label{eq:all-field-block-covariance}
\end{equation}
Then the fixed law $\mu$, and every one of its field tilts,
satisfies
\begin{equation}
 \E_\mu\tr\exp\left(J+c\sum_i\log F_i(Y_i)\right)
 \le\tr\exp\left(J+c\sum_i\log\E_\mu F_i(Y_i)\right),
 \qquad c=\kappa^{-2},
 \label{eq:fixed-law-complete-bl}
\end{equation}
for every matrix size, Hermitian $J$, and positive definite
matrix functions $F_i$.  On that same law,
\begin{equation}
 D(\rho_{YQ}\Vert\mu\otimes\rho_Q)
 \ge c\sum_iD(\rho_{Y_iQ}\Vert p_i\otimes\rho_Q)
 \label{eq:fixed-law-complete-entropy}
\end{equation}
for every finite quantum system and every classical--quantum
state supported on $\Omega$.  There is a continuous posterior-mean
martingale with terminal law exactly $\mu$ satisfying the local
block covariance criterion at weight $c$.

For scalar functions the stronger weight $\kappa^{-1}$ is valid:
\begin{equation}
 \E_\mu\prod_i f_i(Y_i)^{1/\kappa}
 \le\prod_i(\E_\mu f_i(Y_i))^{1/\kappa}
 \qquad(f_i>0).
 \label{eq:fixed-law-scalar-bl}
\end{equation}
\end{theorem}

\begin{proof}
We construct the posterior on the finite probability simplex.
Initially regularize the denominators by $\epsilon>0$ and solve
\begin{equation}
 d\nu_t(y)=\nu_t(y)\sum_{i,a}
 \frac{\ind_{y_i=a}-p_{i,a}(t)}{\sqrt{p_{i,a}(t)+\epsilon}}
 \,dW_{i,a}(t),\qquad \nu_0=\mu.
 \label{eq:categorical-posterior-diffusion}
\end{equation}
For fixed $\epsilon$, the coefficients are smooth on a
neighborhood of the probability simplex.  They sum to zero
and are multiplicative in each posterior coordinate, so the
solution stays in the simplex and remains positive on the
initial support at every finite time.

The posterior remains an external-field tilt.  Indeed, the
stochastic part of the logarithmic ratio of two posterior
coordinates is linear in their one-hot labels.  Its drift has
the same property, because
\[
 (\ind_{y_i=a}-p_{i,a})^2
  =(1-2p_{i,a})\ind_{y_i=a}+p_{i,a}^2.
\]
The last term cancels in a logarithmic likelihood ratio.

The limiting coefficients as $\epsilon\downarrow0$, with
zero-probability terms set to zero, are continuous on the
closed simplex.  If $y_i=a$, then $\nu(y)\le p_{i,a}$;
otherwise the numerator is $-\nu(y)p_{i,a}$.  In both cases
the absolute coefficient is at most $\sqrt{p_{i,a}}$.
The regularized coefficients converge uniformly on the
compact simplex.  Bounded coefficients give tightness of the
continuous martingale laws on every finite interval; a diagonal
subsequence and the martingale-problem identities give a weak
solution of the limiting equation.  It stays in the closed
external-field family.  Thus
\eqref{eq:all-field-block-covariance} holds along the limiting
path by continuity of covariance.

For $H(\nu)=-\sum_y\nu(y)\log\nu(y)$, It\^o's formula for
the regularized process gives
\[
 -\frac{d}{dt}\E H(\nu_t)
  =\frac12\E\sum_{i,a}
     \frac{p_{i,a}(1-p_{i,a})}{p_{i,a}+\epsilon}.
\]
Localize away from zero posterior probabilities and then use
boundedness and continuity of entropy.  Under a Skorohod
representation of the convergent processes, Fatou's lemma on
each finite interval, followed by monotone convergence, yields
\begin{equation}
 \E\int_0^\infty
    \sum_i\bigl(|\supp p_i(t)|-1\bigr)\,dt
       \le2H(\mu).
 \label{eq:categorical-posterior-absorption}
\end{equation}
The integrand is at least one unless the posterior is a point
mass.  Point masses are absorbing: each posterior coordinate
is a nonnegative bounded martingale, so a coordinate that
vanishes cannot restart.  Therefore the first point-mass time
$T$ satisfies $\E T\le2H(\mu)$.  Bounded optional stopping gives
\begin{equation}
 \PP\{\nu_T=\delta_y\}=\E\nu_T(y)=\mu(y).
 \label{eq:posterior-fixed-terminal-law}
\end{equation}

Set $A=\diag_{i,a}(p_{i,a}^{-1})$ on the positive-probability
labels.  The posterior mean has instantaneous covariance
$U=CAC$.  The identities
\[
 DAD=D,\qquad \ker D\subseteq\ker C
\]
imply, together with \eqref{eq:all-field-block-covariance},
\[
 U\preceq\kappa C\preceq\kappa^2D.
\]
To verify the first inequality also when $D$ is singular,
write $C=D^{1/2}RD^{1/2}$ on $\ran D$, with
$0\preceq R\preceq\kappa I$.  The identity $DAD=D$ says
that $D^{1/2}AD^{1/2}$ is the identity on that range.
On the other hand,
\[
 U_{ii}=\sum_j C_{ij}A_jC_{ji}
       \succeq D_iA_iD_i=D_i.
\]
Consequently
\begin{equation}
 U\preceq\kappa^2\bigoplus_i U_{ii}.
 \label{eq:posterior-complete-cone}
\end{equation}
Theorem~\ref{thm:local} makes every fixed matrix potential a
supermartingale.  The potential and its derivatives are bounded
on the compact product of simplices, because all matrix inputs
are positive definite.  Optional stopping and
\eqref{eq:posterior-fixed-terminal-law} prove
\eqref{eq:fixed-law-complete-bl}; Theorem~\ref{thm:quantum}
gives \eqref{eq:fixed-law-complete-entropy}.  The construction
starts equally well from any $\mu_h$.

For the scalar conclusion, form
$g(z)=\E_\mu\prod_i z_{i,Y_i}$ and put $\alpha=1/\kappa$.
At every positive field the covariance of the exponent vector
is bounded by $\kappa D\preceq\kappa\diag(p)$.  The Hessian
formula therefore gives concavity of
$z\mapsto\log g(z^\alpha)$ on the positive orthant.  In its
tangent inequality at $z=\one$, substitute
$z_{i,a}=f_i(a)/(\E f_i(Y_i))$.  The linear term is zero,
which proves \eqref{eq:fixed-law-scalar-bl}.
\end{proof}

We will also use the converse direction of the complete entropy
duality, including arbitrary offsets.  It follows directly from
the following calculation.

\begin{lemma}[Complete entropy implies every matrix offset]
\label{lem:entropy-to-matrix}
For a fixed finite law and fixed nonnegative observation weights,
the full relative-entropy inequality
\eqref{eq:quantum-bl} implies \eqref{eq:matrix-bl}.
\end{lemma}
\begin{proof}
Delete zero-probability labels.  For positive blocks
$\rho_{j,a}$ summing to $\rho_Q$, joint convexity of relative
entropy gives
\[
 \sum_a D(\rho_{j,a}\Vert p_{j,a}F_j(a))
 \ge D\left(\rho_Q\,\middle\Vert\,
                    \sum_a p_{j,a}F_j(a)\right).
\]
The same formula holds for unnormalized positive matrices by
using $\tr R(\log R-\log S)$; the trace correction cancels.
Rearranging yields
\[
 \sum_a\tr\rho_{j,a}\log F_j(a)
  -D(\rho_{Y_jQ}\Vert p_j\otimes\rho_Q)
 \le\tr\rho_Q\log\sum_a p_{j,a}F_j(a).
\]
Apply \eqref{eq:quantum-bl} in the Gibbs variational formula
for the logarithm of the left side of \eqref{eq:matrix-bl}.
The displayed inequalities leave at most
\[
 \tr\rho_Q\left(J+\sum_j c_j\log\E F_j(Y_j)\right)
       -\tr\rho_Q\log\rho_Q.
\]
Its supremum over density matrices is the logarithm of the
right side of \eqref{eq:matrix-bl}.  Regularization treats
singular blocks.
\end{proof}

\subsection{Arbitrary finite alternatives}

For each site $i$, let $b_{i,a}$, $a\in S_i$, belong to a real
Hilbert space, prescribe probabilities $p_{i,a}$, and choose
centers $z_i$.  Put
\[
 R=\max_{i,a}\|b_{i,a}-z_i\|,\qquad
 H=\spanlin\{b_{i,a}-b_{i,b}:i,\ a,b\in S_i\}.
\]
In these statements, a centered vector $E$ has subgaussian
variance proxy $s^2$ if
$\E e^{\langle\theta,E\rangle}
 \le e^{s^2\|\theta\|^2/2}$ for every $\theta\in H$.

\begin{theorem}[Gaussian comparison and complete information]
\label{thm:categorical-joint-gaussian}
For every $0<\eta<1$, there is one law of
$Y\in\prod_i S_i$ with marginals $p_i$ satisfying every matrix
comparison \eqref{eq:fixed-law-complete-bl} and every quantum
comparison \eqref{eq:fixed-law-complete-entropy} at block
weight $c=\eta$.  Its physical error
\[
 E=\sum_i\left(b_{i,Y_i}-\sum_a p_{i,a}b_{i,a}\right)
\]
has subgaussian variance proxy
\begin{equation}
 \sigma^2=\frac{R^2}{1-\sqrt\eta}
          \le\frac{2R^2}{1-\eta},
 \qquad
 E\cx N(0,C_{\rm sg}^2\sigma^2P_H).
 \label{eq:categorical-joint-gaussian}
\end{equation}
Here $C_{\rm sg}$ is the universal comparison constant of
\cite[Theorem~0.1]{SongTalagrand}; no numerical value for this
constant is asserted.

The same law satisfies the scalar product inequality at block
weight $\sqrt\eta$.  It also satisfies all complete matrix
and quantum comparisons on the individual indicators
$\ind_{Y_i=a}$ at weights $\eta w_{i,a}$ whenever
\begin{equation}
 w_{i,a}\ge0,\qquad w_{i,a}+w_{i,b}\le1\quad(a\ne b).
 \label{eq:categorical-indicator-weights}
\end{equation}
In particular every original one-hot coordinate may have weight
$\eta/2$.  The weights, matrix tests, quantum encodings, and
convex physical objectives may all be selected after the law.
\end{theorem}

\begin{proof}
The case $R=0$ follows from independent labels.  Otherwise put
$\alpha=\sqrt\eta$ and
$u_{i,a}=\sqrt{1-\alpha}(b_{i,a}-z_i)/R$.
Consider the full-support Gibbs family
\begin{equation}
 \mu_h(y)\ \propto\
   \exp\left(\sum_i h_{i,y_i}\right)
   \prod_{i<j}\bigl(1-\langle u_{i,y_i},u_{j,y_j}\rangle\bigr).
 \label{eq:categorical-physical-gibbs}
\end{equation}
Every factor is positive since $\|u_{i,a}\|^2\le1-\alpha<1$.

Apply discrete Alexandrov--Fenchel
\cite[Theorem~5]{GuoSpielmanZhang} to the Lorentz matrix of
all the alternative vectors and the two probes $0,t\theta$.
The selection vector for site $i$ is supported on its own
labels $(i,a)$ and has entries $e^{h_{i,a}}$.  For
$\Phi_t(y)=\prod_i(1-t\langle\theta,u_{i,y_i}\rangle)$,
the three polarized quantities, divided by the partition
function, are $1$, $\E_h\Phi_t$, and
$(1-t^2\|\theta\|^2)\E_h\Phi_t^2$.  Hence
\[
 \operatorname{Var}_h\Phi_t
       \le t^2\|\theta\|^2\E_h\Phi_t^2.
\]
Divide by $t^2$ and let $t\to0$.  The support is finite, so
\begin{equation}
 \operatorname{Var}_h
       \left\langle\theta,\sum_i u_{i,Y_i}\right\rangle
       \le\|\theta\|^2.
 \label{eq:categorical-probe-covariance}
\end{equation}
Every physical tilt is again an external-field tilt.
Integration of the log-partition Hessian along a physical
field direction proves centered $1$-subgaussianity of the
normalized sum, under every field.

The finite-alphabet variance factorization in
\cite[Theorem~16]{GuoSpielmanZhang} gives
\begin{equation}
 \operatorname{Var}_h f
       \le\alpha^{-1}\sum_i
                  \E_h\operatorname{Var}_h(f\mid Y_{-i}).
 \label{eq:categorical-gibbs-variance-factorization}
\end{equation}
Here is the precise specialization of its hypotheses.  Regard
the pairs $(i,a)$ as global colors, use the factorization
$A=\one\one^*-U^*U$ of their interaction matrix, and set
the field weight at site $i$ to zero on colors belonging to
other sites.  The normalized diagonal of this Lorentz
factorization is $1-\|u_{i,a}\|^2\ge\alpha$.  The proof of
that theorem allows nonnegative site fields and any positive
Lorentz factorization.  The same global-color restriction and
the choice $\rho=\one$ are used explicitly in its
Corollary~19.  The supported partition function here is positive.
Thus \eqref{eq:categorical-gibbs-variance-factorization}
holds at every field, with no dependence on alphabet size.

For $f=\sum_i t_i(Y_i)$, total variance bounds its right side
by $\alpha^{-1}\sum_i\operatorname{Var}_h t_i(Y_i)$.
This is \eqref{eq:all-field-block-covariance} with
$\kappa=\alpha^{-1}$.  Theorem~\ref{thm:field-transfer}
therefore gives the complete block weight $\alpha^2=\eta$
and the scalar block weight $\alpha$ for the same Gibbs law.

We now fit the prescribed marginals.  Delete any alternatives
with target probability zero.  On the quotient by the constant
field at each remaining site, the log partition function minus
$\sum_{i,a}h_{i,a}p_{i,a}$ is strictly convex.  Its Hessian is
the covariance of a full-support product-alphabet law.
It is coercive: the support function of the product of
simplices minus its pairing with an interior point is strictly
positive on the unit sphere of this quotient, and the minimum
log weight supplies an additive lower bound.  Its unique
minimum has the prescribed marginals.  Scaling
\eqref{eq:categorical-probe-covariance} and the resulting
moment-generating-function bound proves the first part of
\eqref{eq:categorical-joint-gaussian}.
The subgaussian convex-order theorem
\cite[Theorem~0.1]{SongTalagrand}, applied on $H$, proves
the second part without changing the law.

Finally apply Theorem~\ref{thm:edge} and
Theorem~\ref{thm:quantum} to each single-site simplex with
reference marginal $p_i$.  For every state on $(Y_i,Q)$,
its complete one-hot inequality bounds the sum of the
indicator marginal divergences with weights $w_{i,a}$ by
the divergence on $(Y_i,Q)$.  Multiply by $\eta$, sum over
sites, and apply \eqref{eq:fixed-law-complete-entropy}.
Lemma~\ref{lem:entropy-to-matrix} gives every original-indicator
matrix comparison, including independently chosen
noncommuting tests and arbitrary offsets.
\end{proof}

\begin{corollary}[Pairs and the optimal information-slack order]
\label{cor:pair-joint-gaussian}
For a direct sum of rank-one pairs, prescribe every mean and
let $\Delta$ be the largest physical exchange length.
For every $0<\eta<1$, one law retains all original-coordinate
matrix and quantum inequalities at weight $\eta/2$ and has
physical subgaussian variance proxy
\begin{equation}
 \frac{\Delta^2}{4(1-\sqrt\eta)}
   =\frac{(1+\sqrt\eta)\Delta^2}{4(1-\eta)}
   \le\frac{\Delta^2}{2(1-\eta)}.
 \label{eq:pair-full-gaussian-frontier}
\end{equation}
Its Gaussian convex-order variance is at most $C_{\rm sg}^2$
times this proxy.  The reciprocal-slack order is optimal
uniformly over this class, even for scalar physical features.
\end{corollary}
\begin{proof}
Use the midpoint of each physical pair as its center, so
$R=\Delta/2$.  The entropy lower bound in
Theorem~\ref{thm:covariance-information} is already supported
on this class.  Covariance is a necessary consequence of both
the subgaussian and Gaussian convex-order comparisons.
\end{proof}

For arbitrary finite alternatives of within-site diameter at
most $\Delta$, Hilbert-space Jung's bound gives centers with
$R\le\Delta/\sqrt2$.  Thus
\eqref{eq:categorical-joint-gaussian} is bounded by
$\Delta^2/(1-\eta)$, independently of the number of sites,
the number of alternatives, and the physical rank.  To recall
the needed elementary radius bound, a smallest enclosing ball
has a center in the convex hull of its contact points.
If their barycentric weights are $\lambda_a$, then
$R^2=\frac12\sum_{a,b}\lambda_a\lambda_b
\|b_a-b_b\|^2\le\Delta^2/2$.

For finite fitted fields, the site-resampling chain for
\eqref{eq:categorical-physical-gibbs} has spectral gap at
least $\sqrt\eta/m$, by
\eqref{eq:categorical-gibbs-variance-factorization}.
Each conditional update uses the displayed interaction
products.  Exact mean fitting is the finite strictly convex
problem in the proof; no bit-complexity bound for solving
that problem is asserted here.

\subsection{Fixed cardinality at the maximal information weight}

\begin{theorem}[Sharp Gaussian variance with full fixed-cardinality information]
\label{thm:uniform-joint-gaussian}
Let $b_1,\ldots,b_n$ lie in a Hilbert ball $B(z,R)$, let
$1\le r<n$, and let $x\in[0,1]^n$ satisfy $\sum_i x_i=r$.
There is a law of an $r$-element subset $S$ with
$\PP(i\in S)=x_i$ such that, for
\[
 E=\sum_i b_i(\ind_{i\in S}-x_i),\qquad
 H=\spanlin\{b_i-b_j:i,j\in[n]\},
\]
one has
\begin{equation}
 \E e^{\langle\theta,E\rangle}
       \le e^{R^2\|\theta\|^2/2},\qquad
 E\cx N(0,C_{\rm sg}^2R^2P_H).
 \label{eq:uniform-full-gaussian}
\end{equation}
The same law satisfies every matrix and quantum comparison
at every weight vector
\begin{equation}
 c_i\ge0,\qquad c_i+c_j\le1\quad(i\ne j).
 \label{eq:uniform-full-weight-region}
\end{equation}
All these weights and tests may be selected after the law.
In particular every coordinate retains the maximal uniform
weight $1/2$.

If $R$ is the least enclosing-ball radius, the coefficient
$1$ in the subgaussian variance $R^2$ is optimal uniformly
over all such instances.  The same sharp constant holds for
the universal covariance bound, at every information weight
up to and including the maximal one.  The numerical
Gaussian convex-order constant is not claimed sharp.
\end{theorem}

\begin{proof}
First take $R'>R$, put $u_i=(b_i-z)/R'$, and define
\begin{equation}
 A_{ii}=0,\qquad A_{ij}=1-\langle u_i,u_j\rangle>0
       \quad(i\ne j),\qquad
 w(S)=\prod_{\{i,j\}\subset S}A_{ij}.
 \label{eq:uniform-clique-weights}
\end{equation}
Replace $u_i$ by
$\widehat u_i=u_i\oplus\sqrt{1-\|u_i\|^2}\,e_i$.
This preserves the off-diagonal inner products and makes
$A=\one\one^*-\operatorname{Gram}(\widehat u)$ including
its zero diagonal.  Thus $A$ is entrywise nonnegative with
at most one positive eigenvalue.

The discrete Alexandrov--Fenchel theorem and its Lorentzian
polynomial form \cite[Theorem~5 and the discussion preceding
it]{GuoSpielmanZhang} show that, for every $k$, the polynomial
\[
 g_k(y)=\sum_{|S|=k}w(S)y^S
\]
is Lorentzian.  Repeated colors in the associated clique
polarization vanish because $A_{ii}=0$; the diagonal
polarization is exactly $k!g_k$.

Let $T_0=\prod_{i<j}A_{ij}$ and
$t_i=\prod_{j\ne i}A_{ij}$.  Direct factorization gives
\begin{equation}
 w(S^c)=\frac{T_0 w(S)}{\prod_{i\in S}t_i},\qquad
 g_r^*(y):=y^{[n]}g_r(y^{-1})
   =T_0g_{n-r}(y_1/t_1,\ldots,y_n/t_n).
 \label{eq:uniform-clique-complement}
\end{equation}
Hence both $g_r$ and its complement are Lorentzian, and
remain so after arbitrary positive fields.  The sharp
complete marginal theorem
\cite[Theorem~13.3 and Corollary~13.5]{ErcanLorentzian}
therefore gives exactly \eqref{eq:uniform-full-weight-region}
for the fixed law
\begin{equation}
 \mu_h(S)=\frac{w(S)e^{\sum_{i\in S}h_i}}{g_r(e^h)}.
 \label{eq:uniform-physical-gibbs}
\end{equation}

For physical concentration, adjoin probes $0,t\theta$ with
zero private coordinates, and apply discrete
Alexandrov--Fenchel with $r$ equal selection vectors having
entries $e^{h_i}$ on the original colors.  With
$\Phi_t(S)=\prod_{i\in S}(1-t\langle u_i,\theta\rangle)$,
the three polarized values, after a common normalization,
are
\[
 Z,\qquad Z\E_h\Phi_t,\qquad
 Z(1-t^2\|\theta\|^2)\E_h\Phi_t^2.
\]
The variance limit used in
\eqref{eq:categorical-probe-covariance} gives
$\operatorname{Var}_h\langle\theta,\sum_{i\in S}u_i\rangle
\le\|\theta\|^2$.  Every physical tilt is another field
tilt, so integration gives centered $1$-subgaussianity.

For an interior hypersimplex mean, minimize
$\log g_r(e^h)-h\cdot x$ on $\one^\perp$.  Full support
gives strict convexity there, and the relative-interior
support-function argument gives coercivity.  The minimizing
field has the required mean.  Boundary means follow by
compact limits of interior mean laws.  Let $R'\downarrow R$
and take a further subsequence in the finite probability
simplex.  The mean identities, every fixed matrix inequality,
and all subgaussian inequalities pass to the limit.  One
subsequence is selected for the laws, so the limit retains
all weights and tests simultaneously.  The convex-order
conclusion follows from \cite[Theorem~0.1]{SongTalagrand}.
If $R=0$, the physical error vanishes and an ordinary
product-field uniform-matroid law with the target mean
supplies the complete inequalities.

For sharpness take $n=2$, $r=1$, $x=(1/2,1/2)$, and
$b_1=Ru$, $b_2=-Ru$ for a unit vector $u$.  The only
mean-$x$ law has error $\pm Ru$, whose covariance is
$R^2uu^*$.  Every subgaussian variance proxy must dominate
this covariance.  The example also retains the entire
weight region \eqref{eq:uniform-full-weight-region}.
\end{proof}

\begin{proposition}[Sampling after field fitting]
\label{prop:uniform-gibbs-sampling}
For the positive law \eqref{eq:uniform-physical-gibbs}, delete
one uniformly chosen element of the current base, obtaining
$T$ of size $r-1$, and add $j\notin T$ with probability
proportional to
\begin{equation}
 e^{h_j}\prod_{i\in T}A_{ij}.
 \label{eq:uniform-gibbs-add-back}
\end{equation}
This down-up chain has stationary law $\mu_h$ and contracts
relative entropy by at least the factor $1-1/r$ per step.
If $\pi_{\min}=\min_S\mu_h(S)>0$, then from every initial
state its total-variation distance after $t$ steps is at most
\begin{equation}
 \left\{\frac12(1-1/r)^t\log(1/\pi_{\min})\right\}^{1/2}.
 \label{eq:uniform-gibbs-mixing}
\end{equation}
For $r=1$, one step samples the law exactly.
\end{proposition}
\begin{proof}
The factors involving only $T$ cancel in the conditional
completion probability, leaving
\eqref{eq:uniform-gibbs-add-back}.  The reference deletion
and conditional completion kernels are reverses of one
another, so their composition is reversible for $\mu_h$.
The Lorentzian deletion theorem
\cite[Theorem~1.1]{ErcanLorentzian}, with retained size
$r-1$, contracts relative entropy by $(r-1)/r$.
Conditional completion cannot increase relative entropy.
Iterate, use $D(\delta_S\Vert\mu_h)\le\log(1/\pi_{\min})$,
and apply Pinsker's inequality.
\end{proof}

The conditional weights in \eqref{eq:uniform-gibbs-add-back}
are computable without enumerating bases.  Field fitting is
the finite strictly convex problem in the proof of
Theorem~\ref{thm:uniform-joint-gaussian}.  These statements
give an explicit sampling construction after field fitting;
they do not assert a bit-complexity bound for exact prescribed
means or for a singular boundary limit.

\begin{example}[One cardinality constraint and two pair constraints]
\label{ex:uniform-versus-pairs}
Take $n=4$, $r=2$, $b=(-1,1,-1,1)$, and $u_i=\rho b_i$
with $0<\rho<1$.  The bases $\{1,3\}$ and $\{2,4\}$,
with physical sums $-2$ and $2$, have clique weight
$1-\rho^2$.  The four mixed-sign bases
$\{1,2\},\{1,4\},\{2,3\},\{3,4\}$, with sum zero,
have weight $1+\rho^2$.  At zero field every marginal is
$1/2$.  As $\rho\uparrow1$, the law becomes uniform on the
four balanced bases and retains coordinate weight $1/2$.

Impose instead one choice from each original pair
$\{1,2\}$ and $\{3,4\}$.  Only $\{1,4\}$ and
$\{2,3\}$ remain balanced.  A law with all four marginals
$1/2$ and coordinate information weight $1/2$ must have
entropy at least $2\log2$, whereas a law supported on those
two bases has entropy at most $\log2$.  Thus the complete
fixed-cardinality endpoint uses the larger feasible support.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\node[font=\bfseries\color{Ink}] at (2.7,3.5) {One two-element selection};
\node[font=\bfseries\color{Ink}] at (9.5,3.5) {One choice from each pair};
\node[draw=Coral,fill=Coral!10,rounded corners,minimum width=1.45cm] at (1,2.6) {$\{1,3\}$};
\node[draw=Teal,fill=Teal!12,rounded corners,minimum width=1.45cm] at (2.7,2.6) {$\{1,2\}$};
\node[draw=Teal,fill=Teal!12,rounded corners,minimum width=1.45cm] at (4.4,2.6) {$\{1,4\}$};
\node[draw=Teal,fill=Teal!12,rounded corners,minimum width=1.45cm] at (1,1.7) {$\{2,3\}$};
\node[draw=Teal,fill=Teal!12,rounded corners,minimum width=1.45cm] at (2.7,1.7) {$\{3,4\}$};
\node[draw=Coral,fill=Coral!10,rounded corners,minimum width=1.45cm] at (4.4,1.7) {$\{2,4\}$};
\node[draw=Coral,fill=Coral!10,rounded corners,minimum width=1.45cm] at (8.3,2.6) {$\{1,3\}$};
\node[draw=Teal,fill=Teal!12,rounded corners,minimum width=1.45cm] at (10.7,2.6) {$\{1,4\}$};
\node[draw=Teal,fill=Teal!12,rounded corners,minimum width=1.45cm] at (8.3,1.7) {$\{2,3\}$};
\node[draw=Coral,fill=Coral!10,rounded corners,minimum width=1.45cm] at (10.7,1.7) {$\{2,4\}$};
\node[text=Teal] at (2.7,.8) {Four balanced bases: entropy $\log4$};
\node[text=Teal] at (9.5,.8) {Two balanced bases: entropy $\log2$};
\node[align=center,text width=11.5cm] at (6,-.05)
{At marginals $x_i=1/2$, coordinate information weight $1/2$ requires $H(\mu)\ge\log4$.};
\end{tikzpicture}
\caption{For $b=(-1,1,-1,1)$, the green bases have physical sum zero.
The fixed-cardinality Gibbs law converges to the uniform law on all four
green bases. Two pair constraints remove two of those bases, so exact
physical cancellation cannot retain the same maximal information weight.}
\label{fig:uniform-information-support}
\end{figure}

\begin{corollary}[Endpoint obstruction for complete-graph spanning trees]
\label{cor:complete-graph-information-endpoint}
There is no dimension-independent physical covariance bound
at coordinate information weight $1/2$ for prescribed-mean
spanning-tree laws, even for complete graphs and physical
exchange diameter one.  This remains true if the prescribed
mean is required to lie in the relative interior of the
spanning-tree polytope.
\end{corollary}
\begin{proof}
In $K_{m+2}$, require the edge $\{0,1\}$ to have marginal
one, give each edge $\{0,i\}$ and $\{1,i\}$, for
$i=2,\ldots,m+1$, marginal $1/2$, and give all other
edges marginal zero.  Every supported spanning tree contains
$\{0,1\}$ and exactly one edge from each of these $m$ pairs.
The support is therefore a direct product of $m$ binary choices.
The entropy consequence of coordinate weight $1/2$ demands
$H(\mu)\ge m\log2$, which equals the logarithm of the
support size.  Equality forces the uniform product law.

Give physical column $1$ to each $\{0,i\}$ and column $0$
to every other edge.  The exchange diameter is one and
the centered physical sum has variance $m/4$.
For the relative-interior assertion, approach this mean by
relative-interior means.  A hypothetical uniform covariance
bound and the exact matrix inequalities pass to a subsequential
limit of their laws on the finite set of spanning trees.
The limiting law is supported on the specified face, which
gives the same contradiction when $m$ is sufficiently large.
\end{proof}

\subsection{Explicit Gaussian Gibbs laws for occupation models}

The physical construction extends from matroid bases to all
homogeneous dually Lorentzian polynomials, including repeated
occupations.  This extension concerns the explicit physical
Gaussian law; its complete information inequality is a further
question for general supports.

For a homogeneous polynomial $q$ with nonnegative coefficients,
choose a coordinatewise degree bound $\beta$ and write
\[
 q^\vee(z)=\mathcal N\bigl(z^\beta q(z^{-1})\bigr),
 \qquad \mathcal N(z^\alpha)=z^\alpha/\alpha!.
\]
The polynomial $q$ is \emph{dually Lorentzian} if $q^\vee$
is Lorentzian.  This property is independent of the chosen
degree bound \cite[Definition~4.2]{RossSuessWannerer}.

\begin{theorem}[An all-field Gaussian law for dually Lorentzian occupations]
\label{thm:occupation-physical-gibbs}
Let $q(z)=\sum_{|\alpha|=r}q_\alpha z^\alpha$ be a nonzero
homogeneous dually Lorentzian polynomial.  Let $u_1,\ldots,u_n$
be Hilbert vectors of norm strictly less than one and put
$A_{ij}=1-\langle u_i,u_j\rangle$, including the diagonal.
For $h\in\R^n$, define
\begin{align}
 W(\alpha)&=
   \prod_i A_{ii}^{\binom{\alpha_i}{2}}
   \prod_{i<j}A_{ij}^{\alpha_i\alpha_j},\notag\\
 \mu_h(\alpha)&=
   \frac{q_\alpha e^{h\cdot\alpha}W(\alpha)}
        {\sum_\beta q_\beta e^{h\cdot\beta}W(\beta)}.
 \label{eq:occupation-physical-gibbs}
\end{align}
Under every field, the centered physical sum
\begin{equation}
 \sum_i u_i(\alpha_i-\E_h\alpha_i)
 \quad\hbox{is $1$-subgaussian}.
 \label{eq:occupation-physical-subgaussian}
\end{equation}
Every point in the relative interior of
$\conv\{\alpha:q_\alpha>0\}$ is fitted by a unique field
modulo its affine equations.  Every boundary mean is
obtained by a limit.  The same laws have Gaussian convex-order
comparison with covariance $C_{\rm sg}^2$ times the identity
on their physical span.
\end{theorem}

\begin{proof}
Adjoin any finite collection of probe vectors of norm at most
one.  The Lorentz matrix of the original and probe vectors
is nonnegative and has at most one positive eigenvalue.
Let $L_{r+2}$ be its degree-$r+2$ diagonal clique polynomial.
Explicitly, for a multiindex $\gamma$ of total degree $r+2$
on all original and probe labels, its coefficient is
\[
 \frac{(r+2)!}{\gamma!}
 \prod_a A_{aa}^{\binom{\gamma_a}{2}}
 \prod_{a<b}A_{ab}^{\gamma_a\gamma_b}.
\]
It is Lorentzian by the polynomial form of discrete
Alexandrov--Fenchel used in
\cite[Theorem~5]{GuoSpielmanZhang}.

The positive-field polynomial
$q_h(z)=\sum_\alpha q_\alpha e^{h\cdot\alpha}z^\alpha$
is dually Lorentzian.  Ross--S\"u\ss--Wannerer's
differential-operator theorem
\cite[Theorem~4.4]{RossSuessWannerer} implies that
\begin{equation}
 Q=\left.q_h(\partial_z)L_{r+2}(z,\text{probe variables})
                       \right|_{z_1=\cdots=z_n=0}
 \label{eq:occupation-probe-polynomial}
\end{equation}
is a Lorentzian quadratic in the probe variables.
The theorem applies after adjoining those variables as
well: $q_h$ has exponent zero in them, and its normalized
reverse remains Lorentzian.  Specialization at zero preserves
the Lorentzian property.

The factorials identify the resulting law exactly.  A term
with original occupation $\alpha$ and probe occupation
$\gamma'$ of size two has coefficient
$(r+2)!W(\alpha,\gamma')/(\alpha!\gamma'!)$
before differentiation.  The derivative $\partial^\alpha$
cancels $\alpha!$.  Thus the polarized coefficient at probe
vectors $a,b$, after the same constant normalization for
all choices, is
\begin{equation}
 \sum_\alpha q_\alpha e^{h\cdot\alpha}W(\alpha)
 A_{ab}\prod_i A_{ia}^{\alpha_i}A_{ib}^{\alpha_i}.
 \label{eq:occupation-probe-coefficients}
\end{equation}
There is no extra occupation factorial in
\eqref{eq:occupation-physical-gibbs}.

Use probes $0,t\theta$ and put
$\Phi_t(\alpha)=\prod_i
(1-t\langle u_i,\theta\rangle)^{\alpha_i}$.
The three coefficients in
\eqref{eq:occupation-probe-coefficients} are
$Z$, $Z\E_h\Phi_t$, and
$Z(1-t^2\|\theta\|^2)\E_h\Phi_t^2$.
The Lorentzian quadratic inequality gives
$\operatorname{Var}_h\Phi_t
\le t^2\|\theta\|^2\E_h\Phi_t^2$.
Division by $t^2$ and the finite-support limit prove
\[
 \operatorname{Var}_h
    \left\langle\theta,\sum_i\alpha_i u_i\right\rangle
       \le\|\theta\|^2.
\]
Integrating along a physical field direction proves
\eqref{eq:occupation-physical-subgaussian}.

All weights on the support of $q$ are positive.  The finite
log partition function minus a target mean pairing is
strictly convex on the span of support differences, because
its Hessian is covariance and a direction of zero variance
is constant on that support.  It is coercive for an interior
target by the support-function argument already used above.
The unique minimizer fits the mean.  Compactness gives
boundary limits.  Finally apply
\cite[Theorem~0.1]{SongTalagrand} on the physical span.
\end{proof}

\begin{corollary}[Matroids, Schur polynomials, and Schubert polynomials]
\label{cor:occupation-examples}
Theorem~\ref{thm:occupation-physical-gibbs} applies to every
matroid basis polynomial, every homogeneous multiaffine
weight whose complement is Lorentzian, and every Schur or
Schubert polynomial.  In particular every matroid has an
explicit positive Gibbs family with an all-field physical
Gaussian bound and arbitrary prescribed base means.
\end{corollary}
\begin{proof}
For a multiaffine polynomial, normalized reversal is ordinary
complementation.  The complement of a matroid basis
polynomial is the dual-matroid basis polynomial and is
Lorentzian.  Schur and Schubert polynomials are dually
Lorentzian by \cite[Theorem~4.5]{RossSuessWannerer}.
\end{proof}

For physical columns $b_i$ on a matroid face, subtract a
separate center from the columns in each matroid component.
The centered physical error is unchanged because the selected
cardinality in each component is fixed.  If the largest
componentwise enclosing radius is $R$, apply
Theorem~\ref{thm:occupation-physical-gibbs} with
$u_i=(b_i-z_{C(i)})/R'$ and let $R'\downarrow R$.
The physical subgaussian variance is $R^2\le\Delta^2/2$.
The earlier sharp half-edge theorem supplies the stronger
existential physical variance $\Delta^2/4$; the additional
conclusion here is the explicit positive Gibbs family and
its all-field covariance bound.  The same construction for
a homogeneous occupation polynomial whose physical columns
lie in one ball of radius $R$ gives variance $R^2$,
independently of the number $r$ of particles, since
$\sum_i\alpha_i=r$.

\subsection{Complete information for clonal occupation interactions}
\label{subsec:clonal-physical-endpoint}

The physical Gibbs construction has a complete endpoint on a class
of nonuniform matroids.  Its mechanism is preservation of both
Lorentzian polynomials under separable penalties in clonal-class
occupations.  A class of elements is \emph{clonal} here if every
permutation within it, fixing its complement, is a matroid
automorphism.  Such a class need not consist of parallel elements.

\begin{lemma}[Separable penalties on clonal classes]
\label{lem:clonal-lorentzian-penalties}
Let $M$ be a rank-$r$ matroid, and partition its ground set as
$E=C_1\sqcup\cdots\sqcup C_m$ into clonal classes.  Put
$\kappa_g=|C_g|$ and $k_g(S)=|S\cap C_g|$.
For each $g$, let $b_g(0),\ldots,b_g(\kappa_g)$ be a nonnegative
log-concave sequence with interval support.  If
\begin{equation}
 f_b(z)=\sum_{S\in\mathcal B(M)}
            \prod_g b_g(k_g(S))\,z^S
 \label{eq:clonal-penalized-polynomial}
\end{equation}
is nonzero, then $f_b$ and $z^Ef_b(z^{-1})$ are Lorentzian.
The same holds after every positive individual element field.
For positive $b_g$ the support is $\mathcal B(M)$; in general,
the surviving bases form the support matroid of $f_b$.
\end{lemma}

\begin{proof}
Collapse the variables of the Lorentzian basis polynomial of $M$,
putting $z_i=t_g$ for $i\in C_g$.  Nonnegative linear substitution
preserves Lorentzianity.  Every nonempty occupation fiber is a full
orbit of the within-class permutations, so the collapsed polynomial is
\[
 q(t)=\sum_{k\in\mathcal K}
       \prod_g\binom{\kappa_g}{k_g}\,t^k,
 \qquad \mathcal K=\{k(S):S\in\mathcal B(M)\}.
\]
Multiplication of the coefficient of $t^k$ by $\prod_gb_g(k_g)$
preserves Lorentzianity.  Indeed, the diagonal operator has symbol
\[
 \prod_g\left[
   \sum_{j=0}^{\kappa_g}\binom{\kappa_g}{j}b_g(j)
                            t_g^js_g^{\kappa_g-j}\right].
\]
Each bivariate factor is Lorentzian by log-concavity of its
binomially normalized coefficients.  Products and the Lorentzian
operator-symbol theorem prove the assertion
\cite[Example~2.26, Corollary~2.32 and Theorem~3.2]{BrandenHuh}.
This is the separable-penalty argument of
\cite[proposition on Lorentzian occupations]{ErcanPosteriorEntropy}.

Polarize the resulting polynomial in class $g$ by
\[
 t_g^j\longmapsto
 \frac{e_j(z|_{C_g})}{\binom{\kappa_g}{j}}.
\]
Polarization preserves Lorentzianity
\cite[Proposition~3.1]{BrandenHuh}.  The binomial factors cancel
and recover exactly \eqref{eq:clonal-penalized-polynomial}.
The dual matroid has the same class automorphisms, and the
complement replaces $b_g(k)$ by $b_g(\kappa_g-k)$, again a
log-concave interval-supported sequence.  Apply the same argument
to the dual.  Positive fields preserve Lorentzianity; the
complementary polynomial receives the opposite field and a
positive constant.  The collapse and polarization precede the
arbitrary fields, so unequal element fields are fully allowed.
Finally, a nonzero homogeneous multiaffine Lorentzian polynomial
has matroid support \cite[Theorem~3.10]{BrandenHuh}.
\end{proof}

\begin{theorem}[The complete endpoint for separable clique interactions]
\label{thm:clonal-physical-complete}
Under Lemma~\ref{lem:clonal-lorentzian-penalties}, choose real Hilbert
vectors $v_g$ with $\|v_g\|<1$, and set $u_i=v_g$ for $i\in C_g$.
Suppose there exist $s_g>0$ such that
\begin{equation}
 1-\langle v_g,v_h\rangle=s_gs_h\quad(g\ne h),\qquad
 a_g=\frac{1-\|v_g\|^2}{s_g^2}\le1.
 \label{eq:clonal-cross-factorization}
\end{equation}
For every individual field $h$, define the physical clique law
\begin{equation}
 \mu_h(S)=\frac1{Z(h)}
 \ind_{S\in\mathcal B(M)}e^{\sum_{i\in S}h_i}
 \prod_gb_g(k_g(S))
 \prod_{\{i,j\}\subset S}(1-\langle u_i,u_j\rangle).
 \label{eq:clonal-physical-law}
\end{equation}
Its generating polynomial and its complement are Lorentzian.
Under every field its centered physical sum
$\sum_i u_i(X_i-\E_hX_i)$ is $1$-subgaussian.
Every relative-interior mean in the surviving base polytope is
obtained by a field, and every boundary mean by a limit.

Discard constant coordinates, and let $\mathcal D$ be the
nontrivial connected components of the surviving support matroid.
The exact region of complete coordinate weights valid
\emph{uniformly over all positive fields} is
\begin{equation}
 c_i\ge0,\qquad c_i+c_j\le1
 \quad\text{if }i\ne j\text{ lie in the same }D\in\mathcal D.
 \label{eq:clonal-complete-region}
\end{equation}
In particular, the same physical law retains complete coordinate
weight $1/2$.  It satisfies all the matrix and quantum forms of
this paper at those weights, with its actual marginal laws.
The weights and tests may be selected after the law.
\end{theorem}

\begin{proof}
Writing $k_g=k_g(S)$ and using $\sum_gk_g=r$ gives the exact identity
\begin{align}
 \prod_{\{i,j\}\subset S}(1-\langle u_i,u_j\rangle)
 &=\prod_g(1-\|v_g\|^2)^{\binom{k_g}{2}}
                    \prod_{g<h}(s_gs_h)^{k_gk_h}\notag\\
 &=\prod_gs_g^{(r-1)k_g}a_g^{\binom{k_g}{2}}.
 \label{eq:clonal-clique-identity}
\end{align}
The $s_g$ factor is an element field.  Since $0<a_g\le1$,
the sequence $b_g(k)a_g^{\binom{k}{2}}$ is log-concave
with the same interval support.  Lemma~\ref{lem:clonal-lorentzian-penalties}
proves the two Lorentzian assertions for the actual law.
The starting polynomial $f_b$ is dually Lorentzian: on multiaffine
monomials its normalized reversal is its ordinary complement.
Theorem~\ref{thm:occupation-physical-gibbs} therefore applies
to precisely \eqref{eq:clonal-physical-law}, and proves its
physical bound and field-fitting assertions.

We include the argument for the weight region.
The complete Lorentzian deletion theorem for the generating
polynomial and its complement gives the half-vector inequality
\cite[Theorem~13.3 and Corollary~13.5]{ErcanLorentzian}.
Conditional Jensen gives every coordinate unit vector.
In one connected component, if $\max_i c_i\le1/2$, the half
vector dominates $c$.  Otherwise choose $j$ with $c_j=h>1/2$.
The pair constraints imply
\[
 c\le(2h-1)e_j+(2-2h)\frac{\one}{2},
\]
a convex combination of admissible weights.

The coefficient law factors over its support components.
To see this, choose one basis exchange in each of two components,
differentiate by their fixed common elements and other selected
coordinates, and set unused variables to zero.  The resulting
quadratic is $\sum_{i,j=1}^2d_{ij}z_iw_j$ with $d_{ij}>0$.
Its Hessian has as many positive eigenvalues as
$\rank(d_{ij})$.  Lorentzianity forces rank one.  Hence every
coefficient rectangle factors, and connected basis-exchange
paths factor the whole coefficient law.  The factors and their
complements remain Lorentzian.  Matrix entropy tensorization
across the independent components, followed by the preceding
one-component inequality, proves
\[
 \sum_i c_iH_{\mu_{h,i}}\bigl(\E_h[F\mid X_i]\bigr)
                 \le H_{\mu_h}(F)
\]
in every matrix size.  Here $H$ is the matrix logarithmic entropy
defined in Section~\ref{sec:gaussian-polynomial-channels}.
Equivalently, for arbitrary input classical--quantum states,
the same weighted marginal relative entropies are bounded by
the full relative entropy against the actual source law and
actual quantum marginal.

For necessity, any two distinct elements of one connected
component lie in a common circuit and can be exchanged in a
pair of adjacent bases.  Fields forcing their common elements
present and other elements absent leave a two-point law.
Both varying coordinates then have the full entropy of a
nonconstant scalar test.  The limiting inequality forces
$c_i+c_j\le1$.  This proves exactness uniformly over fields.
\end{proof}

\begin{corollary}[Common inner products and two clonal classes]
\label{cor:clonal-inner-products}
Theorem~\ref{thm:clonal-physical-complete} applies if
\begin{equation}
 \langle v_g,v_h\rangle=\tau\quad(g\ne h),\qquad
                 \tau\le\min_g\|v_g\|^2.
 \label{eq:clonal-equiangular-condition}
\end{equation}
It also applies to any pair $v_1,v_2$ of norm less than
one when there are two clonal classes.
\end{corollary}
\begin{proof}
Under \eqref{eq:clonal-equiangular-condition}, take
$s_g=\sqrt{1-\tau}$.  Then
\[
 \prod_{\{i,j\}\subset S}(1-\langle u_i,u_j\rangle)
 =(1-\tau)^{\binom r2}
 \prod_g\left(\frac{1-\|v_g\|^2}{1-\tau}\right)^{
                                               \binom{k_g(S)}2}.
\]
For two classes, the Lorentz-cone inequality
\[
 (1-\langle v_1,v_2\rangle)^2
       \ge(1-\|v_1\|^2)(1-\|v_2\|^2)
\]
gives \eqref{eq:clonal-cross-factorization}.
Explicitly, choose $s_1^2=1-\|v_1\|^2$ and
$s_2=(1-\langle v_1,v_2\rangle)/s_1$.
For a direct verification of the inequality, write
$v_2=t\,v_1/\|v_1\|+w$ with $w\perp v_1$.
The difference of its two sides is
$(\|v_1\|-t)^2+(1-\|v_1\|^2)\|w\|^2$.
If $v_1=0$, the inequality is immediate.
\end{proof}

\begin{corollary}[A sharp prescribed-mean physical endpoint]
\label{cor:clonal-sharp-radius}
Under Lemma~\ref{lem:clonal-lorentzian-penalties}, let the
physical columns satisfy $b_i=z+d_g$ for $i\in C_g$,
where $R=\max_g\|d_g\|$ and
\[
 \langle d_g,d_h\rangle=\tau\quad(g\ne h),\qquad
                     \tau\le\min_g\|d_g\|^2.
\]
Alternatively, allow arbitrary $d_1,d_2$ for two clonal classes.
For every mean $x$ in the surviving base polytope, there is
one law with $\E X=x$, every complete weight
\eqref{eq:clonal-complete-region}, and
\begin{equation}
 E=\sum_i b_i(X_i-x_i),\qquad
 \E e^{\langle\theta,E\rangle}\le e^{R^2\|\theta\|^2/2},
 \qquad
 E\cx N(0,C_{\rm sg}^2R^2P_{\rm phys}).
 \label{eq:clonal-sharp-physical}
\end{equation}
Here $P_{\rm phys}$ projects onto the physical direction space.
The coefficient $1$ of $R^2$ is optimal uniformly over this class.
The same law has the stronger common polynomial channel of
Corollary~\ref{cor:dual-lorentzian-polynomial-channel}, with
coefficient $(\pi/\sqrt2)^k$ in degree $k$ and complete logarithmic
entropy contraction $1-e^{-1/2}$.
\end{corollary}
\begin{proof}
For $R'>R$, apply Theorem~\ref{thm:clonal-physical-complete}
with $v_g=d_g/R'$ and fit the prescribed mean.
The stated inner-product condition is preserved by this scaling;
the two-class alternative holds at every scale.
Fixed cardinality cancels $z$.  Boundary means and the limit
$R'\downarrow R$ follow by compactness of the finite probability
simplex.  Every fixed matrix inequality and subgaussian test
passes to the same limit law.  Both Lorentzian polynomials also
pass to that limit, so Corollary~\ref{cor:dual-lorentzian-polynomial-channel}
applies to its actual affine support.
At $R=0$, use the initial field law and the vanishing physical error.
The convex-order consequence follows from
\cite[Theorem~0.1]{SongTalagrand}.
The retained $U_{1,2}$ example with columns $Ru,-Ru$ and mean
$(1/2,1/2)$ has covariance $R^2uu^*$ and proves sharpness.
\end{proof}

A factorization \eqref{eq:clonal-cross-factorization} at only
one scale gives the bound at that scale.  The limiting $R^2$
claim uses a condition valid along scales approaching $R$,
as in Corollary~\ref{cor:clonal-sharp-radius}.

The normalized all-field covariance constant in this class is
also exact.  For $p_i=\mu_hX_i$, Lorentzianity of the polynomial
and its complement gives
$C_h\preceq\diag(p_i)$ and $C_h\preceq\diag(1-p_i)$.
The parallel-sum bound yields
$C_h\preceq2\diag(p_i(1-p_i))$.
If a support component is nontrivial, fields can approach a
balanced adjacent basis pair.  On its two varying coordinates,
the normalized covariance approaches
$\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)$,
whose largest eigenvalue is two.  Thus the optimal all-field
constant is $\kappa=2$, while the complete coefficient is
$1/\kappa=1/2$.  Applying only Theorem~\ref{thm:field-transfer}
would give $1/\kappa^2=1/4$.

Truncations of partition matroids are nonuniform examples:
their bases satisfy $|S|=r$ and $|S\cap C_g|\le b_g$.
For instance, truncating $U_{2,3}\oplus U_{2,3}\oplus U_{2,3}$
to rank four and assigning unequal orthogonal physical vectors
to the three classes gives nonconstant clique penalties and the
complete endpoint.  Laminar matroids are also covered when the
classes are atoms of the defining laminar family and the physical
vectors obey the stated conditions.  Positive penalties retain the
original base polytope.  Interval zeros instead require means in
the surviving support matroid.

The uniform-matroid theorem above retains its broader
arbitrary-column conclusion.  For general matroids and arbitrary
physical columns, the clique interaction need not preserve either
Lorentzian polynomial, and the remaining complete frontier below
is unchanged.  The endpoint spanning-tree obstruction likewise remains.

\subsection{The remaining all-matroid information step}

Theorem~\ref{thm:occupation-physical-gibbs} proves that the
auxiliary probe polynomial is Lorentzian.  It does not assert
that the clique-reweighted generating polynomial is
Lorentzian.  That assertion can fail already on two
rank-one pairs: for $0<t<1$, the weight polynomial
\[
 (1-t)(z_1z_3+z_2z_4)+(1+t)(z_1z_4+z_2z_3)
\]
arises from opposite scalar alternatives of squared norm $t$
at the two sites, and its Hessian has eigenvalues
$2,-2,2t,-2t$.  The following separate example identifies
a further limitation of a diagonal observation construction.

\begin{example}[A Lorentzian law outside the sharp diagonal-observation cone]
\label{ex:diagonal-posterior-boundary}
On the two-element subsets of $[4]$, put probability $1/8$
on each edge of a four-cycle and $1/4$ on each of its two
opposite pairs.  The quadratic generating polynomial has
Hessian eigenvalues $1/2,0,-1/4,-1/4$; its complement is
the same polynomial.  It therefore satisfies the complete
coordinate weight $1/2$ theorem.

Nevertheless, let $C$ be its binary covariance and let
$A\succeq0$ be diagonal.  For $U=CAC$, the smallest possible
constant in $U\preceq k\diag(U)$, over nonzero such $A$,
is $k=8/3$.  Indeed every marginal equals $1/2$, and
\[
 C=\frac14\left(I-\frac12\operatorname{Adj}(C_4)\right).
\]
Its eigenvalues are $0,1/4,1/4,1/2$.  For $A=aI$,
$\diag(CAC)=(3a/32)I$, while
$\|CAC\|_{\rm op}=a/4$, giving $8/3$.
If a smaller $k$ were feasible for any diagonal $A$, average
that linear matrix inequality over cycle rotations.  Since
$C$ is invariant, the averaged observation matrix is
$aI$ with $a=\tr A/4>0$, giving a contradiction.
Thus a diagonal posterior observation cannot attain the
sharp local weight $1/2$ at this law, although the full
matrix comparison at that weight holds.
\end{example}

For arbitrary matroids and $0<\eta<1$, the full
joint target is one prescribed-mean law retaining every
matrix and quantum comparison at coordinate weight
$\eta/2$ and satisfying
\[
 B(X-x)\cx N\left(0,
       \frac{C\Delta^2}{1-\eta}P_{B(H)}\right)
\]
with a universal $C$.  Theorem~\ref{thm:categorical-joint-gaussian}
proves this for products of rank-one choices, and
Theorem~\ref{thm:uniform-joint-gaussian} proves the stronger
maximal-information endpoint for a single fixed-cardinality
constraint.  Section~\ref{sec:all-matroid-joint-gaussian} proves the
rank-independent joint theorem for every matroid throughout
$0<\eta<1/2$, using a signed-probe interpolation argument.
The remaining interval is $1/2\le\eta<1$, with the target
scale $\Delta^2/(1-\eta)$ unchanged.  An all-field bound
by a scalar multiple of the identity is not by itself the
normalized block-covariance hypothesis
\eqref{eq:all-field-block-covariance}; the next section
proves the required normalized bound directly.

\section{Gaussian laws with complete information for every matroid}
\label{sec:all-matroid-joint-gaussian}

The occupation construction gives more than a physical Gaussian
law on matroid bases.  Its signed probe inequality also controls
the down-up and up-down walks.  This yields rank-independent
Gaussian comparison with exact complete coordinate information
throughout the interval below weight $1/4$.

\begin{theorem}[All-field Poincar\'e inequalities for the explicit Gibbs law]
\label{thm:matroid-gibbs-poincare}
Let $M$ be a matroid of rank $r$ on $[n]$, let
$\|u_i\|^2\le1-a$ with $0<a\le1$, and consider
\begin{equation}
 \mu_h(S)\ \propto\
  \ind_{S\in\mathcal B(M)}e^{\sum_{i\in S}h_i}
       \prod_{\{i,j\}\subset S}(1-\langle u_i,u_j\rangle).
 \label{eq:matroid-gibbs-law}
\end{equation}
The down-up chain $K_-$ deletes a uniformly chosen element
and conditionally completes to a base according to $\mu_h$.
The up-down chain $K_+$ adds a uniformly chosen absent
element and then conditionally chooses a base inside the
resulting $(r+1)$-set.  They are reversible and satisfy
\begin{equation}
 \operatorname{gap}(K_-)\ge\frac ar\quad(r>0),\qquad
 \operatorname{gap}(K_+)\ge\frac a{n-r}\quad(r<n).
 \label{eq:matroid-gibbs-walk-gaps}
\end{equation}
The assertions hold under every field.  A point-mass law
is interpreted as having zero variance for every function.
\end{theorem}

\begin{proof}
We give the signed-probe argument and the interpolation
step explicitly.  Set $A_{ij}=1-\langle u_i,u_j\rangle$
for $i\ne j$, and pad the original vectors as
$w_i=u_i\oplus\sqrt a\,e_i$.  Their norms are at most
one, while all off-diagonal inner products stay unchanged.
For $\|z\|\le\sqrt a$, use the probe
$v(z)=0\oplus z/\sqrt a$ and put
\[
 \Phi_z(S)=\prod_{i\in S}(1-z_i).
\]
For every finite set $Z$ of these probes and every collection
of real coefficients $c_z$, the differential-operator
construction in
\eqref{eq:occupation-probe-polynomial} gives
\begin{equation}
 \operatorname{Var}_{\mu_h}
      \left(\sum_{z\in Z}c_z\Phi_z(S)\right)
 \le\frac1a\E_{\mu_h}
      \left\|\sum_{z\in Z}c_z z\Phi_z(S)\right\|^2.
 \label{eq:matroid-signed-probe}
\end{equation}
Indeed, adjoin the zero probe and the $v(z)$, form their
degree-$r+2$ clique polynomial, apply the differential
operator of the field-weighted matroid basis polynomial,
and specialize the original variables to zero.  Its
normalized reverse is the dual-matroid polynomial in a
positive field, so the resulting probe quadratic $Q$ is
Lorentzian.  With a common positive normalization, its
bilinear values are
\[
 Q(0,0)=Z_h,\qquad Q(0,c)=Z_h\E F,\qquad
 Q(c,c)=Z_h\E(F^2-\|G\|^2),
\]
where $F=\sum_zc_z\Phi_z$ and
$G=\sum_zc_zv(z)\Phi_z$.  A quadratic form with at most
one positive eigenvalue satisfies
$Q(0,c)^2\ge Q(0,0)Q(c,c)$ whenever $Q(0,0)>0$,
also for signed $c$.  This proves
\eqref{eq:matroid-signed-probe}.  Possible zero diagonal
entries of the padded Lorentz matrix cause no difficulty;
the original occupations are multiaffine, and their positive
weights use only its unchanged off-diagonal entries.

Fix a real function $f$ on the bases.  For a subset $T$,
write $\Phi_T(z)=\prod_{i\in T}(1-z_i)$.  For every
$(r+1)$-set $T$ containing a base, set
\[
 Z_T=\sum_{S\in\mathcal B(M):S\subset T}\mu_h(S),\qquad
 m_T=\frac1{Z_T}\sum_{S\in\mathcal B(M):S\subset T}
                                      \mu_h(S)f(S).
\]
On the space of polynomials of coordinatewise degree at
most two there is a real linear functional $L$ with
\begin{equation}
 L\Phi_S=f(S),\qquad L\Phi_T=m_T,\qquad
 L(z_i\Phi_S)=0\quad(i\in S).
 \label{eq:matroid-interpolation-values}
\end{equation}
To verify consistency, the $\Phi_S$ have distinct squarefree
leading monomials of degree $r$, the $\Phi_T$ have distinct
squarefree leading monomials of degree $r+1$, and the
$z_i\Phi_S$ with $i\in S$ have distinct leading monomials
$z_i^2\prod_{j\in S\setminus\{i\}}z_j$.  These last
monomials have degree $r+1$ and a squared variable.  The
three families are therefore linearly independent.
For $j\notin S$, the identity
$z_j\Phi_S=\Phi_S-\Phi_{S\cup\{j\}}$ forces
\[
 L(z_j\Phi_S)=f(S)-m_{S\cup\{j\}}.
\]

Choose $0<\delta\le\sqrt{a/n}$ and
$Z=\{0,\delta,-\delta\}^n$.  Tensor-product quadratic
interpolation represents every linear functional on this
polynomial space as a real linear combination of evaluations
on $Z$.  Consequently there are coefficients $c_z$ such that,
simultaneously for every base $S$,
\[
 \sum_z c_z\Phi_z(S)=f(S),\qquad
 \sum_z c_z z_i\Phi_z(S)=
 \begin{cases}
 0,&i\in S,\\
 f(S)-m_{S\cup\{i\}},&i\notin S.
 \end{cases}
\]
Every grid probe is allowed in
\eqref{eq:matroid-signed-probe}.  It follows that
\begin{equation}
 \operatorname{Var}_{\mu_h}f
 \le\frac1a\E_{\mu_h}\sum_{j\notin S}
                   (f(S)-m_{S\cup\{j\}})^2.
 \label{eq:matroid-up-down-poincare}
\end{equation}
The reference law of the intermediate set $T$ is
$\pi_+(T)=Z_T/(n-r)$, and its conditional base law is
$\mu_h(S)/Z_T$.  Thus the right side is
\[
 \frac{n-r}{a}\E_{\pi_+}\operatorname{Var}(f(S)\mid T)
  =\frac{n-r}{a}\langle f,(I-K_+)f\rangle_{\mu_h}.
\]
This proves the up-down gap and reversibility follows from
the reference coupling.

The complement identity
\eqref{eq:uniform-clique-complement} depends only on the
pair weights, so it applies here as well.  With
$t_i=\prod_{j\ne i}A_{ij}$, the complemented law is a
clique Gibbs law on $M^*$ under fields
$-h_i-\log t_i$.  Applying the up-down result to the dual
matroid gives the down-up gap $a/r$ for the original law.
\end{proof}

The preceding argument also gives a coordinate-dependent
information budget.

\begin{corollary}[Anisotropic fixed-law transfer]
\label{cor:anisotropic-field-transfer}
In the setting of Theorem~\ref{thm:field-transfer}, suppose
that fixed constants $\kappa_i\ge1$ satisfy, at every field,
\[
 C_h\preceq B_h:=\bigoplus_i\kappa_iD_i(h).
\]
Then the fixed original law retains every matrix and quantum
comparison at block weights $c_i=\kappa_i^{-2}$, and at
every componentwise smaller weight vector.
\end{corollary}
\begin{proof}
In \eqref{eq:categorical-posterior-diffusion}, multiply the
observation coefficient of block $i$ by
$\kappa_i^{-1/2}$.  The posterior still stays in the
external-field family.  Its entropy absorption integrand is
$\sum_i(|\supp p_i|-1)/\kappa_i$, so its expected
point-mass time is at most $2\max_i\kappa_i H(\mu)$.
The bounded posterior martingales retain the exact original
terminal law.  Regularization and boundary passage are the
same as in Theorem~\ref{thm:field-transfer}.

Put $A_i=\diag_a(1/(\kappa_ip_{i,a}))$, omitting zero
probabilities.  The identity $BAB=B$ and $C\preceq B$
give $U=CAC\preceq C\preceq B$.  Also
$U_{ii}\succeq D_iA_iD_i=D_i/\kappa_i$.  Consequently
$U\preceq\bigoplus_i\kappa_i^2U_{ii}$, and the local
matrix criterion gives the asserted weights.  The same
cone accommodates every smaller weight vector.
\end{proof}

\begin{corollary}[Weighted complete information for the same Gaussian Gibbs law]
\label{cor:matroid-gibbs-complete}
In \eqref{eq:matroid-gibbs-law}, put
$a_i=1-\|u_i\|^2>0$, let $p_i=\E_hX_i$, and let
$C_h=\Cov_h X$.  Under every field,
\begin{equation}
 C_h\preceq2\diag_i\frac{p_i(1-p_i)}{a_i}.
 \label{eq:matroid-gibbs-normalized-covariance}
\end{equation}
The fixed law retains all matrix and quantum comparisons
at every binary-coordinate weight vector
\begin{equation}
 0\le c_i\le a_i^2/4.
 \label{eq:matroid-gibbs-complete-weights}
\end{equation}
The law is simultaneously $1$-subgaussian for the centered
physical sum $\sum_i u_i(X_i-p_i)$.
If $H$ is the span of its coefficient support differences,
it also has the coefficient subgaussian shape
\begin{equation}
 \Gamma=\frac12\short_H\diag_i(a_i^{-1}),\qquad
 \E_h e^{\langle\theta,X-p\rangle}
          \le e^{\langle\theta,\Gamma\theta\rangle/2}.
 \label{eq:weighted-coefficient-gaussian}
\end{equation}
In particular $X-p\cx N(0,C_{\rm sg}^2\Gamma)$ on
that same law.
\end{corollary}

\begin{proof}
Pad by $w_i=u_i\oplus\sqrt{a_i}\,e_i$ and use
$v(z)=0\oplus(z_i/\sqrt{a_i})_i$.  The same signed-probe
proof and interpolation give
\[
 \operatorname{Var}f
 \le\E\sum_{j\notin S}\frac{(f(S)-m_{S\cup\{j\}})^2}{a_j}
\]
for any chosen numbers $m_T$; consistency in
\eqref{eq:matroid-interpolation-values} did not require
them to be conditional means.  For
$f(S)=\sum_{i\in S}b_i$, choose
$m_T=\sum_{i\in T}b_i$.  Then
\[
 C_h\preceq\diag_i\frac{1-p_i}{a_i}.
\]
Apply the same argument to the complemented law to obtain
$C_h\preceq\diag_i(p_i/a_i)$.  Monotonicity and homogeneity
of the parallel sum give
\[
 \frac12C_h=C_h:C_h
 \preceq\diag_i(p_i/a_i):\diag_i((1-p_i)/a_i)
   =\diag_i\frac{p_i(1-p_i)}{a_i},
\]
which proves \eqref{eq:matroid-gibbs-normalized-covariance}
also for singular covariances.

Apply Corollary~\ref{cor:anisotropic-field-transfer} to
the binary coordinate blocks, with $\kappa_i=2/a_i$.
Equation~\eqref{eq:matroid-gibbs-normalized-covariance}
is exactly its covariance hypothesis after one-hot
embedding of each binary coordinate.  This proves
\eqref{eq:matroid-gibbs-complete-weights} on the unchanged
terminal law.  The physical conclusion is
Theorem~\ref{thm:occupation-physical-gibbs}.

Since $p_i(1-p_i)\le1/4$, the all-field coefficient
covariance is at most $\frac12\diag_i(a_i^{-1})$.
Its range lies in $H$, so the defining maximality of the
shorted operator bounds it by $\Gamma$.  Integrate the
log-partition Hessian along any coefficient field direction
to obtain \eqref{eq:weighted-coefficient-gaussian}, then
apply \cite[Theorem~0.1]{SongTalagrand} on $H$.
\end{proof}

\begin{theorem}[Rank-independent Gaussian comparison for all matroids]
\label{thm:all-matroid-joint-gaussian}
Let $x$ be any point of a matroid base polytope, let $F$
be its minimal face, let $H=\spanlin(F-F)$, and let $B$
be a physical map.  Let $R$ be the largest of the least
enclosing-ball radii of its columns within the nontrivial
matroid components of $F$, and let $\Delta$ be the physical
exchange diameter.  For every $0<\eta<1/2$, one base law
has mean $x$, preserves all tight constraints, retains
every matrix and quantum comparison at coordinate weight
$\eta/2$, and satisfies
\begin{equation}
 \E e^{\langle\theta,B(X-x)\rangle}
       \le e^{\sigma^2\|\theta\|^2/2},\qquad
 B(X-x)\cx N(0,C_{\rm sg}^2\sigma^2P_{B(H)}),
 \label{eq:all-matroid-full-gaussian}
\end{equation}
where
\begin{equation}
 \sigma^2=\frac{R^2}{1-\sqrt{2\eta}}
       \le\frac{\Delta^2}{2(1-\sqrt{2\eta})}.
 \label{eq:all-matroid-full-gaussian-constant}
\end{equation}
The bound is independent of the matroid rank, the number
of elements, and the physical dimension.
On that same law the coefficient error has subgaussian
variance $v^2=1/(2\sqrt{2\eta})$ on $H$, and
\begin{equation}
 X-x\cx C_{\rm sg}vG_H,\qquad
 \bigl(X-x,B(X-x)\bigr)
    \cx\sqrt2 C_{\rm sg}(vG_H,\sigma G_{B(H)}),
 \label{eq:all-matroid-joint-product-gaussian}
\end{equation}
where the two standard Gaussian vectors on the right are
independent.  Thus arbitrary joint convex objectives of
the coefficient and physical errors are also controlled
without changing the law.
\end{theorem}

\begin{proof}
Work on the matroid whose base polytope is $F$, and subtract
a separate enclosing-ball center $z_C$ on each component.
The physical centered error is unchanged, because each
component has fixed selected cardinality.  If $R=0$, use
an ordinary product-field matroid law with the prescribed
mean.  Otherwise put $a=\sqrt{2\eta}$ and
\[
 u_i=\frac{\sqrt{1-a}}R(b_i-z_{C(i)}).
\]
Then $1-\|u_i\|^2\ge a$.  Fit the prescribed mean by the
finite strictly convex field-fitting problem for the
positive Gibbs law \eqref{eq:matroid-gibbs-law} on $F$.
The mean lies in the relative interior of $F$, so a finite
field exists modulo its affine equations.  By
Corollary~\ref{cor:matroid-gibbs-complete}, this exact law
retains coordinate weight $a^2/4=\eta/2$.  Its normalized
physical sum is $1$-subgaussian, giving the first formula
in \eqref{eq:all-matroid-full-gaussian-constant}.
Componentwise Jung's bound gives $R^2\le\Delta^2/2$.
Apply the subgaussian convex-order theorem on $B(H)$.
Every subsequent matrix, quantum or convex test uses this
same law.

For the coefficient claim, the all-field covariance bound
is $C_h\preceq(2a)^{-1}P_H=v^2P_H$.
For any coefficient direction $\theta$ and physical
direction $\phi$, covariance Cauchy--Schwarz gives, under
every field,
\[
 \operatorname{Var}_h\bigl(\langle\theta,X\rangle
                        +\langle\phi,BX\rangle\bigr)
 \le2v^2\|P_H\theta\|^2+
                         2\sigma^2\|P_{B(H)}\phi\|^2.
\]
Integrate along the field direction $\theta+B^*\phi$.
This is a joint subgaussian comparison with block-diagonal
shape $2v^2P_H\oplus2\sigma^2P_{B(H)}$.
Applying \cite[Theorem~0.1]{SongTalagrand} on the product
space proves \eqref{eq:all-matroid-joint-product-gaussian}.
\end{proof}

\begin{corollary}[A fixed positive information weight]
\label{cor:all-matroid-one-sixteenth}
Every prescribed matroid base mean admits one law retaining
all matrix and quantum comparisons at coordinate weight
$1/16$, with coefficient subgaussian variance $1$ and
physical subgaussian variance $2R^2\le\Delta^2$.
The corresponding separate and joint full Gaussian
comparisons hold on that same law.
\end{corollary}
\begin{proof}
Take $a=1/2$, equivalently $\eta=1/8$, in
Theorem~\ref{thm:all-matroid-joint-gaussian}.
\end{proof}

The down-up update of \eqref{eq:matroid-gibbs-law}, after
retaining $T$, adds a feasible element $j$ with weight
$e^{h_j}\prod_{i\in T}A_{ij}$.  Feasibility is checked by
a matroid independence oracle.  Thus the explicit law has
a local sampler after field fitting, and
\eqref{eq:matroid-gibbs-walk-gaps} supplies its spectral
mixing bound.  More explicitly, set
$\pi_{\min}=\min_{S\in\mathcal B(M)}\mu_h(S)>0$.
The down-up operator is positive semidefinite, being the
composition of conditional deletion with its adjoint.
For any starting base, its total-variation distance after
$t$ steps is therefore at most
\begin{equation}
 \frac12\sqrt{\pi_{\min}^{-1}-1}\,(1-a/r)^t
 \le\frac1{2\sqrt{\pi_{\min}}}\,e^{-at/r}.
 \label{eq:matroid-gibbs-spectral-mixing}
\end{equation}
This follows from the $L_2(\mu_h)$ gap and
\eqref{eq:matroid-gibbs-walk-gaps}; no relative-entropy
contraction for this reweighted law is asserted.
The interpolation grid is a proof device;
the sampler does not enumerate that grid or the bases.

The signed-probe and interpolation arguments also apply
to a homogeneous multiaffine starting polynomial $q$ whose
complement is Lorentzian.  To apply the complement argument
as well, it suffices that both $q$ and its complement are
Lorentzian.  The resulting clique-reweighted law then has
the same all-field walk, covariance and complete-information
conclusions.  The reweighted generating polynomial itself
need not be Lorentzian.

The interval $0<\eta<1/2$ is a conclusion of this construction,
not an obstruction at $\eta=1/2$.  The full all-matroid
Gaussian target remains the interval $0<\eta<1$ with scale
$\Delta^2/(1-\eta)$.  At the unperturbed value $u_i=0$,
the normalized covariance calculation has constant $2$,
and the posterior transfer supplies coordinate weight
$1/4$; the original Lorentzian complete theorem supplies
$1/2$.  Retaining the latter coefficient quantitatively
under the physical reweighting is the remaining step in
this explicit-law route.

\section{Hard events, prescribed means and information}\label{sec:repair}
The preceding laws can be conditioned on a hard event. The
selected mean must then be restored. The same construction keeps
track of the information cost.

\begin{theorem}[Information through mean repair]\label{thm:repair}
Suppose for every $z\in P$ a mean-$z$ vertex law $\mu_z$ obeys
\eqref{eq:matrix-bl} at fixed weights $c_j$, and
\[
 \mu_z\{A(V-z)\in K\}\ge\alpha>0,
\]
where $K$ is closed, convex and symmetric. Every $x\in P$ has a
vertex law $\nu$ of mean $x$, supported in its minimal face,
for which $A(V-x)\in2K$ and
\begin{equation}
 H(\nu)\ge\sum_jc_jH(p_j(x))-\log(1/\alpha).
 \label{eq:repair-entropy}
\end{equation}
There is one point $z^*\in P$ such that all matrix tests satisfy
\begin{equation}
 \E_\nu\tr e^{J+\sum_jc_j\log F_j(Y_j)}
 \le\alpha^{-1}\tr e^{J+\sum_jc_j\log\sum_a p_j(z^*)_aF_j(a)}.
 \label{eq:repair-matrix}
\end{equation}
For every classical--quantum state with classical marginal $\nu$,
\begin{equation}
 \sum_jc_jI(Y_j:Q)\le I(V:Q)+\log(1/\alpha).
 \label{eq:repair-quantum}
\end{equation}
\end{theorem}
\begin{proof}
Triangulate the minimal face of $x$, respecting its faces, with
mesh tending to zero. At each triangulation vertex $z_j$,
condition $\mu_{z_j}$ on its good event and let $t_j$ be the
selected mean. Affine interpolation of $z_j\mapsto t_j$ maps
every face into itself and is onto. Its boundary map is
homotopic to the identity through their straight-line homotopy,
so it has degree one. Apply the same argument inside a boundary
face when needed.

Choose a simplex whose interpolated image contains $x$. Mix its
selected laws with the corresponding barycentric weights, and
mix the unselected laws with the same weights. Along one
subsequence their laws converge to $\nu,\mu^*$, while all source
vertices converge to a common $z^*$. Then
\begin{equation}
 \E_\nu V=x,\quad\E_{\mu^*}V=z^*,\quad
 \nu\le\alpha^{-1}\mu^*,\quad
 A(V-z^*)\in K\quad(\nu\text{-a.s.}).
 \label{eq:common-domination}
\end{equation}
The final hard support follows because $A(x-z^*)\in K$.
Each matrix test passes through the same finite-law limit,
proving \eqref{eq:repair-matrix}.

The atom inequality for $\mu^*$ gives
\[
 \nu(v)\le\alpha^{-1}\prod_jp_j(z^*)_{\ell_j(v)}^{c_j}.
\]
Average its negative logarithm under $\nu$. Cross-entropy is
entropy plus relative entropy, so
\[
 H(\nu)\ge\sum_jc_j\{H(p_j(x))+
                D(p_j(x)\Vert p_j(z^*))\}-\log(1/\alpha),
\]
which proves \eqref{eq:repair-entropy}, including boundary
coordinates by the limiting atom inequality.
For quantum states, use the Gibbs proof of
Theorem~\ref{thm:quantum} with the reference
$\nu\otimes\rho_Q$ and partition bound $\alpha^{-1}$.
This gives the same sum of marginal relative entropies with
reference $p_j(z^*)\otimes\rho_Q$. If the classical marginal is
$\nu$, these equal $I(Y_j:Q)+D(p_j(x)\Vert p_j(z^*))$.
Drop the nonnegative last terms. Singular states follow by the
same common positive regularization as before.
\end{proof}

\begin{proposition}[A common Gaussian reference through selection]
\label{prop:gaussian-repair}
If the source laws in Theorem~\ref{thm:repair} also satisfy
$L(V-z)\cx G_\Sigma$ for one fixed centered Gaussian, then the
same repaired law satisfies
\begin{equation}
 L(V-x)\cx C\sqrt{\log(2/\alpha)}\,G_\Sigma.
 \label{eq:rare-gaussian}
\end{equation}
Its common shift $m=L(x-z^*)$ obeys
\begin{equation}
 m\in\beta(\alpha)\Sigma^{1/2}B_2,\qquad
 \beta(\alpha)=\frac{\varphi(\Phi^{-1}(\alpha))}{\alpha},
 \quad\beta(1)=0,
 \label{eq:trim-shift}
\end{equation}
where $\varphi,\Phi$ are the standard Gaussian density and
cdf. If $A=RL$, the hard support improves to
\[
 A(V-x)\in K-Rm
 \subset K+\bigl(K\cap\beta(\alpha)
                    (R\Sigma R^*)^{1/2}B_2\bigr).
\]
One joint covariance controls all shifts and retains every
independent block of the reference.
\end{proposition}
\begin{proof}
Under $\mu^*$ put $W=L(V-z^*)$. Common domination
\eqref{eq:common-domination} gives, for every scalar projection
with variance proxy $s^2$, the selected tail
\[
 \PP_\nu\{|Z|>t\}\le\min\{1,(2/\alpha)e^{-t^2/(2s^2)}\}.
\]
Writing $\ell=\log(2/\alpha)$, integration yields
\[
 \E_\nu e^{Z^2/(10\ell s^2)}
 \le e^{1/5}\{1+(5\ell-1)^{-1}\}<2.
\]
Symmetrization with an independent copy and expansion of even
moments give
$\E_\nu e^{t(Z-\E Z)}\le e^{80\ell t^2s^2}$.
Apply the subgaussian convex-order theorem on $\ran\Sigma$ to
obtain \eqref{eq:rare-gaussian}; singular directions vanish.

For each unit direction, domination and the convex call test give
\[
 \langle u,m\rangle\le
 \inf_t\{t+\alpha^{-1}\E(sG-t)_+\}=s\beta(\alpha).
\]
The minimum occurs at $t=s\Phi^{-1}(1-\alpha)$. This proves the
joint ellipsoidal bound. The selected support already gives
$Rm\in K$, proving the refined hard set. At $\alpha=1$ the
original comparison is retained and the shift is zero.
\end{proof}

The square-root logarithmic cost has the right order. A uniform
sign vector is dominated in convex order by
$\sqrt{\pi/2}\,G_n$. Condition it on its two constant signings,
an event of probability $2^{1-n}$. The conditional variance in
the normalized all-ones direction is $n$, forcing a Gaussian
scale of order $\sqrt{\log(1/\alpha)}$.

\section{The scalar information frontier and complete extensions}
\subsection{A terminal-law martingale representation question}
\begin{question}\label{question:representation}
Let $P$ be a binary polytope and let $c$ satisfy its weighted
edge criterion. Suppose a prescribed vertex law $\mu$ of mean
$x$ satisfies every matrix inequality \eqref{eq:matrix-bl} at
weights $c$. Must $\mu$ be the terminal law of a continuous
martingale in $P$ whose covariance satisfies
$U\preceq\diag(U_{ii}/c_i)$?
\end{question}
The forward implication is Theorem~\ref{thm:local}. A converse
would characterize which full matrix comparisons arise from a
local feasible motion, while retaining the terminal law itself.

\subsection{The full scalar information--Gaussian frontier}
\label{subsec:scalar-information-gaussian-frontier}

The same explicit Gibbs family already attains the full scalar
information interval.  Its information coefficient is linear in
the covariance slack.  We state this consequence separately,
including the nonuniform weights and the joint Gaussian comparison.

\begin{lemma}[Weighted scalar transfer]
\label{lem:weighted-scalar-field-transfer}
In the finite-alphabet setting of
Theorem~\ref{thm:field-transfer}, suppose that constants
$\kappa_i\ge1$ satisfy
\[
 C_h\preceq\bigoplus_i\kappa_iD_i(h)
 \qquad\text{under every external field.}
\]
Then, for every $0\le c_i\le\kappa_i^{-1}$, the fixed law
$\mu$ and all its field tilts satisfy
\begin{equation}
 \E_\mu\prod_i f_i(Y_i)^{c_i}
 \le\prod_i\bigl(\E_\mu f_i(Y_i)\bigr)^{c_i}
 \qquad(f_i:S_i\longrightarrow(0,\infty)).
 \label{eq:weighted-scalar-field-bl}
\end{equation}
Equivalently, every probability law $\nu$ supported on
$\supp\mu$ satisfies
\begin{equation}
 D(\nu\Vert\mu)\ge\sum_i c_iD(\nu_i\Vert p_i).
 \label{eq:weighted-scalar-field-kl}
\end{equation}
More generally, for every finite classical register $Q$ and
every joint law $\nu_{YQ}$ with that support,
\begin{equation}
 D(\nu_{YQ}\Vert\mu\otimes\nu_Q)
 \ge\sum_i c_i
       D(\nu_{Y_iQ}\Vert p_i\otimes\nu_Q).
 \label{eq:weighted-scalar-field-side-information}
\end{equation}
When the $Y$-marginal is $\mu$, this gives
$I(Y:Q)\ge\sum_i c_iI(Y_i:Q)$.
\end{lemma}

\begin{proof}
Delete labels of zero probability and omit blocks with $c_i=0$.
Let
\[
 g(z)=\E_\mu\prod_i z_{i,Y_i},\qquad
 L(z)=\log g\bigl((z_{i,a}^{c_i})_{i,a}\bigr).
\]
At a positive point $z$, the induced source law is an
external-field tilt.  In a real direction $v$, put
$t_{i,a}=v_{i,a}/z_{i,a}$.  Direct differentiation gives
\[
 D^2L(z)[v,v]
 =\operatorname{Var}_h\!\left(\sum_i c_it_{i,Y_i}\right)
       -\sum_i c_i\E_h t_{i,Y_i}^2.
\]
The assumed covariance bound and $\kappa_ic_i\le1$ imply
\[
 \operatorname{Var}_h\!\left(\sum_i c_it_{i,Y_i}\right)
 \le\sum_i\kappa_ic_i^2
                     \operatorname{Var}_h(t_{i,Y_i})
 \le\sum_i c_i\E_h t_{i,Y_i}^2.
\]
Thus $L$ is concave.  Its tangent inequality at $\one$ is
\[
 L(z)\le\sum_{i,a}c_ip_{i,a}(z_{i,a}-1).
\]
Substitute $z_{i,a}=f_i(a)/(\E_\mu f_i(Y_i))$.
The right side vanishes, proving
\eqref{eq:weighted-scalar-field-bl}.  The same argument
starts at any field tilt.

For \eqref{eq:weighted-scalar-field-kl}, first use positive
marginal likelihood ratios $f_i=\nu_i/p_i$.  The variational
formula for relative entropy and
\eqref{eq:weighted-scalar-field-bl} give
\[
 D(\nu\Vert\mu)
 \ge\E_\nu\sum_i c_i\log f_i(Y_i)
          -\log\E_\mu\prod_i f_i(Y_i)^{c_i}
 \ge\sum_i c_iD(\nu_i\Vert p_i).
\]
Approximation treats zero probabilities.  Conversely, the
variational formula and the individual inequalities
$\E_{\nu_i}\log f_i-D(\nu_i\Vert p_i)
 \le\log\E_{p_i}f_i$ give
\eqref{eq:weighted-scalar-field-bl} from
\eqref{eq:weighted-scalar-field-kl}.
Finally, apply the latter inequality to each conditional law
$\nu_{Y\mid Q=q}$ and average over $q$.
\end{proof}

\begin{theorem}[The optimal-order scalar information--Gaussian frontier]
\label{thm:all-matroid-scalar-gaussian-frontier}
Let $x$ belong to a matroid base polytope, let $F$ be its
minimal face, let $H=\spanlin(F-F)$, and let $B$ be a
physical map.  Write $R$ for the largest least enclosing-ball
radius of the columns of $B$ within a nontrivial matroid
component of $F$, and write $\Delta$ for the physical
exchange diameter; set $R=0$ if there is no nontrivial
component.  For every
\[
                         0<c<\frac12
\]
there is one base law $\mu$ with mean $x$, supported on $F$,
such that all of the following hold on that same law.

For every family of positive scalar functions
$f_i:\{0,1\}\longrightarrow(0,\infty)$,
\begin{equation}
 \E_\mu\prod_i f_i(X_i)^c
       \le\prod_i(\E_\mu f_i(X_i))^c.
 \label{eq:scalar-frontier-bl}
\end{equation}
For every probability law $\nu$ on the supported bases,
\begin{equation}
 D(\nu\Vert\mu)
       \ge c\sum_iD(\nu_i\Vert\operatorname{Bern}(x_i)),
 \label{eq:scalar-frontier-kl}
\end{equation}
and the full classical-side-information version
\eqref{eq:weighted-scalar-field-side-information} holds
with all coordinate weights equal to $c$.

The physical and coefficient errors are subgaussian with
variance proxies
\begin{equation}
 \sigma^2=\frac{R^2}{1-2c}
       \le\frac{\Delta^2}{2(1-2c)},\qquad
                         v^2=\frac1{4c},
 \label{eq:scalar-frontier-variance-proxies}
\end{equation}
respectively.  In particular,
\begin{align}
 B(X-x)&\cx C_{\rm sg}\sigma G_{B(H)},\\
 X-x&\cx C_{\rm sg}vG_H,\\
 \bigl(X-x,B(X-x)\bigr)
   &\cx\sqrt2 C_{\rm sg}(vG_H,\sigma G_{B(H)}),
 \label{eq:scalar-frontier-joint-convex-order}
\end{align}
where the Gaussian vectors in the last comparator are
independent.  The law also retains every complete matrix
and quantum comparison at coordinate weight $c^2$.
All scalar, matrix, quantum and convex tests may be chosen
after the law has been fixed.

The reciprocal-slack order $(1-2c)^{-1}$ is necessary
uniformly over matroids and prescribed means, even for a
one-dimensional physical map.  At $c=1/2$ no finite
universal physical covariance bound exists, already for
complete-graph spanning trees.
\end{theorem}

\begin{proof}
Work on the matroid whose base polytope is $F$.  Choose
enclosing-ball centers $z_C$ for its components, and put
$a=2c$.  If $R>0$, set
\[
       u_i=\frac{\sqrt{1-a}}R(b_i-z_{C(i)}).
\]
The subtraction leaves $B(X-x)$ unchanged, since each
component has fixed selected cardinality.  Fit mean $x$
by an external field of the positive clique Gibbs law
\eqref{eq:matroid-gibbs-law}.  A finite field exists modulo
the affine equations of $F$, since $x\in\operatorname{relint}F$.
This choice depends on the matroid, $x$, $B$ and $c$.

Corollary~\ref{cor:matroid-gibbs-complete} gives under
every field
\[
 C_h\preceq\frac2a\diag_i(p_i(1-p_i)).
\]
Apply Lemma~\ref{lem:weighted-scalar-field-transfer} to
the binary one-hot blocks.  Its scalar coefficient is
$a/2=c$, proving \eqref{eq:scalar-frontier-bl},
\eqref{eq:scalar-frontier-kl}, and the classical-side-information
claim.  The complete coefficient supplied by
Corollary~\ref{cor:matroid-gibbs-complete} is
$a^2/4=c^2$.

The normalized physical sum is $1$-subgaussian under
every field by Theorem~\ref{thm:occupation-physical-gibbs}.
Rescaling gives the physical proxy in
\eqref{eq:scalar-frontier-variance-proxies}.  The same
all-field coefficient covariance bound gives
$C_h\preceq(2a)^{-1}P_H=(4c)^{-1}P_H$.
Integrating the log-partition Hessian gives the coefficient
subgaussian bound.  Under every field, covariance
Cauchy--Schwarz also gives
\[
 \operatorname{Var}_h\bigl(\langle\theta,X\rangle
                           +\langle\phi,BX\rangle\bigr)
 \le 2v^2\|P_H\theta\|^2
       +2\sigma^2\|P_{B(H)}\phi\|^2.
\]
Integrate along the field direction $\theta+B^*\phi$.
The resulting joint subgaussian shape is
$2v^2P_H\oplus2\sigma^2P_{B(H)}$; applying
\cite[Theorem~0.1]{SongTalagrand} proves all three
convex-order statements.  Componentwise Jung's bound
gives $R^2\le\Delta^2/2$.

If $R=0$, the physical error is zero.  Use an ordinary
product-field matroid law with mean $x$.  The Lorentzian
theorem supplies complete coordinate weight $1/2$, and
the same covariance calculation with $a=1$ supplies
coefficient variance $1/2\le v^2$.

The entropy lower bound
\eqref{eq:frontier-entropy-variance} used only classical
side information.  Substituting $\eta=2c$ shows that a
uniform variance cap at exchange diameter one is at least
$[32\pi e(1-2c)]^{-1}$.  A subgaussian variance proxy
must dominate covariance, so the same order is necessary
here.  The endpoint argument in
Corollary~\ref{cor:complete-graph-information-endpoint}
also uses only Shannon entropy and proves the last claim.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=24cm,y=.58cm,>=Stealth,font=\small]
 \fill[Pale] (0,0) rectangle (.5,8);
 \foreach \yy in {1,2,4,6,8}{
  \draw[white,line width=.8pt] (0,\yy)--(.5,\yy);
  \draw[Ink] (-.003,\yy)--(0,\yy);
  \node[anchor=east,text=Ink] at (-.006,\yy){$\yy$};
 }
 \draw[->,Ink] (0,0)--(.53,0)
       node[anchor=west]{$c$};
 \draw[->,Ink] (0,0)--(0,8.5);
 \node[anchor=south west,text=Ink] at (0,8.55)
       {Physical subgaussian variance proxy divided by $R^2$};
 \foreach \xx/\lab in {.125/{1/8},.25/{1/4},.375/{3/8},.5/{1/2}}{
  \draw[Ink] (\xx,0)--(\xx,-.13);
  \node[anchor=north,text=Ink] at (\xx,-.2){$\lab$};
 }
 \node[anchor=north east,text=Ink] at (-.002,-.2){$0$};
 \draw[Purple!70,densely dashed] (.25,0)--(.25,8.15);
 \draw[Coral!75,densely dotted] (.5,0)--(.5,8.15);
 \begin{scope}
  \clip (0,0) rectangle (.5,8);
  \draw[Teal,line width=1.2pt,domain=0:.455,samples=140]
           plot(\x,{1/(1-2*\x)});
  \draw[Purple,line width=1.2pt,domain=0:.215,samples=180]
           plot(\x,{1/(1-2*sqrt(\x))});
 \end{scope}
 \draw[->,Teal,line width=1.2pt] (.431,7.25)--(.4375,8);
 \draw[->,Purple,line width=1.2pt] (.1873,7.45)--(.1914,8);
 \node[anchor=west,text=Purple,fill=white,inner sep=3pt]
       at (.025,5.6){Complete: $\displaystyle\frac1{1-2\sqrt c}$};
 \node[anchor=west,text=Teal,fill=white,inner sep=3pt]
       at (.285,3.6){Scalar: $\displaystyle\frac1{1-2c}$};
 \node[align=center,text=Purple,fill=white,inner sep=3pt]
       at (.275,7){Current complete\\proof boundary};
 \draw[->,Purple!70] (.268,6.45)--(.25,5.7);
 \node[anchor=west,align=left,text=Ink,fill=white,inner sep=3pt]
       at (.27,1.05){Complete target: $O((1-2c)^{-1})$};
\end{tikzpicture}
\caption{Proved rank-independent physical subgaussian proxies
for every matroid, shown for $R>0$.  The scalar curve covers the full interval
$c<1/2$; the displayed complete matrix and quantum curve is
proved for $c<1/4$.  The line at $1/4$ marks the range of that
complete construction and does not assert an obstruction.
The remaining complete target has reciprocal-slack order
throughout $c<1/2$.  The curves are truncated at height $8$.}
\label{fig:scalar-complete-gaussian-frontiers}
\end{figure}

\begin{corollary}[Nonuniform scalar information budgets]
\label{cor:weighted-scalar-gaussian-frontier}
In the fixed clique law \eqref{eq:matroid-gibbs-law}, put
$a_i=1-\|u_i\|^2>0$.  The same law retains all scalar
Brascamp--Lieb and classical relative-entropy inequalities
at every weight vector
\[
                         0\le c_i\le a_i/2,
\]
as well as all complete matrix and quantum inequalities at
weights $0\le d_i\le a_i^2/4$.  Its physical sum remains
$1$-subgaussian, and its coefficient shape remains
\eqref{eq:weighted-coefficient-gaussian}.

In particular, prescribe $0<c_i<1/2$, choose a center
$z_C$ in each matroid component of the minimal face, and
let $s>0$ satisfy
\begin{equation}
     \|b_i-z_{C(i)}\|^2\le s^2(1-2c_i)
                         \quad\text{for every active }i.
 \label{eq:weighted-scalar-radius-budget}
\end{equation}
There is one prescribed-mean law with physical subgaussian
variance $s^2$, scalar information weights $c_i$, complete
information weights $c_i^2$, and coefficient subgaussian
shape at most
\[
                  \frac14\short_H\diag_i(c_i^{-1}).
\]
Writing $\Gamma_c=\frac14\short_H\diag_i(c_i^{-1})$,
the joint comparison is explicitly
\[
 (X-x,B(X-x))\cx\sqrt2 C_{\rm sg}
       (\Gamma_c^{1/2}G_H,sG_{B(H)}),
\]
with independent Gaussian components.  The separate
comparisons have constant $C_{\rm sg}$.  Coordinates fixed
on the minimal face can be omitted throughout.
\end{corollary}

\begin{proof}
Use \eqref{eq:matroid-gibbs-normalized-covariance} and
Lemma~\ref{lem:weighted-scalar-field-transfer}, with
$\kappa_i=2/a_i$.  For the second assertion take
$u_i=(b_i-z_{C(i)})/s$, so that $a_i\ge2c_i>0$,
and fit the prescribed mean on its minimal face.
The coefficient shape follows from monotonicity of the
shorted operator in \eqref{eq:weighted-coefficient-gaussian}.
The joint conclusion follows from the covariance
Cauchy--Schwarz argument in
Theorem~\ref{thm:all-matroid-scalar-gaussian-frontier}.
\end{proof}

\begin{corollary}[Quantum inputs with commuting coordinate marginals]
\label{cor:commuting-marginal-scalar-frontier}
Every scalar information inequality above also holds at
its stated scalar weights for a classical--quantum input
whose one-coordinate blocks $\rho_{X_i=a,Q}$ commute
pairwise over all $i,a$.  The full blocks $\rho_{X=x,Q}$
need not commute.
\end{corollary}

\begin{proof}
Pinch the quantum register in a common eigenbasis of the
one-coordinate blocks.  This channel preserves every
one-coordinate marginal and their common sum $\rho_Q$.
Quantum data processing decreases the full relative
entropy on the left.  The pinched state is classical, so
\eqref{eq:weighted-scalar-field-side-information} applies
with the unchanged right side.
\end{proof}

\subsection{Complete deletion: a perturbation bound and the remaining reduction}
\label{subsec:complete-deletion-reduction}

The following bounded-density comparison is the channel
analogue of the entropy comparison used in the
Holley--Stroock perturbation principle
\cite{HolleyStroock}.  We give its matrix proof, since the
same constant is needed uniformly in the quantum dimension.
For a finite reference law $\pi$, write
\[
 H_\pi(F)=\E_\pi\tr(F\log F)
              -\tr\bigl((\E_\pi F)\log(\E_\pi F)\bigr).
\]
For a classical channel $K$ from $X$ to $Y$, let
$K_\pi F(y)=\E_\pi[F(X)\mid Y=y]$ under the coupling
$\pi(x)K(y\mid x)$.

\begin{lemma}[Bounded-density comparison of complete entropy contraction]
\label{lem:complete-channel-density-comparison}
Suppose that $\mu_0$ is positive on a finite support and
that, for every positive semidefinite matrix function $F$
of every finite size,
\[
 H_{\mu_0K}(K_{\mu_0}F)\le\beta_0H_{\mu_0}(F),
                         \qquad 0\le\beta_0\le1.
\]
Let $\mu=w\mu_0/Z$, where
$0<m\le w\le M<\infty$ on that support.  Then
\begin{equation}
 H_{\mu K}(K_\mu F)
 \le\left[1-\frac mM(1-\beta_0)\right]H_\mu(F).
 \label{eq:complete-channel-density-comparison}
\end{equation}
Equivalently, the same coefficient contracts full
classical--quantum relative entropy under $K\otimes\mathrm{id}_Q$,
with the reference $\mu\otimes\rho_Q$ and the actual
quantum marginal $\rho_Q$.
\end{lemma}

\begin{proof}
For positive matrices put
\[
 \widehat D(A\Vert B)
  =\tr\bigl(A(\log A-\log B)-A+B\bigr)\ge0.
\]
The matrix mean minimizes expected Bregman divergence, so
\begin{align*}
 H_\pi(F)&=\inf_{A>0}\E_\pi\widehat D(F(X)\Vert A),\\
 H_\pi(F)-H_{\pi K}(K_\pi F)
   &=\inf_{(A_y>0)_y}
      \E_{\pi(x)K(y\mid x)}\widehat D(F(X)\Vert A_y).
\end{align*}
Indeed, each expression at any proposed matrix mean equals
the expression at the actual mean plus its nonnegative
relative entropy from the proposed mean.  Regularization
treats singular values.

Set $\ell=m/Z$ and $u=M/Z$, and denote the second
functional by $L_\pi(F)$.  Nonnegativity of
$\widehat D$ and the two infimum representations give
\[
 \ell H_{\mu_0}(F)\le H_\mu(F)\le uH_{\mu_0}(F),
 \qquad L_\mu(F)\ge\ell L_{\mu_0}(F).
\]
Consequently
\[
 L_\mu(F)\ge\ell(1-\beta_0)H_{\mu_0}(F)
       \ge\frac\ell u(1-\beta_0)H_\mu(F).
\]
Since $\ell/u=m/M$, this is
\eqref{eq:complete-channel-density-comparison}.
For the relative-entropy form, write
$\rho_{XQ}=\sum_x\mu(x)|x\rangle\langle x|\otimes F(x)$.
Both matrix means are $\rho_Q$, so the two entropies are
exactly the input and output relative entropies.
\end{proof}

\begin{corollary}[Complete one-particle contraction in rank two]
\label{cor:rank-two-clique-complete-deletion}
Let $M$ have rank two, let $0<a\le1$, and let
$\|u_i\|^2\le1-a$.  Under every external field, the
clique law \eqref{eq:matroid-gibbs-law} satisfies
\begin{equation}
 D\bigl((D_{2\to1}\otimes\mathrm{id}_Q)\rho
       \Vert\mu_1\otimes\rho_Q\bigr)
 \le\beta_2(a)D(\rho\Vert\mu\otimes\rho_Q),
 \qquad
 \beta_2(a)=\frac{4-3a}{2(2-a)}\le\frac1{2a^2}.
 \label{eq:rank-two-clique-complete-deletion}
\end{equation}
Here $D_{2\to1}$ retains a uniformly chosen element of
the selected base, $\mu_1=\mu D_{2\to1}$, and $\rho$
is any classical--quantum input supported on the bases.
The quantum dimension and the input classical marginal
are unrestricted.
\end{corollary}

\begin{proof}
Compare with the ordinary product-field matroid law
$\mu_0(S)\propto\ind_{S\in\mathcal B(M)}e^{\sum_{i\in S}h_i}$.
Its complete deletion coefficient is $1/2$ by
\cite[Theorem~2.1]{ErcanLorentzian}.  Since a base has two
elements, the remaining weight is a single factor
\[
 w(\{i,j\})=1-\langle u_i,u_j\rangle\in[a,2-a].
\]
Lemma~\ref{lem:complete-channel-density-comparison} gives
$\beta_2(a)=1-a/[2(2-a)]$.
Finally,
\[
 2-a-a^2(4-3a)=(1-a)^2(3a+2)\ge0,
\]
which proves the second bound.  The comparison absorbs
any external field into $\mu_0$, so its constants are
uniform over all fields.
\end{proof}

\begin{proposition}[A sufficient one-particle bridge to the full complete frontier]
\label{prop:complete-deletion-bridge}
Fix $0<a<1$.  Suppose a rank-$r$ clique law on $n$
elements and its complement satisfy, for every finite
quantum register and every supported input, the complete
one-particle contraction bounds
\begin{equation}
 \beta_+\le\frac1{a^2r},\qquad
 \beta_-\le\frac1{a^2(n-r)},
 \label{eq:desired-complete-deletion-bounds}
\end{equation}
with a zero-cardinality side omitted.  Then the original
law retains every complete matrix and quantum comparison
at coordinate weight $a^2/2$.

If \eqref{eq:desired-complete-deletion-bounds} holds for
every matroid clique law with $\|u_i\|^2\le1-a$, then
every prescribed matroid mean has a same-law complete
Gaussian comparison for every $0<c<1/2$, with physical
subgaussian variance
\begin{equation}
 \frac{R^2}{1-\sqrt{2c}}
       \le\frac{2R^2}{1-2c}
       \le\frac{\Delta^2}{1-2c}.
 \label{eq:deletion-bridge-gaussian-scale}
\end{equation}
\end{proposition}

\begin{proof}
Write the input blocks as $\rho_S$, with sum $\rho_Q$,
and set
\[
 R_i^+=\sum_{S\ni i}\rho_S,\qquad
 R_i^-=\rho_Q-R_i^+,\qquad p_i=\mu\{i\in S\}.
\]
The selected-label channel has blocks $R_i^+/r$ and
reference probabilities $p_i/r$.  Its output relative
entropy $D_+$ therefore satisfies
\[
 rD_+=\sum_i\tr R_i^+
          \bigl(\log R_i^+-\log(p_i\rho_Q)\bigr).
\]
The absent-label channel similarly gives
\[
 (n-r)D_-=\sum_i\tr R_i^-
          \bigl(\log R_i^--\log((1-p_i)\rho_Q)\bigr).
\]
Their sum is exactly
$\sum_iD(\rho_{X_iQ}\Vert\operatorname{Bern}(p_i)\otimes\rho_Q)$.
Using \eqref{eq:desired-complete-deletion-bounds} bounds
this sum by $2a^{-2}D(\rho\Vert\mu\otimes\rho_Q)$.
This is the complete relative-entropy inequality at weight
$a^2/2$; Lemma~\ref{lem:entropy-to-matrix} gives every
matrix offset.

For the conditional programme consequence, use the same
normalized physical columns and field fitting as before,
with $a=\sqrt{2c}$.  The occupation theorem gives physical
subgaussian variance $R^2/(1-a)$, proving
\eqref{eq:deletion-bridge-gaussian-scale}.
\end{proof}

Each individual channel bound in
Proposition~\ref{prop:complete-deletion-bridge} is proved
above when its source has rank two and is automatic in
rank one.  Thus the selected-label assertion is known at
rank at most two, and the absent-label assertion at corank
at most two.  Their simultaneous validity for unrestricted
rank and corank remains open.  Conditioning
a clique law on a fixed selected set preserves the clique
form: the cross factors become external fields on the
contracted matroid.  Uniform deletion also averages over
unobserved completions, and that averaging is an additional
operation.  The rank-two argument alone does not establish
the required bounds for every retained two-particle link.

Even assuming a common two-particle coefficient
$\beta_2(a)$ for all those links, the direct entropy-profile
recursion gives only
\[
 H_{j+1}-H_j\ge t(H_j-H_{j-1}),\qquad
 t=\frac{1-\beta_2(a)}{\beta_2(a)}=\frac a{4-3a},
 \qquad
 H_1\le\frac{1-t}{1-t^r}H_r.
\]
For fixed $a<1$ the last coefficient has a positive limit
as $r\to\infty$, whereas
\eqref{eq:desired-complete-deletion-bounds} requires order
$1/r$.  A proof of the complete bridge therefore needs
more than this direct recursion.

The broader scalar-to-matrix question is also present in
the theory of matrix entropy ribbons.  Wang and Gohari
\cite[Theorem~19 and Section~VII]{WangGohariMatrixRibbon}
characterize matrix strong-data-processing constants by
matrix ribbon boundaries and leave open whether matrix
dimensions can strictly increase those constants for
functions in the matrix entropy subadditivity class.
Their separation example lies outside that class, so it
does not decide the $t\log t$ transfer asked for here.
The all-field covariance hypothesis and the clique
structure are additional assumptions in the present
programme.

\section{Common polynomial Gaussian channels for the physical law}
\label{sec:gaussian-polynomial-channels}

The laws selected for physical error also admit a common comparison
for nonlinear observables.  The comparison retains the source law,
its prescribed mean and its information inequalities.  The analytic
construction is the Gaussian posterior and polynomial-inversion
method of \cite{ErcanPosteriorEntropy,ErcanCommonComparison}.
We give the construction and its entropy calculation here.

For a convex function $\Phi$ and a positive matrix-valued function
$F$, write
\[
 H_\nu^\Phi(F)=\E_\nu\tr\Phi(F)
                   -\tr\Phi(\E_\nu F),\qquad
 \mathcal Q_A^\Phi(U,V)=\tr\bigl(U D\Phi'_A[V]\bigr).
\]
For logarithmic entropy $\Phi(t)=t\log t$, omit the superscript;
then $\mathcal Q$ is the BKM form.  The matrix entropy class used
below consists of those $\Phi$ for which the Hessian form
$(A,U)\mapsto\mathcal Q_A^\Phi(U,U)$ is jointly convex in every
matrix dimension, with the usual continuous extensions at the
boundary.  It includes logarithmic and trace-power entropies
$\Phi(t)=t^p$, $1<p\le2$ \cite{ChenTropp}.
The derivative $D_H^kP$ is the ordinary symmetric $k$th derivative
along $H$, including its usual factorials.

\begin{lemma}[One Gaussian posterior channel in all degrees]
\label{lem:boolean-posterior-polynomial}
Let $\mu$ be a law on a finite subset of $\{0,1\}^n$, with affine
hull $x_0+H$.  Suppose a positive diagonal matrix $D$ satisfies
\begin{equation}
 \Cov_{\mu_h}(X)\preceq D
 \quad\text{for every external field }h.
 \label{eq:polynomial-all-field-envelope}
\end{equation}
Put $\Gamma=\short_H D$, restricted to $H$.  There is one coupling
of $X\sim\mu$ with independent standard Gaussian vectors
$(G_j)_{j\ge1}$ on $H$ such that, simultaneously for every
finite-degree polynomial with coefficients in any Banach space,
\begin{equation}
 P(X)-\mu P=\E\left[
    \sum_{k=1}^{\deg P}\pi^k(\mu D_H^kP)
       [\Gamma^{1/2}G_1,\ldots,\Gamma^{1/2}G_k]
                       \,\middle|\,X\right].
 \label{eq:boolean-polynomial-channel}
\end{equation}
All finite families of observables use this same sequence and
coupling.  In particular every jointly convex loss transfers to
the displayed common Gaussian polynomial whenever its expectations
are defined; the reference expectation may be infinite.

Suppose every field additionally has the complete mean estimate
\begin{equation}
 \sum_{i,j}(D^{-1})_{ij}\mathcal Q_{\mu_hF}^\Phi(V_i,V_j)
       \le2\beta H_{\mu_h}^\Phi(F),\qquad
 V_i=\mu_h[(X_i-\mu_hX_i)F].
 \label{eq:polynomial-complete-mean}
\end{equation}
For $\mathcal KF=\E[F(X)\mid(G_j)_{j\ge1}]$, the same channel
satisfies
\begin{equation}
 H_{\gamma^\infty}^\Phi(\mathcal KF)
   \le\min\left\{\frac{\beta}{1+\beta},1-e^{-\beta/2}\right\}
                                                    H_\mu^\Phi(F).
 \label{eq:polynomial-channel-entropy}
\end{equation}
The covariance hypothesis supplies $\beta=1$ for scalar
logarithmic entropy and complete quadratic entropy, and a universal
$\beta=\kappa_{\rm mean}\ge1$ for every matrix entropy in this class.
\end{lemma}

\begin{proof}
All inverses in the proof are intrinsic to $H$.  The shorted
operator satisfies
\begin{equation}
 \Gamma^{-1}=P_HD^{-1}|_H.
 \label{eq:polynomial-shorted-inverse}
\end{equation}
Every field covariance has range in $H$, so its domination by
$D$ implies domination by $\Gamma$.
Observe $W=X+N_S$ with independent Gaussian noise of covariance
$S=2\Gamma$ in the affine space.  The quadratic likelihood is,
up to affine terms,
\[
 -\tfrac12(X-x_0)^*S^{-1}(X-x_0)
              =-\tfrac14(X-x_0)^*D^{-1}(X-x_0).
\]
It is affine on the Boolean support because $D$ is diagonal and
$X_i^2=X_i$.  Every posterior given $W=w$ is consequently an
external-field tilt of $\mu$.  Its covariance is at most $\Gamma$.

Let $\rho$ be the law of $W$.  Direct differentiation of the
Gaussian convolution gives
\[
 \nabla^2\log\rho(w)
 =-S^{-1}+S^{-1}\Cov(X\mid W=w)S^{-1}
 \preceq-K,\qquad
 K=S^{-1}-S^{-1}\Gamma S^{-1}=\tfrac14\Gamma^{-1}.
\]
Caffarelli contraction, after whitening, gives
$\rho=T_\#\gamma$ with $DTDT^*\preceq K^{-1}$
\cite[Theorem~1]{FathiGozlanProdHomme}.
We recall the common differentiation kernel which makes this
transport comparison work in all polynomial degrees.

For any $T$ with $DTDT^*\preceq\Sigma$, take independent standard
Gaussians $U,V,N$ and an independent $t$ uniform on $(0,\pi/2)$.
Put
\[
 Z=U\cos t+V\sin t,\quad W'=-U\sin t+V\cos t,\quad
 A(Z)=\Sigma^{-1/2}DT(Z),
\]
\[
 G=-A(Z)W'+(I-A(Z)A(Z)^*)^{1/2}N.
\]
Given $(Z,t)$, $G$ is standard Gaussian.  Hence
$(T(Z),G)$ has product law $\rho\otimes\gamma$.
Integrate the derivative of $F(T(U\cos s+V\sin s))$ from
$s=0$ to $\pi/2$, and average the term containing $N$.
Conditioning on $T(U)$ gives
\begin{equation}
 F(Y_0)-\rho F
   =\frac\pi2\,\E\bigl[DF(Y_1)[\Sigma^{1/2}G_1]\mid Y_0\bigr],
 \quad (Y_1,G_1)\sim\rho\otimes\gamma.
 \label{eq:polynomial-rotation-kernel}
\end{equation}
The regular conditional kernel of $(Y_1,G_1)$ given $Y_0$
does not depend on $F$.

Iterate this kernel with fresh transition randomness.  Induction
gives
$\mathcal L(G_1,\ldots,G_j,Y_j)=\gamma^{\otimes j}\otimes\rho$.
Apply \eqref{eq:polynomial-rotation-kernel} successively to the
tensor derivatives.  A polynomial of degree $q$ has constant
$q$th derivative, so the expansion terminates and yields
\begin{equation}
 Q(Y_0)-\rho Q=\E\left[
 \sum_{k=1}^{q}(\pi/2)^k(\rho D^kQ)
 [\Sigma^{1/2}G_1,\ldots,\Sigma^{1/2}G_k]
                              \,\middle|\,Y_0\right].
 \label{eq:polynomial-transport-expansion}
\end{equation}
The infinite chain is chosen before $q$ or $Q$.  A common
countable monomial family ensures simultaneous identities.
Polynomial coefficients in a Banach space span a finite-dimensional
space, so the same argument applies to them.

Use \eqref{eq:polynomial-transport-expansion} for $\rho$ with
$\Sigma=K^{-1}=4\Gamma$.  For the original observable $P$, put
\[
 \Delta_S=\sum_{i,j}S_{ij}\partial_i\partial_j,\qquad
 Q=e^{-\Delta_S/2}P
   =\sum_{j=0}^{\lfloor\deg P/2\rfloor}
                \frac{(-1/2)^j}{j!}\Delta_S^jP.
\]
Gaussian averaging on polynomials is $e^{\Delta_S/2}$, and this
finite inverse commutes with differentiation.  Therefore
\[
 \E[Q(W)\mid X]=P(X),\qquad
             \rho Q=\mu P,\qquad \rho D^kQ=\mu D_H^kP.
\]
Generate the Gaussian sequence conditionally on $W$, with $X$
conditionally independent of that sequence given $W$.
Condition \eqref{eq:polynomial-transport-expansion} on $X$.
Since $(\pi/2)^k(4\Gamma)^{\otimes k/2}
=\pi^k\Gamma^{\otimes k/2}$, this proves
\eqref{eq:boolean-polynomial-channel}.  Conditional Jensen proves
the convex-loss assertion.

For entropy, first short the mean metric.  Each $V_i$ in
\eqref{eq:polynomial-complete-mean} lies entrywise in $H$,
and \eqref{eq:polynomial-shorted-inverse} preserves its quadratic
form.  Thus the intrinsic mean metric is $\Gamma$ with the same
factor $\beta$.  The same affine-likelihood calculation applies
along the entire observation
\[
 O_t=t\Gamma^{-1/2}(X-x_0)+B_t,\qquad 0\le t\le1/2.
\]
Its terminal observation is equivalent to $W$.
Let $\mu_t$ be the posterior and
$h_t=H_{\mu_t}^\Phi(F)$.  The posterior matrix mean has innovation
coefficient $\Gamma^{-1/2}V_t$, so It\^o's formula gives
\[
 d\,\E h_t
 =-\tfrac12\E\sum_{i,j}(\Gamma^{-1})_{ij}
        \mathcal Q_{\mu_tF}^\Phi(V_{t,i},V_{t,j})\,dt
 \ge-\beta\,\E h_t\,dt.
\]
For the finite source, bounded spectral regularization justifies
the formula directly.  Gronwall's inequality and the entropy
chain rule give
$H_{\mathcal L(W)}^\Phi(\E[F\mid W])
 \le(1-e^{-\beta/2})H_\mu^\Phi(F)$.

There is also a terminal bound.  Gaussian entropy dissipation
and joint convexity of $\mathcal Q^\Phi$ give the Gaussian
logarithmic Sobolev inequality
$H_\gamma^\Phi(G)\le\frac12\E\sum_i\mathcal Q_G^\Phi(\partial_iG)$.
Apply it through the contraction $T$ to
$G(w)=\E[F\mid W=w]$.  Since
$\nabla G=S^{-1}V$ and $K^{-1}=4\Gamma$, it gives
\[
 H_\rho^\Phi(G)\le\tfrac12\E_\rho
       \sum_{i,j}(\Gamma^{-1})_{ij}\mathcal Q_G^\Phi(V_i,V_j)
 \le\beta\,\E_\rho H_{\mu_W}^\Phi(F).
\]
The chain rule now gives coefficient $\beta/(1+\beta)$.
The Gaussian sequence is a further stochastic observation of $W$,
so conditional Jensen transfers both coefficients to finite
prefixes.  Increasing the prefixes gives
\eqref{eq:polynomial-channel-entropy}.

Finally, every centered posterior is $\Gamma$-subgaussian:
its entire field family has covariance at most $\Gamma$, and
integration of the log-partition Hessian proves this assertion.
Scalar entropy duality gives its mean estimate with $\beta=1$.
For complete quadratic entropy, the covariance operator bound and
Hilbert-space Cauchy--Schwarz give the same factor.
For general matrix entropies, Gaussian convex comparison gives
the factor $\kappa_{\rm mean}=C_{\rm sg}^2$.
Indeed, the Gaussian first-chaos proof extends to $\mathcal Q^\Phi$
by joint convexity, and the martingale coupling for convex order
transfers it to the original source.  This is the argument of
Corollary~\ref{cor:subgaussian-complete-mean-entropy}, with the
same entropy Hessian in place of the logarithmic one.
\end{proof}

\begin{theorem}[The physical matroid law has one common polynomial channel]
\label{thm:matroid-physical-polynomial-channel}
Fix the prescribed-mean law of
Theorem~\ref{thm:all-matroid-scalar-gaussian-frontier}, with
$0<c<1/2$ and affine direction space $H$.  It admits one coupling
with independent standard Gaussian vectors $(G_j)_{j\ge1}$ on $H$
such that
\begin{equation}
 P(X)-\mu P=\E\left[
 \sum_{k=1}^{\deg P}\left(\frac{\pi}{2\sqrt c}\right)^k
                 (\mu D_H^kP)[G_1,\ldots,G_k]
                                    \,\middle|\,X\right]
 \label{eq:physical-matroid-polynomial}
\end{equation}
for every polynomial, every Banach coefficient space and every
finite family of observables, simultaneously.
For scalar logarithmic entropy and complete quadratic entropy,
the associated channel has coefficient
\begin{equation}
                  \eta_0=1-e^{-1/2}.
 \label{eq:physical-polynomial-eta}
\end{equation}
For complete logarithmic entropy, and every matrix entropy in
the class above, it has the valid coefficient
\begin{equation}
 \eta_{\rm comp}
 =\min\left\{\frac{\kappa_{\rm mean}}{1+\kappa_{\rm mean}},
                    1-e^{-\kappa_{\rm mean}/2}\right\}<1.
 \label{eq:physical-polynomial-eta-complete}
\end{equation}
The same source law retains its exact mean and matroid support,
scalar coordinate weight $c$, complete coordinate weight $c^2$,
coefficient subgaussian variance $(4c)^{-1}$ and physical
subgaussian variance $R^2/(1-2c)$.

For the nonuniform law in
Corollary~\ref{cor:weighted-scalar-gaussian-frontier}, put
\[
 D=\tfrac14\diag_i(c_i^{-1}),\qquad \Gamma=\short_H D.
\]
The stronger common reference is exactly
\eqref{eq:boolean-polynomial-channel}, with the same entropy
coefficients.  Thus its individual scalar weights $c_i$,
complete weights $c_i^2$ and physical variance budget $s^2$
remain on the law used by the polynomial channel.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{thm:all-matroid-scalar-gaussian-frontier}
establishes $\Cov_{\mu_h}(X)\preceq(4c)^{-1}P_H$ under every
field.  Lemma~\ref{lem:boolean-posterior-polynomial} with
$D=(4c)^{-1}I$ gives
$\Gamma=(4c)^{-1}I_H$ and
\eqref{eq:physical-matroid-polynomial}.
Its mean factors give
\eqref{eq:physical-polynomial-eta}--\eqref{eq:physical-polynomial-eta-complete}.
For the nonuniform law, the proof of
Corollary~\ref{cor:weighted-scalar-gaussian-frontier} gives
the all-field diagonal envelope $D$ above.  Apply the same lemma
and its exact shorting identity.
The construction only couples an observation to the existing law;
all source support, mean, physical and coordinate inequalities
therefore persist.
\end{proof}

\begin{corollary}[The stronger complementary Lorentzian specialization]
\label{cor:dual-lorentzian-polynomial-channel}
Let $\mu$ be a homogeneous Boolean law whose generating polynomial
and ordinary complement are Lorentzian.  If $H$ is its affine
direction space, there is one common coupling with
\begin{equation}
 P(X)-\mu P=\E\left[
 \sum_{k=1}^{\deg P}\left(\frac\pi{\sqrt2}\right)^k
       (\mu D_H^kP)[G_1,\ldots,G_k]\,\middle|\,X\right].
 \label{eq:dual-lorentzian-polynomial}
\end{equation}
The same channel contracts complete logarithmic entropy and
trace-power entropy for $1<p\le2$ with coefficient $\eta_0$.
It also contracts the larger class whose second derivative is
a nonnegative constant plus a positive Stieltjes integral of
$(t+s)^{-1}$, as in \cite{ErcanPosteriorEntropy}.

This includes every ordinary product-field matroid law, its
nonzero coordinate conditionings and exposed faces, the uniform
physical law in Theorem~\ref{thm:uniform-joint-gaussian}, and
the physical laws in Theorem~\ref{thm:clonal-physical-complete}
and Corollary~\ref{cor:clonal-sharp-radius}.
For any positive weights $w$ in the exact componentwise region
\eqref{eq:clonal-complete-region}, one may instead use
$\Gamma=\short_H\diag_i(1/(4w_i))$ in
\eqref{eq:boolean-polynomial-channel}, retaining the same
complete entropy coefficient $\eta_0$.
\end{corollary}

\begin{proof}
Complete deletion for the polynomial and its complement gives
the complete half-marginal inequality at every field.
The componentwise convexity argument in the proof of
Theorem~\ref{thm:clonal-physical-complete} gives the full region.
For the binary matrix mean inequality, write
$\sigma=pA+(1-p)B$, $V=p(1-p)(A-B)$ and
$R_t=p\sigma+tV$.  The function
\[
 \psi(t)=\tr\left[
 R_t\log(R_t/p)+(\sigma-R_t)\log((\sigma-R_t)/(1-p))
                                      -\sigma\log\sigma\right]
\]
has $\psi(0)=\psi'(0)=0$ and
$\psi''(t)=\mathcal Q_{R_t}(V)+\mathcal Q_{\sigma-R_t}(V)
\ge4\mathcal Q_\sigma(V)$, by joint convexity and homogeneity.
Integration against $1-t$ gives binary entropy at least
$2\mathcal Q_\sigma(V)$.  Apply this to each conditional
coordinate pair and use its weighted marginal inequality:
\[
 2\sum_iw_i\mathcal Q_{\mu F}
       \bigl(\mu[(X_i-\mu X_i)F]\bigr)\le H_\mu(F).
\]
Thus $D(w)=\diag_i(1/(4w_i))$ is a complete mean metric
with factor one.  Its scalar linearization implies
$\Cov_{\mu_h}(X)\preceq D(w)$: if $C$ is the covariance,
linearize with $F=1+\varepsilon u^*X$ to obtain
$CD(w)^{-1}C\preceq C$ and hence $C\preceq D(w)$.
All statements hold at every field.
The same mean argument for shifted logarithmic entropy,
followed by positive integration, gives the stated
Stieltjes and trace-power classes.  These are the complete
mean and marginal-region calculations of
\cite{ErcanPosteriorEntropy}, and use the original source
polynomial and its complement.

Apply Lemma~\ref{lem:boolean-posterior-polynomial} with
$\beta=1$.  At $w_i=1/2$, the shorted matrix is $P_H/2$,
giving \eqref{eq:dual-lorentzian-polynomial}.
Matroid basis polynomials and their duals are Lorentzian;
fields, nonzero coordinate conditionings and exposed-face limits
preserve that property.  The cited physical laws have both
Lorentzian polynomials by their proofs.  The final assertion
uses the same lemma with $D(w)$.
\end{proof}

The product-field specialization
\eqref{eq:dual-lorentzian-polynomial} is the earlier common
matroid comparison of \cite{ErcanPosteriorEntropy}; its stronger
constant and complete entropy coefficient are retained here.
Theorem~\ref{thm:matroid-physical-polynomial-channel} extends the
construction to the actual physical-error-adapted clique law
using its all-field covariance, which need not preserve the
Lorentzian polynomial structure.

\subsection{A determinant bound for quadratic observables}

\begin{corollary}[Hanson--Wright bounds for the physical law]
\label{cor:physical-matroid-hanson-wright}
Under Theorem~\ref{thm:matroid-physical-polynomial-channel},
let $M=M^*$ be real and put
\[
 U=(X-x)^*M(X-x)-\E(X-x)^*M(X-x),\qquad M_H=P_HMP_H.
\]
For
$|\theta|<2c/(\eta_0\pi^2\|M_H\|_{\op})$,
\begin{equation}
 \log\E e^{\theta U}
 \le-\frac1{2\eta_0}
    \log\det\left(I-\frac{\eta_0^2\pi^4\theta^2}{4c^2}
                                                   M_H^2\right).
 \label{eq:physical-hanson-determinant}
\end{equation}
In particular, if
\[
 v=\frac{\eta_0\pi^4}{4c^2}\|M_H\|_{\rm F}^2,\qquad
 b=\frac{\eta_0\pi^2}{2c}\|M_H\|_{\op},
\]
then
\begin{equation}
 \operatorname{Var}(U)\le v,\qquad
 \log\E e^{\theta U}\le\frac{v\theta^2}{2(1-b|\theta|)},\qquad
 \PP\{|U|\ge\sqrt{2vt}+bt\}\le2e^{-t}\quad(t\ge0).
 \label{eq:physical-hanson-tail}
\end{equation}
For the nonuniform channel set
$M_\Gamma=\Gamma^{1/2}M\Gamma^{1/2}$; replace
$\pi^2M_H/(2c)$ everywhere by $2\pi^2M_\Gamma$.
For the stronger laws of
Corollary~\ref{cor:dual-lorentzian-polynomial-channel},
replace it by $\pi^2M_H$.
Zero reference matrices give deterministic $U=0$.
\end{corollary}

\begin{proof}
The averaged first derivative of the centered quadratic is zero
and its Hessian is $2M_H$.  Its reference in
\eqref{eq:physical-matroid-polynomial} is therefore
$Q=\pi^2G_1^*M_HG_2/(2c)$.
We recall the entropy improvement of a conditional comparison.
If $U=\E[Q\mid X]$ and
$H(\mathcal Kf)\le\eta H_\mu(f)$, scalar entropy duality gives
\[
 \log\E e^{\theta U}
 =\sup_{\mu f=1}\{\theta\mu[fU]-H_\mu(f)\}
 \le\eta^{-1}\log\E e^{\eta\theta Q}.
\]
Indeed, $\mu[fU]=\E[(\mathcal Kf)Q]$ and
$H_\mu(f)\ge\eta^{-1}H(\mathcal Kf)$, after which one enlarges
the supremum to every reference density.
Take $\eta=\eta_0$.  Integrating first in $G_2$ and then in
$G_1$ gives
\[
 \E e^{sG_1^*M_HG_2}
      =\det(I-s^2M_H^2)^{-1/2}
       \quad\text{when }|s|\|M_H\|_{\op}<1.
\]
This proves \eqref{eq:physical-hanson-determinant}.
Its second derivative at zero gives the variance bound.
The inequality
$-\log(1-u^2)\le u^2/(1-|u|)$ gives the stated moment bound.
Chernoff optimization in both signs gives
\eqref{eq:physical-hanson-tail}.
The nonuniform and complementary Lorentzian references are
$2\pi^2G_1^*M_\Gamma G_2$ and $\pi^2G_1^*M_HG_2$,
respectively, by their Hessians and the corresponding
common polynomial formula.
\end{proof}

For Hermitian matrix polynomials with noncommuting coefficients,
the common conditional representation still compares every
convex trace exponential.  The complete entropy improvement has
the following precise form.  For a fixed positive matrix mean
$\sigma$, define
\[
 \mathcal F_\mu(U;\sigma)=
 \sup_{\substack{F\succeq0\\\mu F=\sigma}}
          \{\mu\tr(FU)-H_\mu(F)\}.
\]
If $U=\E[Q\mid X]$ on a channel with complete entropy coefficient
$\eta$, the same adjointness argument gives
\[
 \mathcal F_\mu(U;\sigma)
       \le\eta^{-1}\mathcal F_{\gamma^\infty}(\eta Q;\sigma).
\]
The scalar determinant formula does not replace this
fixed-mean variational assertion for noncommuting coefficients.

The observation noise can also be optimized.  Noise $s\Gamma$,
$s>1$, gives reference covariance $s^2\Gamma/(s-1)$,
degree coefficient $[\pi s/(2\sqrt{s-1})]^k$ in place of
$\pi^k$, and entropy coefficient
$\min\{\beta/(s-1+\beta),1-e^{-\beta/s}\}$.
Every chosen $s$ defines one common coupling.  The displayed
quadratic constants use $s=2$.

\section{Gaussian comparison, quantum information and matrix entropy ribbons}
\label{sec:gaussian-matrix-mean-entropy}

A physical Gaussian comparison controls matrix-valued correlations
with every quantum input on the original vertex labels.  This
consequence uses the Gaussian comparison of the chosen law and
therefore holds simultaneously with every matrix marginal inequality
already retained by that law.
For centered sign laws it gives complete coordinate information
and a universal-factor comparison of the full classical
hypercontractivity ribbon with the complete $t\log t$ entropy
ribbon.  The resulting quantum coding bound applies to
correlated unbiased subgaussian bit sources.

For a positive definite matrix $M$ define the
Bogoliubov--Kubo--Mori operator and its inverse by
\begin{align}
 T_M(W)
 &=D\log(M)[W]
   =\int_0^\infty(M+sI)^{-1}W(M+sI)^{-1}\,ds,
 \label{eq:bkm-logarithmic-derivative}\\
 \Omega_M(A)
 &=T_M^{-1}(A)=\int_0^1M^s A M^{1-s}\,ds,
 \qquad
 \langle Z,W\rangle_M=\tr\bigl(ZT_M(W)\bigr).
 \label{eq:bkm-logarithmic-mean}
\end{align}
These are positive self-adjoint operators on the real Hilbert
space of Hermitian matrices, equipped with the trace inner product.
For a finite law $\mu$ and a positive semidefinite matrix
function $F$, write
\[
 H_\mu(F)=\E_\mu\tr(F\log F)
               -\tr\bigl((\E_\mu F)\log(\E_\mu F)\bigr).
\]
The convention is $0\log0=0$, and no normalization of
$\tr(\E_\mu F)$ is imposed.

\begin{theorem}[A Gaussian comparison controls complete matrix mean entropy]
\label{thm:gaussian-bkm-mean-entropy}
Let $X$ have a finite law $\mu$, and let
$Y=Y(X)\in\R^d$ be centered.  Suppose that
\[
                         Y\cx N(0,\Sigma),
                  \qquad \Sigma\succeq0.
\]
For every positive semidefinite matrix function $F(X)$
of every finite size, put
\[
                  M=\E_\mu F,\qquad Z_j=\E_\mu[Y_jF].
\]
Then
\begin{equation}
 \sum_{j,k=1}^d(\Sigma^\dagger)_{jk}
                    \langle Z_j,Z_k\rangle_M
                    \le 2H_\mu(F).
 \label{eq:gaussian-bkm-mean-entropy}
\end{equation}
Here $\Sigma^\dagger$ is the Moore--Penrose inverse,
all matrix expressions are compressed to $\supp M$, and
$\sum_jv_jZ_j=0$ for every $v\in\ker\Sigma$.
The observable $Y$ need not distinguish the original labels
$X$.  The constant $2$ is sharp uniformly over finite
reference laws.

Equivalently, for every tuple of Hermitian matrices $A_j$
on $\supp M$,
\begin{equation}
 \left|\sum_j\tr(A_jZ_j)\right|^2
 \le 2H_\mu(F)
       \sum_{j,k}\Sigma_{jk}\tr\bigl(A_j\Omega_M(A_k)\bigr).
 \label{eq:gaussian-bkm-mean-entropy-dual}
\end{equation}
\end{theorem}

\subsection{The complete Gaussian calculation}

We give the Gaussian argument in full.  Its entropy
contraction is the Ornstein--Uhlenbeck instance of complete
modified logarithmic Sobolev theory; see
\cite{BrannanGaoJunge} for the general semigroup setting.
The calculation also identifies the matrix norm of the
first Gaussian Hermite component.

\begin{lemma}[Convexity of the entropy Hessian]
\label{lem:bkm-hessian-joint-convexity}
The function
\[
                 (A,Z)\longmapsto\tr\bigl(ZT_A(Z)\bigr)
\]
is jointly convex for $A>0$ and $Z=Z^*$.
\end{lemma}

\begin{proof}
For each Hermitian $B$, Lieb's concavity theorem
\cite{Lieb} gives concavity in $A$ of
\[
 \tr\bigl(B\Omega_A(B)\bigr)
       =\int_0^1\tr\bigl(BA^sBA^{1-s}\bigr)\,ds.
\]
Thus $A\mapsto\Omega_A$ is concave in the order on
self-adjoint operators on the Hilbert space of Hermitian
matrices.  The positive quadratic-form identity
\[
 \tr\bigl(ZT_A(Z)\bigr)
  =\sup_{B=B^*}
        \left\{2\tr(BZ)-\tr\bigl(B\Omega_A(B)\bigr)\right\}
\]
expresses the proposed function as a supremum of jointly
convex functions of $(A,Z)$.
\end{proof}

\begin{lemma}[The first Gaussian Hermite component]
\label{lem:gaussian-first-chaos-entropy}
Let $G$ be standard Gaussian in $\R^d$.  For every bounded
measurable positive semidefinite matrix function $f(G)$,
with $M=\E f(G)$ and $Z_j=\E[G_jf(G)]$,
\begin{equation}
                     \sum_j\langle Z_j,Z_j\rangle_M
                          \le 2H_\gamma(f).
 \label{eq:gaussian-first-chaos-entropy}
\end{equation}
The expressions are taken on $\supp M$.
\end{lemma}

\begin{proof}
First suppose that $f$ is smooth with bounded derivatives
and $\varepsilon I\preceq f\preceq LI$.
Let $P_t$ be the Ornstein--Uhlenbeck semigroup with generator
$\Delta-x\cdot\nabla$, and set
\[
 \mathcal I(f)
       =\sum_j\E_\gamma
          \tr\bigl((\partial_jf)T_f(\partial_jf)\bigr).
\]
The gradient identity
$\partial_jP_tf=e^{-t}P_t(\partial_jf)$ and
Lemma~\ref{lem:bkm-hessian-joint-convexity}, applied to
the Mehler kernel, give
\begin{equation}
                     \mathcal I(P_tf)
                          \le e^{-2t}\mathcal I(f).
 \label{eq:complete-ou-fisher-contraction}
\end{equation}
Gaussian integration by parts, with the ordinary matrix
trace, gives
\[
 \frac d{dt}H_\gamma(P_tf)=-\mathcal I(P_tf).
\]
Since $P_tf$ tends to $M$ in $L^2$ and remains between
$\varepsilon I$ and $LI$, its entropy tends to zero.
Integration and
\eqref{eq:complete-ou-fisher-contraction} imply
$H_\gamma(f)\le\mathcal I(f)/2$.
Applying this inequality to $P_tf$ and integrating the
resulting differential inequality yields
\begin{equation}
                    H_\gamma(P_tf)
                         \le e^{-2t}H_\gamma(f).
 \label{eq:complete-ou-entropy-contraction}
\end{equation}

The first Hermite component of $f-M$ is
$\sum_jG_jZ_j$.  The Hermite expansion therefore gives
\[
 P_tf-M=e^{-t}\sum_jG_jZ_j+R_t,\qquad
                   \|R_t\|_{L^2(\gamma;\mathrm{HS})}
                              =O(e^{-2t}).
\]
For completeness, this expansion also controls the Taylor
remainder of entropy.  Fix
$s\ge\frac12\log3$.  Scalar Gaussian
hypercontractivity \cite{GrossLogSobolev}, applied to the
finitely many matrix entries, gives
$\|P_sR_{t-s}\|_{L^4}=O(e^{-2t})$.
Consequently $\|P_tf-M\|_{L^4}=O(e^{-t})$.
The third derivative of $\tr(A\log A)$ is bounded on
$\{\varepsilon I\preceq A\preceq LI\}$, so Taylor's formula
at $M$ has an integrated remainder of size $O(e^{-3t})$.
Its linear term integrates to zero, and its Hessian is
$T_M$.  Thus
\begin{equation}
 \lim_{t\to\infty}e^{2t}H_\gamma(P_tf)
           =\frac12\sum_j\langle Z_j,Z_j\rangle_M.
 \label{eq:complete-ou-first-chaos-limit}
\end{equation}
Combining this limit with
\eqref{eq:complete-ou-entropy-contraction} proves
\eqref{eq:gaussian-first-chaos-entropy}.

For bounded measurable $f$ with the same positive lower
bound, first apply the result to $P_sf$.  Its mean is $M$,
and its first Hermite coefficients are $e^{-s}Z_j$.
Letting $s\downarrow0$ gives the claim by bounded
convergence in the entropy functional.
Finally, compress to $\supp M$ and apply the preceding
argument to $f+\varepsilon I$.  Every $f(G)$ is supported
on $\supp M$ almost surely: for $v\in\ker M$,
$\E\langle v,f(G)v\rangle=0$ and positivity forces
$f(G)v=0$.  On this support $M$ is positive definite.
Letting $\varepsilon\downarrow0$ proves the stated result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gaussian-bkm-mean-entropy}]
If $v\in\ker\Sigma$, convex order applied to
$y\mapsto\langle v,y\rangle^2$ gives
$\langle v,Y\rangle=0$ almost surely.
It suffices to work on $\operatorname{ran}\Sigma$.

By the martingale characterization of convex order
\cite[Theorem~8]{StrassenMarginals}, couple $Y$ with
$G\sim N(0,\Sigma)$ so that $\E[G\mid Y]=Y$.
Lift this coupling to the original labels by taking $G$
and $X$ conditionally independent given $Y(X)$.
Then $\E[G\mid X]=Y(X)$, and
\[
                     f(G)=\E[F(X)\mid G]
\]
is a bounded positive semidefinite matrix function with
\[
                    \E f=M,\qquad \E[G_jf(G)]=Z_j.
\]
Convexity of $\tr(A\log A)$ gives
$H_\gamma(f)\le H_\mu(F)$.
Whitening $G$ on $\operatorname{ran}\Sigma$ and applying
Lemma~\ref{lem:gaussian-first-chaos-entropy} proves
\eqref{eq:gaussian-bkm-mean-entropy}.
If $M=0$, positivity makes every matrix zero and the
assertion is immediate.  Otherwise the support argument
in the preceding lemma justifies the compression to
$\supp M$.

On the tensor product of the physical range and the
Hermitian matrix space, the inverse quadratic forms are
$\Sigma^\dagger\otimes T_M$ and
$\Sigma\otimes\Omega_M$.
Cauchy--Schwarz in these quadratic forms proves
\eqref{eq:gaussian-bkm-mean-entropy-dual}; taking the
supremum over $(A_j)$ proves the converse implication.

To see sharpness, first take a scalar standard Gaussian
$G$ and $f(G)=\exp(tG-t^2/2)$, with $t\ne0$.
Then $\E f=1$, $\E[Gf]=t$, and
$H_\gamma(f)=t^2/2$.
Let $(\mathcal P_N)$ be increasing finite partitions
generating the Gaussian sigma-field, and set
$Y_N=\E[G\mid\mathcal P_N]$,
$F_N=\E[f\mid\mathcal P_N]$.
Each $Y_N\cx G$ and has finite support.
Martingale convergence in $L^2$ gives
$\E[Y_NF_N]\to t$, while conditional Jensen and
martingale convergence of entropy give
$H(F_N)\to t^2/2$.
Thus the constant cannot be reduced uniformly over
finite reference laws.
\end{proof}

\subsection{Quantum inputs and equivalence with subgaussianity}

\begin{corollary}[The actual quantum marginal]
\label{cor:gaussian-bkm-cq}
Under the hypotheses of
Theorem~\ref{thm:gaussian-bkm-mean-entropy}, let
\[
 \rho_{XQ}=\sum_x|x\rangle\langle x|\otimes\rho_x,
 \qquad
 \rho_Q=\sum_x\rho_x,\qquad \tr\rho_Q=1,
\]
be any classical--quantum state with classical support
contained in $\supp\mu$.  Define
\[
                         Z_j=\sum_xY_j(x)\rho_x.
\]
Then
\begin{equation}
 \sum_{j,k}(\Sigma^\dagger)_{jk}
                     \langle Z_j,Z_k\rangle_{\rho_Q}
       \le 2D(\rho_{XQ}\Vert\mu\otimes\rho_Q).
 \label{eq:gaussian-bkm-cq}
\end{equation}
The dual inequality
\eqref{eq:gaussian-bkm-mean-entropy-dual} holds with
$M=\rho_Q$ and the same relative entropy.
If the input classical marginal is $\mu$, the entropy
on the right is $I(X:Q)$.
Every quantum dimension and input classical marginal
are allowed, and the tests may be selected after the
reference law $\mu$ is fixed.
\end{corollary}

\begin{proof}
On $\supp\mu$, put $F(x)=\rho_x/\mu(x)$.
Then $\E_\mu F=\rho_Q$, and direct evaluation of
the block-diagonal logarithms gives
\[
 H_\mu(F)
   =\sum_x\tr\rho_x
            \bigl(\log\rho_x-\log\mu(x)-\log\rho_Q\bigr)
   =D(\rho_{XQ}\Vert\mu\otimes\rho_Q).
\]
Apply Theorem~\ref{thm:gaussian-bkm-mean-entropy}.
\end{proof}

\begin{corollary}[Subgaussianity and complete matrix mean entropy]
\label{cor:subgaussian-complete-mean-entropy}
Let $Y=Y(X)$ be a centered finite random vector.
If
\begin{equation}
 \log\E e^{\langle\theta,Y\rangle}
                    \le\frac12\theta^*\Sigma\theta
                         \quad(\theta\in\R^d),
 \label{eq:bkm-subgaussian-hypothesis}
\end{equation}
then every positive semidefinite matrix function $F(X)$
satisfies
\begin{equation}
 \sum_{j,k}(\Sigma^\dagger)_{jk}
                   \langle Z_j,Z_k\rangle_M
                    \le 2C_{\rm sg}^2 H_\mu(F).
 \label{eq:subgaussian-complete-mean-entropy}
\end{equation}
The constant $C_{\rm sg}$ is the universal
subgaussian-to-Gaussian convex-order constant used above.

Conversely, suppose that $Y\in\operatorname{ran}\Sigma$
almost surely and that
\eqref{eq:gaussian-bkm-mean-entropy} holds for every
nonnegative scalar $F$.  Then
\eqref{eq:bkm-subgaussian-hypothesis} holds.
Thus subgaussianity and the complete matrix mean--entropy
condition are equivalent up to the universal factor
$C_{\rm sg}^2$ in the variance proxy.
\end{corollary}

\begin{proof}
Whiten on $\operatorname{ran}\Sigma$ and apply
\cite[Theorem~0.1]{SongTalagrand} to get
$Y\cx N(0,C_{\rm sg}^2\Sigma)$.
Theorem~\ref{thm:gaussian-bkm-mean-entropy} proves
\eqref{eq:subgaussian-complete-mean-entropy}.

For the converse, let $f\ge0$ be a scalar density
$\E_\mu f=1$, and write
$z=\E_\mu[Yf]$ and
$h=\E_\mu[f\log f]$.
The assumed scalar inequality says
$z^*\Sigma^\dagger z\le2h$.
For $q=\theta^*\Sigma\theta$, it follows that
$\langle\theta,z\rangle\le\sqrt{2qh}$.
The variational formula for the logarithmic moment
generating function gives
\[
 \log\E e^{\langle\theta,Y\rangle}
   =\sup_{\substack{f\ge0\\\E f=1}}
            \{\langle\theta,\E[Yf]\rangle-\E[f\log f]\}
   \le\sup_{h\ge0}\{\sqrt{2qh}-h\}
   =\frac q2.
\]
\end{proof}

In particular, any chosen rounding law with physical
subgaussian variance proxy $\sigma^2I$ satisfies
\[
 \sum_j\left\langle
       \E_\mu[Y_jF],\E_\mu[Y_jF]\right\rangle_{\E_\mu F}
             \le 2C_{\rm sg}^2\sigma^2H_\mu(F)
\]
for all matrix tests on its original vertex labels.
Theorem~\ref{thm:all-matroid-joint-gaussian} gives this
simultaneously with complete coordinate weight
$0<c<1/4$ at $\sigma^2=R^2/(1-2\sqrt c)$.
Theorem~\ref{thm:all-matroid-scalar-gaussian-frontier}
gives it throughout $0<c<1/2$ at
$\sigma^2=R^2/(1-2c)$, simultaneously with scalar
coordinate weight $c$ and complete coordinate weight
$c^2$.  The uniform-matroid law of
Theorem~\ref{thm:uniform-joint-gaussian} has the sharp
physical proxy $R^2$ while retaining the maximal complete
coordinate weight $1/2$.  The clonal-class laws of
Corollary~\ref{cor:clonal-sharp-radius} retain the same endpoint
under their stated physical conditions.
The same argument applies to every covariance-shaped
joint physical and coefficient Gaussian comparison in
this paper.

The quantity in
\eqref{eq:gaussian-bkm-cq} measures the matrix-valued
physical first moment of the input.  The complete
one-coordinate relative entropies in
Proposition~\ref{prop:complete-deletion-bridge} contain
additional information.  For centered
sign laws, the following argument supplies that passage
with a universal constant.  Theorem~\ref{thm:biased-sign-gaussian-complete}
also proves the passage for every fixed biased sign law,
with explicit weights depending on the actual marginal
means and the Gaussian covariance shape.
Corollary~\ref{cor:bounded-bias-matroid-complete} gives a
linear-in-$c$ complete coefficient on the actual physical
matroid frontier law whenever its active means stay
bounded away from zero and one.
A uniform bias-independent improvement throughout the
sharp all-matroid frontier remains open.

\subsection{Centered sign laws: Gaussian comparison implies complete information}

\begin{lemma}[Sharp binary entropy bound in the BKM metric]
\label{lem:binary-entropy-bkm-upper}
Let $M\succeq0$ and $Z=Z^*$ satisfy $-M\preceq Z\preceq M$.
On $\supp M$, for $0\le t\le1$,
\begin{align}
 J_M(tZ)&:=
 \tfrac12\tr\big((M+tZ)\log(M+tZ)+(M-tZ)\log(M-tZ)\big)
                    -\tr(M\log M)\notag\\
 &\le j(t)\langle Z,Z\rangle_M,\qquad
 j(t)=\tfrac12[(1+t)\log(1+t)+(1-t)\log(1-t)].
 \label{eq:binary-entropy-bkm-upper}
\end{align}
The coefficient is optimal for every $t$. In particular $j(1)=\log2$.
\end{lemma}

\begin{proof}
The assumptions force $Z$ to vanish on $\ker M$, so compress
to $M>0$. On the Hilbert--Schmidt space of all complex matrices
use the positive operator
\[
 C_s(A)W=(1-s)AW+sWA,\qquad
 T_A=\int_0^1 C_s(A)^{-1}\,ds\quad(A>0).
\]
The identity follows by diagonalizing $A$ and integrating
$1/((1-s)a_i+sa_j)$ on each matrix unit. Thus $T_A$ decreases
in the positive semidefinite order. Set
$C=C_s(M)$ and $B=C^{-1/2}C_s(Z)C^{-1/2}$.
The inequalities $-I\preceq B\preceq I$ imply, for $t<1$,
\[
 \tfrac12\big(C_s(M+tZ)^{-1}+C_s(M-tZ)^{-1}\big)
 =C^{-1/2}(I-t^2B^2)^{-1}C^{-1/2}
 \preceq (1-t^2)^{-1}C^{-1}.
\]
Integrating in $s$ and testing on $Z$ bounds the second
derivative of $J_M(tZ)$ by $j''(t)\langle Z,Z\rangle_M$.
Both functions and their first derivatives vanish at zero.
Integration and continuity at $t=1$ give the result. The scalar
case $M=Z=1$ gives equality throughout.
\end{proof}

\begin{theorem}[Centered sign Gaussian comparison and complete information]
\label{thm:centered-sign-complete-equivalence}
Let $\mu$ be any centered law of
$\varepsilon\in\{-1,1\}^n$.  Suppose that
\[
                             \varepsilon\cx N(0,S).
\]
Every choice of nonnegative weights $c_i$ satisfying
\begin{equation}
                  2(\log 2)S^{1/2}\diag(c_i)S^{1/2}\preceq I
 \label{eq:centered-sign-information-shape}
\end{equation}
has the following complete information inequalities on
that same law.  For every finite quantum register and
every supported classical--quantum input,
\begin{equation}
 D(\rho_{\varepsilon Q}\Vert\mu\otimes\rho_Q)
   \ge\sum_i c_i
      D(\rho_{\varepsilon_iQ}\Vert u_2\otimes\rho_Q),
 \qquad u_2=(1/2,1/2).
 \label{eq:centered-sign-complete-entropy}
\end{equation}
Equivalently, for every matrix size, every Hermitian
$H$, and every family of positive definite matrix pairs
$A_i(-1),A_i(1)$,
\begin{align}
 &\E_\mu\tr\exp\left(H+\sum_i c_i\log A_i(\varepsilon_i)\right)
 \nonumber\\
 &\hspace{12mm}\le
 \tr\exp\left(H+\sum_i c_i
                       \log\frac{A_i(-1)+A_i(1)}2\right).
 \label{eq:centered-sign-complete-matrix}
\end{align}
The weights and all matrix or quantum tests may be chosen
after $\mu$ is fixed.

In particular, if $\varepsilon\cx sG_n$, then every
coordinate can have weight $c=1/(2s^2\log2)$.
If $\varepsilon$ is instead known to be subgaussian with
variance proxy $v^2I$, then
$c=1/(2(\log2)C_{\rm sg}^2v^2)$ is valid.
Conversely, even the scalar marginal relative-entropy
inequality at uniform weight $c>0$ implies that
$\varepsilon$ is subgaussian with proxy $c^{-1}I$.
Thus centered coefficient subgaussianity, scalar marginal
entropy inequalities, complete quantum marginal entropy
inequalities, and the full matrix inequalities
\eqref{eq:centered-sign-complete-matrix} are equivalent
up to universal constants.
\end{theorem}

\begin{proof}
Let $F(\varepsilon)\succeq0$ be any matrix test, and put
$M=\E_\mu F$ and $Z_i=\E_\mu[\varepsilon_iF]$.
Centeredness of the signs gives
\[
             \E[F\mid\varepsilon_i=1]=M+Z_i,\qquad
             \E[F\mid\varepsilon_i=-1]=M-Z_i.
\]
These matrices are positive semidefinite.  By
Lemma~\ref{lem:binary-entropy-bkm-upper},
\begin{equation}
 H_{u_2}\bigl(\E[F\mid\varepsilon_i]\bigr)
                         \le(\log2)\langle Z_i,Z_i\rangle_M.
 \label{eq:centered-coordinate-bkm}
\end{equation}
The vector of matrix moments has no component in
$\ker S$.  Condition
\eqref{eq:centered-sign-information-shape} implies on
$\operatorname{ran}S$ that
$(\log2)\diag(c_i)\preceq S^\dagger/2$ as quadratic forms.
Consequently
\[
 \sum_i c_iH_{u_2}\bigl(\E[F\mid\varepsilon_i]\bigr)
 \le\frac12\sum_{i,j}(S^\dagger)_{ij}
                              \langle Z_i,Z_j\rangle_M
 \le H_\mu(F),
\]
where the last step is
Theorem~\ref{thm:gaussian-bkm-mean-entropy}.
For a normalized input, set
$F(\varepsilon)=\rho_\varepsilon/\mu(\varepsilon)$.
Its matrix mean is the actual $\rho_Q$, and the displayed
inequality becomes
\eqref{eq:centered-sign-complete-entropy}.
The equivalence with
\eqref{eq:centered-sign-complete-matrix}, including every
offset $H$, is the finite matrix entropy duality proved in
Theorem~\ref{thm:quantum} and
Lemma~\ref{lem:entropy-to-matrix}.

The isotropic Gaussian claim follows by taking $S=s^2I$.
The subgaussian claim follows from the same argument and
\cite[Theorem~0.1]{SongTalagrand}.
For the converse, scalar entropy duality gives
\[
 \E_\mu\prod_i f_i(\varepsilon_i)^c
       \le\prod_i\left(\frac{f_i(-1)+f_i(1)}2\right)^c.
\]
Take $f_i(t)=\exp(\theta_i t/c)$.  The elementary
inequality $\log\cosh t\le t^2/2$ gives
\[
 \log\E_\mu e^{\langle\theta,\varepsilon\rangle}
     \le c\sum_i\log\cosh(\theta_i/c)
     \le\frac{\|\theta\|^2}{2c}.
\]
Complete entropy implies its scalar specialization by
taking a one-dimensional quantum register, so all claimed
implications hold on the same reference law.
\end{proof}

\begin{corollary}[Classical and complete entropy ribbons for unbiased bits]
\label{cor:unbiased-binary-ribbon-comparison}
Let $\mu$ be any joint law of unbiased bits
$\varepsilon\in\{-1,1\}^n$.
Define its classical hypercontractivity ribbon, in the
entropy formulation, by
\[
 \mathcal R_{\rm scal}(\mu)
  =\left\{\lambda\in[0,\infty)^n:
       \sum_i\lambda_iH_\mu(\E[f\mid\varepsilon_i])
                       \le H_\mu(f)
                      \text{ for every scalar }f\ge0\right\}.
\]
Define the complete matrix hypercontractivity ribbon
(the matrix entropy ribbon for $\Phi(t)=t\log t$) by
\[
 \mathcal R_{\rm comp}(\mu)
  =\left\{\lambda\in[0,\infty)^n:
       \sum_i\lambda_iH_\mu(\E[F\mid\varepsilon_i])
                       \le H_\mu(F)
       \text{ for every }F\succeq0\text{ of every finite size}
       \right\}.
\]
Then
\begin{equation}
 \frac1{2(\log2)C_{\rm sg}^2}\mathcal R_{\rm scal}(\mu)
        \ \subseteq\ \mathcal R_{\rm comp}(\mu)
        \ \subseteq\ \mathcal R_{\rm scal}(\mu).
 \label{eq:unbiased-binary-ribbon-comparison}
\end{equation}
The factor is independent of the number of bits, their
joint law, and the matrix dimension.
\end{corollary}

\begin{proof}
The second inclusion is the scalar specialization.
Fix $\lambda\in\mathcal R_{\rm scal}(\mu)$ and first
suppose that every $\lambda_i>0$.  Scalar entropy duality
gives
\[
 \E_\mu\prod_i f_i(\varepsilon_i)^{\lambda_i}
       \le\prod_i\left(\frac{f_i(-1)+f_i(1)}2\right)^{\lambda_i}.
\]
Substitute $f_i(t)=\exp(\theta_i t/\lambda_i)$ and use
$\log\cosh t\le t^2/2$ to obtain
\[
 \log\E_\mu e^{\langle\theta,\varepsilon\rangle}
                    \le\frac12\sum_i\frac{\theta_i^2}{\lambda_i}.
\]
The Gaussian convex-order comparison therefore holds
with covariance
$S=C_{\rm sg}^2\diag(1/\lambda_i)$.
Theorem~\ref{thm:centered-sign-complete-equivalence},
with $c_i=\lambda_i/(2(\log2)C_{\rm sg}^2)$, proves the first
inclusion.
If some $\lambda_i$ vanish, apply this argument to the
subvector of positive-weight coordinates.  For a matrix
test on the original labels, condition it on that
subvector first.  The relevant coordinate conditional
matrices stay the same, while conditional Jensen
decreases its full matrix entropy.
\end{proof}

The matrix hypercontractivity ribbons in
\cite[eq.~(25)]{WangGohariMatrixRibbon} are defined at each
fixed matrix dimension; $\mathcal R_{\rm comp}$ is their
intersection over all finite dimensions.
Corollary~\ref{cor:unbiased-binary-ribbon-comparison}
provides a universal-factor comparison on the full class
of unbiased binary sources, with arbitrary dependence.
Its radial inclusion does not assert exact equality or
settle the general strong-data-processing boundary
question in \cite[Section~VII]{WangGohariMatrixRibbon}.
For the coordinate-revelation channels, however, it has
the following direct strong-data-processing consequence.

\begin{corollary}[Complete contraction for coordinate revelation]
\label{cor:unbiased-coordinate-channel-comparison}
Let $\varepsilon$ have any joint law of unbiased bits,
and let $K$ reveal $(I,\varepsilon_I)$, where $I$ is
drawn independently with probabilities $\pi_i$.
Let $\eta_{\rm scal}$ be the least constant satisfying
\[
 D(\nu K\Vert\mu K)\le
                 \eta_{\rm scal}D(\nu\Vert\mu)
\]
for every supported scalar input $\nu$.
Let $\eta_{\rm comp}$ be the least constant for the
corresponding complete inequality
\[
 D\bigl((K\otimes\mathrm{id}_Q)\rho
                  \Vert(\mu K)\otimes\rho_Q\bigr)
       \le\eta_{\rm comp}
                    D(\rho\Vert\mu\otimes\rho_Q)
\]
over every supported classical--quantum input and every
finite quantum register.  Then
\begin{equation}
 \eta_{\rm scal}\le\eta_{\rm comp}
       \le\min\{1,\,2(\log2)C_{\rm sg}^2\eta_{\rm scal}\}.
 \label{eq:unbiased-coordinate-channel-comparison}
\end{equation}
If $I$ is uniform and $\varepsilon$ has subgaussian
variance proxy $v^2I_n$, then
$\eta_{\rm comp}\le\min\{1,2(\log2)C_{\rm sg}^2v^2/n\}$.
\end{corollary}

\begin{proof}
The output divergence is the $\pi$-weighted sum of the
one-coordinate divergences, in both the scalar and
complete settings.  Thus a positive constant $\eta$ is
admissible precisely when
$(\pi_i/\eta)_i$ belongs to the corresponding ribbon.
Apply \eqref{eq:unbiased-binary-ribbon-comparison}.
Scalar specialization gives the first inequality, and
quantum data processing gives the upper bound $1$.
The last assertion follows directly from the uniform
coefficient in
Theorem~\ref{thm:centered-sign-complete-equivalence}.
\end{proof}

\begin{corollary}[Quantum random access for correlated subgaussian bits]
\label{cor:subgaussian-correlated-random-access}
Let $\varepsilon\in\{-1,1\}^n$ be centered and subgaussian
with variance proxy $v^2I$.  Suppose that it is encoded
in a register of $q$ qubits, and for each $i$ a measurement
decodes $\varepsilon_i$ with average error
$\delta_i\le1/2$.  Then
\begin{equation}
 q\ge\frac1{2(\log2)C_{\rm sg}^2v^2}
             \sum_i\bigl(1-h_2(\delta_i)\bigr),
 \qquad
 h_2(t)=-t\log_2t-(1-t)\log_2(1-t).
 \label{eq:subgaussian-correlated-random-access}
\end{equation}
If the stronger information
$\varepsilon\cx sG_n$ is available, the coefficient is
$1/(2s^2\log2)$.
More generally, every
$\lambda\in\mathcal R_{\rm scal}(\mu)$ gives
\[
 q\ge\frac1{2(\log2)C_{\rm sg}^2}
               \sum_i\lambda_i\bigl(1-h_2(\delta_i)\bigr).
\]
\end{corollary}

\begin{proof}
Write the encoding as
$\rho_{\varepsilon Q}=\sum_\varepsilon
  \mu(\varepsilon)|\varepsilon\rangle\langle\varepsilon|
                    \otimes\rho_Q^\varepsilon$.
Its classical marginal is the given source, so
Theorem~\ref{thm:centered-sign-complete-equivalence}
gives $c\sum_i I(\varepsilon_i:Q)\le I(\varepsilon:Q)$
with the displayed value of $c$.
Quantum data processing and the binary Fano inequality
give
$I(\varepsilon_i:Q)\ge
   (1-h_2(\delta_i))\log2$.
The Holevo information of a $q$-qubit ensemble is at most
$q\log2$.  Combining these inequalities proves
\eqref{eq:subgaussian-correlated-random-access}.
The weighted assertion follows in the same way from
Corollary~\ref{cor:unbiased-binary-ribbon-comparison}.
This is the random-access entropy argument of
\cite{NayakRandomAccess}, with the source's complete
information weights controlling its dependence.
\end{proof}

\begin{corollary}[Centered hereditary laws suffice for all-mean complete rounding]
\label{cor:centered-gaussian-hard-complete-extension}
Let $A:\R^N\to V$ and let $K$ be a symmetric convex body
in $V$.  Fix $R\ge0$ and $\sigma>0$, and suppose that
every coordinate subset $J$ admits
one centered signing law $U^J$ such that
\begin{equation}
 \|A_JU^J\|_K\le R\quad\hbox{almost surely},
                    \qquad U^J\cx\sigma G_J.
 \label{eq:centered-hard-gaussian-only-hypothesis}
\end{equation}
Then every $y\in[-1,1]^N$ admits one signing law $\mu_y$
with mean $y$ such that, for
$J(y)=\{i:|y_i|<1\}$,
\begin{equation}
 \|A(X-y)\|_K\le2R\quad\hbox{almost surely},
 \qquad
 X-y\cx\frac{2\sigma}{\sqrt3}G_{J(y)}.
 \label{eq:centered-hard-gaussian-complete-conclusion}
\end{equation}
That same law satisfies every complete matrix and quantum
marginal comparison at coordinate weight
\[
                              c=\frac1{2\sigma^2\log2},
\]
with its actual Bernoulli marginals and with no additive
defect.  In particular, for all positive definite matrix
pairs and every Hermitian $H$,
\begin{align}
 &\E_{\mu_y}\tr\exp\left(H+c\sum_i\log A_i(X_i)\right)
 \nonumber\\
 &\quad\le
 \tr\exp\left(H+c\sum_i
       \log\left[\frac{1-y_i}{2}A_i(-1)
                         +\frac{1+y_i}{2}A_i(1)\right]\right).
 \label{eq:centered-hard-complete-all-means}
\end{align}
All joint convex objectives of $(X-y,A(X-y))$ obey the
linear image of the Gaussian comparison in
\eqref{eq:centered-hard-gaussian-complete-conclusion}.
If $(1+y)/2$ has denominator $2^m$, the sampler uses at
most $m$ centered calls and $O(mN)$ additional arithmetic,
apart from forming the coordinate restrictions.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:centered-sign-complete-equivalence}
supplies every centered law in
\eqref{eq:centered-hard-gaussian-only-hypothesis} with
complete coordinate weight $c=1/(2\sigma^2\log2)$.
Apply the centered-law extension and its matrix version
from \cite{ErcanArbitraryNorms}; we recall the argument
to make the same-law assertion explicit.

First put $x=(1+y)/2$ and suppose that $x$ is dyadic
with denominator $2^m$.  At denominator $2^j$, let $J$
be the coordinates having odd numerators and add
$2^{-j}U^J$ on $J$.  This stays in the cube, preserves
the conditional mean, and makes every numerator even.
Initially integral coordinates never move.
The terminal vertex $V\in\{0,1\}^N$ has mean $x$ and
hard error at most
$R\sum_{j=1}^m2^{-j}\le R$.
The centered conditional Gaussian comparator at stage
$j$ is dominated by
$\sigma2^{-j}G_{J(y)}$.
Successive conditional convex comparisons and Gaussian
convolution give
\[
 V-x\cx\sigma\left(\sum_{j=1}^m4^{-j}\right)^{1/2}
                G_{J(y)}
       \cx\frac{\sigma}{\sqrt3}G_{J(y)}.
\]

For fixed matrix pairs put
$M_i(t)=(1-t)A_i(-1)+tA_i(1)$ and
\[
              \Phi(z)=\tr\exp\left(H+c\sum_i\log M_i(z_i)\right).
\]
At a stage of size $\delta=2^{-j}$, use
\eqref{eq:centered-sign-complete-matrix} with the two
tests $M_i(z_i-\delta)$ and $M_i(z_i+\delta)$ on the
active coordinates.  Their average is $M_i(z_i)$;
unchanged terms are absorbed into the Hermitian offset.
Thus $\Phi$ is a supermartingale for the same dyadic
sampler.  This proves its matrix inequality with exact
initial means $x$.

Approximate an arbitrary $x$ by dyadic points in its
minimal cube face and take a convergent subsequence of
the finite vertex laws.  Means, the closed hard bound,
all continuous convex comparisons, and every fixed
matrix inequality pass to the limit.  This one limit
law works for every test because each approximating law
does so.  Set $X=2V-\one$ to obtain the claimed constants.
The complete quantum form follows from
Theorem~\ref{thm:quantum}.  The dyadic operation count is
immediate; the compact limit does not assert efficient
exact sampling for arbitrary real means.
\end{proof}

Thus the unconstrained binary programme can formulate its
remaining strong-law objective using centered hereditary
hard and coefficient-Gaussian comparisons alone.
The complete information conclusions follow from those
same laws and persist under prescribed-mean extension.
Constrained extensions use centered laws on admissible
dyadic cells.  The integral base-polytope construction in
\cite{ErcanArbitraryNorms} identifies the relevant cells
with matroid base polytopes and transfers the same
complete matrix argument.  These consequences retain a
universal positive information coefficient.
The sharp all-matroid frontier in
Proposition~\ref{prop:complete-deletion-bridge} asks for
every complete coordinate weight $c<1/2$ at the optimal
physical slack scale and remains open.

\subsection{Biased signs and their actual marginal laws}
\label{subsec:biased-sign-transfer}

The Gaussian mean inequality also controls a fixed biased
binary law.  The coefficient records each actual marginal
variance, and the full covariance shape can be retained.

\begin{lemma}[Sharp biased binary entropy bound]
\label{lem:biased-binary-entropy-bkm-upper}
Let $0<p<1$, $q=1-p$, $A_+,A_-\succeq0$, and put
\[
 M=pA_++qA_-,\qquad Z=2pq(A_+-A_-),\qquad
 K(p)=\max\left\{\frac p q\log\frac1p,\frac q p\log\frac1q\right\}.
\]
Then, on $\supp M$,
\begin{equation}
 p\tr(A_+\log A_+)+q\tr(A_-\log A_-)-\tr(M\log M)
       \le\frac{K(p)}{4pq}\langle Z,Z\rangle_M .
 \label{eq:biased-binary-entropy-bkm-upper}
\end{equation}
The constant $K(p)$ is optimal. It equals $\log2$ at $p=1/2$
and is strictly less than one for $0<p<1$.
\end{lemma}
\begin{proof}
For reference the order property of $T_M$ proved in
Lemma~\ref{lem:binary-entropy-bkm-upper} gives, for every
$A\succeq0$ supported on $\supp M$,
\begin{equation}
 \tr(A(\log A-\log M)-A+M)
       \le\langle A-M,A-M\rangle_M .
 \label{eq:generalized-relative-entropy-bkm-upper}
\end{equation}
Indeed, along $M+t(A-M)\succeq(1-t)M$ the Hessian is
bounded by $(1-t)^{-1}T_M$, cancelling the Taylor weight $1-t$.

For the sharper binary estimate let $D=A_+-A_-$ and replace
$A_+,A_-$ by $M+tqD,M-tpD$ on the left of
\eqref{eq:biased-binary-entropy-bkm-upper}. This function of $t$
has zero value and derivative at zero. Use the operators $C_s$
of Lemma~\ref{lem:binary-entropy-bkm-upper} with
$C=C_s(M)$, $B=C^{-1/2}C_s(D)C^{-1/2}$ and
$W=C^{-1/2}D$. The spectrum of $B$ lies in $[-1/q,1/p]$.
The second derivative divided by $pq$ is
\[
 \int_0^1\left\langle W,
       \left[q(I+tqB)^{-1}+p(I-tpB)^{-1}\right]W
              \right\rangle_{\rm HS}\,ds.
\]
Taylor integration therefore multiplies each spectral component
of the squared norm of $W$ by
\[
 k(x)=\int_0^1(1-t)\left[\frac q{1+tqx}
                                +\frac p{1-tpx}\right]dt .
\]
This is convex on the spectral interval. Its endpoint values are
$k(-1/q)=(q/p)\log(1/q)$ and $k(1/p)=(p/q)\log(1/p)$.
The integrands extend by integration at the endpoints, since
each weighted reciprocal is bounded by one. As
$\int_0^1\|W\|_{\rm HS}^2\,ds=\langle D,D\rangle_M$, the maximum
of the two endpoint values proves the assertion. Taking one
scalar input zero and the other positive realizes each endpoint.
The strict bound follows from $\log x<x-1$ for $x>1$.
\end{proof}

\begin{theorem}[Gaussian comparison gives complete information at biased means]
\label{thm:biased-sign-gaussian-complete}
Let $S\in\{-1,1\}^n$ have any law $\mu$ with mean
$\theta=\E S$, and suppose
\[
                        S-\theta\cx N(0,\Sigma).
\]
Omit deterministic coordinates and put $p_i=(1+\theta_i)/2$. Every nonnegative weight
vector $c$ satisfying
\begin{equation}
 2\Sigma^{1/2}
     \diag_i\left(\frac{K(p_i)c_i}{1-\theta_i^2}\right)
                  \Sigma^{1/2}\preceq I
 \label{eq:biased-sign-information-shape}
\end{equation}
has, on the same law, the complete marginal inequality
\begin{equation}
 \sum_i c_iH_{\mu_i}\bigl(\E[F\mid S_i]\bigr)\le H_\mu(F)
 \label{eq:biased-sign-complete-marginal}
\end{equation}
for every positive matrix function in every finite size.
Equivalently, every supported classical--quantum input
with its actual quantum marginal satisfies
\begin{equation}
 D(\rho_{SQ}\Vert\mu\otimes\rho_Q)
       \ge\sum_i c_iD(\rho_{S_iQ}\Vert\mu_i\otimes\rho_Q).
 \label{eq:biased-sign-complete-entropy}
\end{equation}
The equivalent matrix form is
\begin{align}
 &\E_\mu\tr\exp\left(H+\sum_i c_i\log A_i(S_i)\right)
 \notag\\
 &\quad\le
 \tr\exp\left(H+\sum_i c_i
       \log\bigl[p_iA_i(1)+(1-p_i)A_i(-1)\bigr]\right)
 \label{eq:biased-sign-complete-matrix}
\end{align}
for every Hermitian offset $H$ and positive definite matrix
pairs $A_i(-1),A_i(1)$.
All weights and tests may be selected after $\mu$.

In particular, $S-\theta\cx\sigma G_n$ gives
\begin{equation}
                         c_i=\frac{1-\theta_i^2}{2K(p_i)\sigma^2}.
 \label{eq:biased-sign-isotropic-weights}
\end{equation}
Coefficient subgaussianity with proxy $v^2I$ gives the same
conclusion with $\sigma^2=C_{\rm sg}^2v^2$.
Singular $\Sigma$ is allowed.
\end{theorem}

\begin{proof}
Put $M=\mu F$ and $Z_i=\mu[(S_i-\theta_i)F]$.
The conditional matrices $A_\pm=\E[F\mid S_i=\pm1]$ have
weighted mean $M$ and satisfy
$Z_i=2p_i(1-p_i)(A_+-A_-)$.
Lemma~\ref{lem:biased-binary-entropy-bkm-upper} gives
\[
 H_{\mu_i}(\E[F\mid S_i])
                       \le\frac{K(p_i)\langle Z_i,Z_i\rangle_M}
                                      {1-\theta_i^2}.
\]
Every matrix entry of the vector $Z$ lies in $\ran\Sigma$:
convex order forces every null direction of $\Sigma$ to
vanish on $S-\theta$.
Condition \eqref{eq:biased-sign-information-shape} therefore
implies
\[
 \sum_i\frac{K(p_i)c_i}{1-\theta_i^2}\langle Z_i,Z_i\rangle_M
 \le\frac12\sum_{i,j}(\Sigma^\dagger)_{ij}
                                     \langle Z_i,Z_j\rangle_M
 \le H_\mu(F),
\]
where the last step is
Theorem~\ref{thm:gaussian-bkm-mean-entropy}.
This proves \eqref{eq:biased-sign-complete-marginal}.
Set $F(s)=\rho_s/\mu(s)$ for an arbitrary normalized input
to obtain \eqref{eq:biased-sign-complete-entropy}.
The mean matrix is exactly $\rho_Q$.
The entropy-to-matrix duality in
Lemma~\ref{lem:entropy-to-matrix} gives
\eqref{eq:biased-sign-complete-matrix}, including its offset.
The isotropic and subgaussian statements are direct
specializations.
\end{proof}

\begin{corollary}[Classical and complete information for biased bits]
\label{cor:biased-binary-ribbon-comparison}
For any law of bits with nonconstant marginal probabilities
$p_i$, let $\mathcal R_{\rm scal}$ and $\mathcal R_{\rm comp}$
be its scalar and complete matrix entropy regions, defined as
in Corollary~\ref{cor:unbiased-binary-ribbon-comparison} with
the actual marginals.  Write
\[
 b(p)=\frac{1-2p}{2\log((1-p)/p)},\qquad b(1/2)=1/4.
\]
Then every $\lambda\in\mathcal R_{\rm scal}$ gives
\begin{equation}
 \left(\frac{p_i(1-p_i)}{K(p_i)b(p_i)}
                    \frac{\lambda_i}{2C_{\rm sg}^2}\right)_i
                          \in\mathcal R_{\rm comp}.
 \label{eq:biased-binary-ribbon-comparison}
\end{equation}
For unbiased bits this is the earlier universal-factor
inclusion.  The coefficient depends explicitly on the
marginal means for general biased laws.
\end{corollary}
\begin{proof}
First assume every $\lambda_i>0$.  Scalar entropy duality
and the optimal Bernoulli exponential bound used in
Section~\ref{sec:information} give
\[
 \log\E e^{\langle t,S-\theta\rangle}
 \le\sum_i\lambda_i
        \log\E_{\mu_i}e^{t_i(S_i-\theta_i)/\lambda_i}
 \le\frac12\sum_i\frac{4b(p_i)}{\lambda_i}t_i^2.
\]
Thus the Gaussian convex-order shape is
$\Sigma=4C_{\rm sg}^2\diag_i(b(p_i)/\lambda_i)$.
Since $1-\theta_i^2=4p_i(1-p_i)$, the weights in
\eqref{eq:biased-binary-ribbon-comparison} satisfy
\eqref{eq:biased-sign-information-shape} with equality
on the active coordinate space.
If some $\lambda_i=0$, first condition any matrix test
on the positive-weight subvector.  Its coordinate
conditional matrices are unchanged and its full entropy
decreases.  Apply the positive-weight argument there.
\end{proof}

\begin{corollary}[A linear complete coefficient for bounded-bias matroid means]
\label{cor:bounded-bias-matroid-complete}
For the actual law of
Theorem~\ref{thm:all-matroid-scalar-gaussian-frontier},
omit deterministic coordinates.  Every minimum below is over
the active coordinates; when there are none, the law is
deterministic and imposes no information restriction.
On the active coordinates the law has the additional complete weights
\begin{equation}
                    d_i=\frac{2c\,x_i(1-x_i)}{K(x_i)C_{\rm sg}^2},
 \label{eq:physical-frontier-biased-weights}
\end{equation}
The same law retains its previously proved uniform weight
$c^2$.  Its scalar weight $c$ also gives the stronger vector
\begin{equation}
 \widetilde d_i=
       \frac{c\,x_i(1-x_i)}{2C_{\rm sg}^2K(x_i)b(x_i)}
                              \ge d_i,
 \label{eq:physical-frontier-biased-ks-weights}
\end{equation}
In particular, if all active means lie in
$[\delta,1-\delta]$, where $0<\delta\le1/2$, it has uniform
complete weight
\[
 \max\left\{c^2,\
       \frac{c\,\delta(1-\delta)}{2C_{\rm sg}^2K(\delta)b(\delta)}\right\},
\]
simultaneously with physical variance $R^2/(1-2c)$.
For the actual coordinate means one may take
$\max\{c^2,\min_i\widetilde d_i\}$.
\end{corollary}
\begin{proof}
The variable $S=2X-\one$ has coefficient subgaussian proxy
$1/c$, so Theorem~\ref{thm:biased-sign-gaussian-complete}
gives \eqref{eq:physical-frontier-biased-weights}.
The scalar weight $c$ and
Corollary~\ref{cor:biased-binary-ribbon-comparison}
give \eqref{eq:physical-frontier-biased-ks-weights}.
Its improvement uses $b(p)\le1/4$.
With $t=\log((1-p)/p)$,
$p(1-p)/b(p)=t/\sinh t$, continuously equal to one at $t=0$.
It decreases in $|t|$, whereas $K(p)$ increases in $|t|$
because $-s\log(s)/(1-s)$ is increasing in $s\in(0,1)$.
This proves the stated minimum at the
endpoints of the interval.  The simpler lower bound
$\max\{c^2,2c\delta(1-\delta)/C_{\rm sg}^2\}$ also follows.
All are conclusions on the same previously selected law.
\end{proof}

The nonuniform version follows from
\eqref{eq:biased-sign-information-shape} with the actual
shorted coefficient Gaussian covariance.
This proves a linear-in-$c$ complete transfer for means
bounded away from deterministic coordinates.  A uniform
bias-independent improvement throughout the full matroid
frontier remains a separate question.

\subsection{An exact Gaussian posterior representation of clique laws}

\begin{proposition}[Clique weights as Gaussian likelihoods]
\label{prop:clique-gaussian-posterior}
Let $M_0$ be a matroid and let $\|u_i\|<1$.
There exist vectors $\phi_i$ in a finite-dimensional
real Hilbert space such that
\begin{equation}
 \langle\phi_i,\phi_j\rangle
        =-\log(1-\langle u_i,u_j\rangle),\qquad
 \|\phi_i\|^2=-\log(1-\|u_i\|^2).
 \label{eq:clique-logarithmic-features}
\end{equation}
For every external field $h$, the clique law
\[
 \mu_h(S)\ \propto\
 \ind_{S\in\mathcal B(M_0)}
 e^{\sum_{i\in S}h_i}
          \prod_{\{i,j\}\subset S}(1-\langle u_i,u_j\rangle)
\]
is the posterior at observation $0$ in the Gaussian model
\begin{equation}
 V=\sum_i\phi_iX_i+G,\qquad G\sim N(0,I),
 \label{eq:clique-gaussian-observation}
\end{equation}
whose prior is the ordinary product-field matroid law
with field
$h_i+\|\phi_i\|^2/2$.
Every other observation changes only the external field.
If $\|u_i\|^2\le1-a$, then
$\max_i\|\phi_i\|^2\le-\log a$.
\end{proposition}

\begin{proof}
In a Hilbert direct sum of tensor powers put
\[
             \phi(u)=\bigoplus_{k\ge1}
                          \frac{u^{\otimes k}}{\sqrt k}.
\]
The series converges because $\|u\|<1$.
The power series for $-\log(1-t)$ gives
\eqref{eq:clique-logarithmic-features}.
Only the finite-dimensional span of the finitely many
$\phi(u_i)$ is needed.  For every base $S$,
\begin{equation}
 \log\prod_{\{i,j\}\subset S}
                   (1-\langle u_i,u_j\rangle)
 =-\frac12\left\|\sum_{i\in S}\phi_i\right\|^2
                 +\frac12\sum_{i\in S}\|\phi_i\|^2.
 \label{eq:clique-gaussian-likelihood-identity}
\end{equation}
Multiplying the specified prior by the density of
$V=0$ gives the clique weight exactly.
For an observation $v$, expansion of
$-\|v-\sum_i\phi_iX_i\|^2/2$ adds the external field
$\langle v,\phi_i\rangle$.
The final bound follows directly from
\eqref{eq:clique-logarithmic-features}.
\end{proof}

This representation gives a precise sufficient stability
problem for the remaining complete frontier.
Let $\mu_v$ be a posterior of an ordinary rank-$r$
product-field matroid law under
\eqref{eq:clique-gaussian-observation}, and set
$q=\max_i\|\phi_i\|^2$.
The pointwise estimate
\begin{equation}
 H_{\mu_v D_{r\to1}}
       \bigl((D_{r\to1})_{\mu_v}F\bigr)
       \le \frac{e^{2q}}r H_{\mu_v}(F)
 \label{eq:open-gaussian-posterior-complete-stability}
\end{equation}
for every matrix function $F$, every field and every
observation $v$, would give the selected-label bound
in \eqref{eq:desired-complete-deletion-bounds}.
The same assertion for the complementary matroid would
give its absent-label counterpart, since the complement
of a clique law is a field tilt of the same clique
construction on the dual matroid.
Here $D_{r\to1}$ retains a uniformly chosen selected
element, and $(D_{r\to1})_{\mu_v}F$ is its conditional
matrix expectation.
The representation proves
\eqref{eq:clique-gaussian-likelihood-identity};
\eqref{eq:open-gaussian-posterior-complete-stability}
is an open pointwise entropy-stability condition.
In particular, applying
Theorem~\ref{thm:gaussian-bkm-mean-entropy} to the
feature observable would itself require a Gaussian
comparison for $\sum_i\phi_i(X_i-\E X_i)$.
The established comparison for the original physical
vectors $u_i$ does not supply that additional hypothesis.

\section{Exact Gaussian information and Karcher cancellation}
\label{sec:gaussian-block-information}

The Gaussian case admits an exact complete information region.
Combining that region with positive block completions gives a
sharp information--cancellation frontier among all couplings
of prescribed Gaussian marginals.

\begin{theorem}[The exact complete information region of a Gaussian law]
\label{thm:gaussian-block-complete-region}
Let $X=(X_1,\ldots,X_n)$ be a centered jointly Gaussian vector
with block covariance $K=(K_{ij})$.  Put $A_i=K_{ii}$ and
$D=\diag(A_i)$, allowing singular matrices and unequal block
dimensions.  On the support of $K$, write $X=K^{1/2}G$ with
$G$ standard Gaussian.  If $E_i$ is the coordinate embedding
of block $i$, define
\begin{equation}
 P_i=K^{1/2}E_iA_i^\dagger E_i^*K^{1/2}.
 \label{eq:gaussian-observation-projections}
\end{equation}
These are the orthogonal projections onto the Gaussian linear
forms observed by the respective blocks.
For nonnegative weights $q_i$, the following are equivalent:
\begin{enumerate}[label=(\roman*)]
\item Every bounded positive matrix-valued $F(X)$ in every
matrix dimension satisfies
\begin{equation}
 \sum_iq_iH_{\mu_i}\bigl(\E[F\mid X_i]\bigr)\le H_\mu(F).
 \label{eq:gaussian-block-matrix-entropy}
\end{equation}
\item For every conditional state of a finite quantum register,
with its actual marginal, one has
\begin{equation}
                  \sum_iq_i I(X_i:Q)\le I(X:Q).
 \label{eq:gaussian-block-mutual-information}
\end{equation}
\item The projection inequality
\begin{equation}
                         \sum_iq_iP_i\preceq I
 \label{eq:gaussian-block-frame}
\end{equation}
holds.
\end{enumerate}
Here $\mu$ is the Gaussian source law.
If all $q_i>0$, the equivalent covariance condition is
\begin{equation}
                     K\preceq\diag_i(A_i/q_i).
 \label{eq:gaussian-block-budget}
\end{equation}
For zero weights, omit the corresponding observations.
Unless all observations are constant, the exact best uniform
weight is
\begin{equation}
 q_*(K)=\left\|D^{\dagger/2}KD^{\dagger/2}\right\|_{\op}^{-1}.
 \label{eq:gaussian-block-best-uniform}
\end{equation}

The same conditions are equivalent to the stronger
relative-entropy assertion
\begin{equation}
 \sum_iq_iD(\sigma_{X_iQ}\Vert\mu_i\otimes\sigma_Q)
             \le D(\sigma_{XQ}\Vert\mu\otimes\sigma_Q)
 \label{eq:gaussian-block-arbitrary-input}
\end{equation}
for every classical--quantum state with finite right side.
Its classical marginal may differ from $\mu$, and $\sigma_Q$
is its actual quantum marginal.
\end{theorem}

\begin{proof}
The map $A_i^{\dagger/2}E_i^*K^{1/2}$ is a partial isometry
onto $\ran A_i$, proving that $P_i$ is a projection.
Conditioning on $X_i$ is the same as conditioning on $P_iG$;
write $\mathcal E_i$ for this Gaussian conditional expectation.
For smooth positive $F$, set
\[
 \mathcal I(F)=\E\sum_a
     \tr\bigl[(\partial_aF)D\log_F[\partial_aF]\bigr],
 \qquad
 (\Gamma_F)_{ab}=
     \tr\bigl[(\partial_aF)D\log_F[\partial_bF]\bigr].
\]
The matrix $\Gamma_F$ is positive semidefinite.  The gradient
identity
$\nabla\mathcal E_iF=P_i\mathcal E_i(\nabla F)$
and conditional joint convexity from
Lemma~\ref{lem:bkm-hessian-joint-convexity} imply
\[
 \mathcal I(\mathcal E_iF)
          \le\E\operatorname{Tr}(P_i\Gamma_F).
\]
Thus \eqref{eq:gaussian-block-frame} gives
\begin{equation}
                 \sum_iq_i\mathcal I(\mathcal E_iF)
                                      \le\mathcal I(F).
 \label{eq:gaussian-block-fisher}
\end{equation}

Let $T_t$ be the Ornstein--Uhlenbeck semigroup with generator
$\Delta-x\cdot\nabla$.  Gaussian integration by parts gives
$H_\gamma(F)=\int_0^\infty\mathcal I(T_tF)\,dt$.
Each orthogonal Gaussian conditional expectation commutes with
$T_t$.  Apply \eqref{eq:gaussian-block-fisher} to $T_tF$
and integrate to obtain \eqref{eq:gaussian-block-matrix-entropy}.
Smoothing, positive regularization and compression to the support
of the mean matrix give the bounded positive semidefinite case.
This uses the same complete Gaussian entropy Hessian as the
earlier first-chaos theorem.

For conditional quantum states, put $F(x)=\rho_Q^x$.
Its matrix entropy is $I(X:Q)$, proving (ii).
Conversely, apply (ii) to a classical binary register with
conditional probabilities
$\tfrac12(1+\varepsilon h(G))$ and
$\tfrac12(1-\varepsilon h(G))$, where $h$ is bounded and centered.
Second variation at zero gives
\[
 \sum_iq_i\operatorname{Var}(\mathcal E_i h)
                                     \le\operatorname{Var}(h).
\]
Approximate $h(G)=\langle v,G\rangle$ in $L^2$ by bounded
centered functions.  The resulting inequality is
$\sum_iq_i\|P_iv\|^2\le\|v\|^2$, which is (iii).
Necessity from (i) can also be read directly from the Gaussian
exponential densities
$f_v(G)=e^{\langle v,G\rangle-\|v\|^2/2}$, for which the input
and output entropies are $\|v\|^2/2$ and $\|P_iv\|^2/2$.
Truncation justifies these unbounded tests.

For positive weights, put $B=\diag_i(A_i/q_i)$.
Positivity of $K$ gives $\ran K\subseteq\ran D=\ran B$.
The frame condition is
$K^{1/2}B^\dagger K^{1/2}\preceq I$.
The nonzero eigenvalues agree with those of
$B^{\dagger/2}KB^{\dagger/2}$, proving equivalence with
\eqref{eq:gaussian-block-budget}, including singular blocks.
The uniform specialization gives
\eqref{eq:gaussian-block-best-uniform}.

Finally, write a finite-relative-entropy input as
$\sigma_{XQ}(dx)=\mu(dx)F(x)$, with
$\E_\mu F=\sigma_Q$ and $\E_\mu\tr F=1$.
Direct evaluation of its block-diagonal logarithms gives
\[
 D(\sigma_{XQ}\Vert\mu\otimes\sigma_Q)=H_\mu(F),
\]
and the $i$th output has density $\E_\mu[F\mid X_i]$.
This identifies \eqref{eq:gaussian-block-arbitrary-input}
with \eqref{eq:gaussian-block-matrix-entropy}.
Spectral truncation and normalization extend the bounded case
to finite entropy.  Conversely, arbitrary bounded matrix
densities and homogeneity recover (i).
\end{proof}

\begin{proposition}[Covariance necessity for arbitrary couplings]
\label{prop:complete-information-block-necessity}
Let $X=(X_i)_i$ be any centered joint law with finite second
moments.  If it satisfies
\eqref{eq:gaussian-block-mutual-information} at positive weights
$q_i$ for every conditional finite quantum register, then its
covariance satisfies \eqref{eq:gaussian-block-budget}.
\end{proposition}
\begin{proof}
The bounded binary-register perturbation in the preceding proof
gives
$\sum_iq_i\operatorname{Var}(\E[h\mid X_i])
\le\operatorname{Var}(h)$ for every $h\in L^2$.
For block linear forms $g_i=\langle v_i,X_i\rangle$, put
$h=\sum_i g_i$.  Since $g_i$ is $X_i$-measurable,
\begin{align*}
 \operatorname{Var}(h)
 &=\sum_i\E[g_i\E(h\mid X_i)]\\
 &\le
 \left(\sum_iq_i^{-1}\operatorname{Var}(g_i)\right)^{1/2}
 \left(\sum_iq_i\operatorname{Var}(\E[h\mid X_i])\right)^{1/2}\\
 &\le
 \left(\sum_iq_i^{-1}\operatorname{Var}(g_i)\right)^{1/2}
                       \operatorname{Var}(h)^{1/2}.
\end{align*}
Cancel the final factor when nonzero.  Varying the $v_i$ gives
the stated covariance inequality.
\end{proof}

Gaussian sufficiency uses the full conditional expectation
operators, their Gaussian gradient identities and their common
semigroup.  The covariance condition alone does not provide
complete information for a general terminal law.

\begin{theorem}[Sharp Karcher cancellation at a complete information budget]
\label{thm:karcher-complete-information-frontier}
Let $n\ge2$, let $A_1,\ldots,A_n\succeq0$ be real symmetric
matrices of the same finite size, and let
$\Lambda(A)=\Lambda_{(1/n,\ldots,1/n)}(A_1,\ldots,A_n)$
be their Karcher mean, extended monotonically to semidefinite
inputs.  For every $\beta\ge1$, put
\begin{equation}
 c_n(\beta)=n\min\{1,(n-1)(\beta-1)\}.
 \label{eq:karcher-information-frontier}
\end{equation}
There is one jointly Gaussian coupling with
$X_i\sim N(0,A_i)$ such that simultaneously
\begin{align}
 \Cov\left(\sum_iX_i\right)
       &\preceq\sum_iA_i-c_n(\beta)\Lambda(A),
 \label{eq:karcher-information-cancellation}\\
 \frac1\beta\sum_iI(X_i:Q)&\le I(X:Q),
 \label{eq:karcher-information-quantum}\\
 \sum_iL_iX_i
       &\cx N\left(0,\beta\sum_iL_iA_iL_i^*\right)
 \label{eq:karcher-information-outputs}
\end{align}
for every conditional finite quantum state and every family
of linear output maps $L_i$ into a common finite-dimensional
space.  The stronger arbitrary-input relative-entropy
inequality \eqref{eq:gaussian-block-arbitrary-input} also holds
at $q_i=1/\beta$.  The sum has Gaussian convex-order
comparison with covariance equal to the right side of
\eqref{eq:karcher-information-cancellation}.

The coefficient $c_n(\beta)$ is the largest universal
coefficient in \eqref{eq:karcher-information-cancellation}
among all joint couplings of the prescribed Gaussian marginals
satisfying \eqref{eq:karcher-information-quantum}, including
non-Gaussian joint couplings.  Equivalently, at uniform complete
information weight $0<q\le1$, the exact universal coefficient is
\begin{equation}
 c_n^{\rm info}(q)=n\min\{1,(n-1)(q^{-1}-1)\}.
 \label{eq:karcher-information-q-frontier}
\end{equation}
\end{theorem}

\begin{proof}
Put $D=\diag(A_i)$, $S=\sum_iA_i$ and
$J=[I\ \cdots\ I]$.
The positive block-completion theorem
\cite[main square-root theorem and sharp budget theorem]{ErcanKarcher}
supplies $P\succeq0$ with
\[
 P_{ii}=A_i,\qquad
                    JPJ^*\succeq S+n(n-1)\Lambda(A).
\]
Every positive block matrix with this diagonal satisfies
$P\preceq nD$, by block factorization and Cauchy--Schwarz.
Consequently
\[
 K_0=\frac{nD-P}{n-1}
\]
is positive, has diagonal $A_i$, satisfies
$K_0\preceq nD/(n-1)$, and has
$JK_0J^*\preceq S-n\Lambda(A)$.
For $1\le\beta\le n/(n-1)$, set
$t=(n-1)(\beta-1)$ and
$K=(1-t)D+tK_0$.
Then
\[
 K\preceq\beta D,\qquad
 JKJ^*\preceq S-tn\Lambda(A).
\]
For larger $\beta$, keep $K=K_0$.
The monotone semidefinite extension follows by replacing the
$A_i$ with $A_i+\varepsilon I$ and taking a bounded limit.

Realize $K$ as one joint Gaussian covariance.
Theorem~\ref{thm:gaussian-block-complete-region} supplies
both information inequalities.  The block budget gives
\[
 \Cov\left(\sum_iL_iX_i\right)
                       \preceq\beta\sum_iL_iA_iL_i^*.
\]
Adding an independent Gaussian with the covariance difference
proves \eqref{eq:karcher-information-outputs} by conditional
Jensen.  The same argument applies to the sum correction.

For sharpness, every other coupling satisfying the information
condition has $K\preceq\beta D$ by
Proposition~\ref{prop:complete-information-block-necessity}.
Already the scalar tuple $A_i=1$ gives both upper bounds.
The matrix $R=\beta I-K$ is positive with diagonal $\beta-1$,
so $\one^*R\one\le n^2(\beta-1)$.
Hence
\[
 \one^*K\one
 \ge n\beta-n^2(\beta-1)
               =n-n(n-1)(\beta-1).
\]
A universal correction must therefore satisfy
$c\le n(n-1)(\beta-1)$.  Positivity of the sum covariance
also forces $c\le n$.  These bounds give exactly
\eqref{eq:karcher-information-frontier}.
\end{proof}

\begin{corollary}[Exact cancellation for equal Gaussian marginals]
\label{cor:gaussian-zero-sum-information}
If $A_i=A\ne0$, there is a coupling with
$\sum_iX_i=0$ almost surely and exact optimal uniform
complete information coefficient $(n-1)/n$.
\end{corollary}
\begin{proof}
Use $K_{ii}=A$ and $K_{ij}=-A/(n-1)$ for $i\ne j$.
Its normalized nonzero eigenvalues are $n/(n-1)$,
and the all-ones direction is in its kernel.
For optimality among all couplings, project onto any nonzero
one-dimensional marginal direction.  The correlation matrix
has diagonal one, trace $n$ and an all-ones null vector,
so its largest eigenvalue is at least $n/(n-1)$.
Proposition~\ref{prop:complete-information-block-necessity}
then gives the upper bound on the information coefficient.
\end{proof}

\begin{proposition}[A discrete support cost for exact cancellation]
\label{prop:zero-sum-sign-information-gap}
Let $n\ge4$ be even, and let unbiased signs
$Y_i\in\{-1,1\}$ satisfy $\sum_iY_i=0$ almost surely.
If their law has uniform complete information coefficient
$q$, then
\begin{equation}
 q\le\frac{\log\binom{n}{n/2}}{n\log2}
                                      <\frac{n-1}{n}.
 \label{eq:zero-sum-sign-information-gap}
\end{equation}
No attainment assertion is made for the first upper bound.
For $n=4$ it is $\log6/(4\log2)$, approximately $0.64624$,
whereas the Gaussian coupling attains $3/4$.
\end{proposition}
\begin{proof}
Choose the classical register $Q=Y$.  Then
$I(Y_i:Q)=H(Y_i)=\log2$ and $I(Y:Q)=H(Y)$.
The information inequality gives
$qn\log2\le H(Y)\le\log|\supp Y|$.
The hard sum condition bounds the support by
$\binom{n}{n/2}$, which is strictly less than $2^{n-1}$
for even $n\ge4$.
\end{proof}

This cost can be strengthened to a largest-atom bound:
the rare binary register supported at one atom $y$ gives
$qn\log2\le\log(1/\mu(y))$ by first-order expansion.
The Gaussian and balanced-sign models may have the same
pairwise covariance matrix, while the support restriction
forces the strict information loss above.  A transformation
from Gaussian cancellation to supported rounding must account
for this loss.  Local processing preserves some information
inequalities but need not preserve the hard sum constraint.

\subsection{Sparse and nonuniform covariance budgets}

The same entropy conversion applies to the graph-supported
completion of \cite{ErcanKarcher}.  For symmetric positive edge
weights $a_{ij}$ on a graph with no isolated vertices, put
$d_i=\sum_j a_{ij}$, $D_a=\diag(d_i)$, and let $p$ be a
probability vector.  With
\[
 \beta(a)=1-\lambda_{\min}(D_a^{-1/2}aD_a^{-1/2}),\qquad
 c(a,p)=\operatorname{cap}_{2p}
           \left(2\sum_{ij\in E}a_{ij}z_iz_j\right)
                                      \prod_i d_i^{-p_i},
\]
there is one Gaussian covariance completion with
\[
 K_{ii}=A_i,\quad K_{ij}=0\ (ij\notin E),\quad
 K\preceq\beta(a)\diag(A_i),\quad
 JKJ^*\preceq\sum_iA_i-c(a,p)\Lambda_p(A).
\]
Here $\operatorname{cap}_{2p}(f)=\inf_{z>0}f(z)/z^{2p}$.
The same law has complete information coefficient $1/\beta(a)$.
For an $r$-regular graph on $n$ vertices, uniform $p$ gives
the full correction $n\Lambda(A)$ and
\[
 \beta=1-\lambda_{\min}(A_G)/r.
\]
Thus a specified graph with $\lambda_{\min}(A_G)\ge-\varepsilon r$
has information coefficient at least $1/(1+\varepsilon)$,
using at most $nr/2$ interacting block pairs.
Separate information weights $q_i$ correspond exactly to the
separate budgets $A_i/q_i$ by
Theorem~\ref{thm:gaussian-block-complete-region}.
The exact three-input separate-budget frontier in
\cite{ErcanKarcher} therefore gives the exact complete
information frontier in its stated range $q_i\in[1/2,1]$.
The scalar-versus-operator optimization for four or more
inputs is not settled by this entropy conversion.

\section{Variable-cardinality laws, determinant weights and complete observation bounds}
\label{sec:variable-cardinality-laws}

The homogeneous occupation argument also controls Boolean laws whose
cardinality varies.  The additional coordinate in a homogenization
records the unselected particles.  Its contribution to relative
entropy is nonnegative and can be discarded.  Applying this observation
to the original law and to its complement retains the sharp complete
coordinate coefficient.  This imports random-cluster and forest laws,
and determinant laws of nonsymmetric $M$-matrices, into the same
polynomial and quantum comparisons.

For a multiaffine polynomial $f$ on $n$ variables, write
\[
 f^\vee(z)=z_1\cdots z_n f(z_1^{-1},\ldots,z_n^{-1}),\qquad
 H_rf(t,z)=t^r f(z/t),\quad r\ge\deg f.
\]
We permit different degrees in the two homogenizations.  This
convention retains the hypothesis after coordinate pinning, even
when the remaining cardinality range changes.

\begin{theorem}[Complete information from two homogeneous lifts]
\label{thm:paired-homogeneous-information}
Let $\mu$ be a probability law on a subset of $\{0,1\}^n$, with
generating polynomial $f(z)=\E_\mu z^X$.  Suppose that
$H_{r_+}f$ and $H_{r_-}f^\vee$ are Lorentzian for some degrees
$r_+,r_-$.  Put $p_i=\mu X_i$.  Then, in every finite matrix
dimension, every positive matrix function $F$ satisfies
\begin{align}
 \sum_i p_i D(A_i\Vert\sigma)&\le H_\mu(F),
       &A_i&=\E[F\mid X_i=1],\label{eq:lift-occupied-entropy}\\
 \sum_i(1-p_i)D(B_i\Vert\sigma)&\le H_\mu(F),
       &B_i&=\E[F\mid X_i=0],\label{eq:lift-absent-entropy}
\end{align}
where $\sigma=\mu F$ and
$D(A\Vert\sigma)=\tr[A(\log A-\log\sigma)-A+\sigma]$.
Terms of probability zero are omitted.  Consequently
\begin{equation}
 \frac12\sum_i H_{\mu_i}(\E[F\mid X_i])\le H_\mu(F).
 \label{eq:lift-half-information}
\end{equation}
The coefficient $1/2$ is sharp over this class.  The same statements
hold under every positive external field, every coordinate pinning
of positive probability, every nonzero fixed-cardinality conditioning,
and every exposed-face limit.

The corresponding complete classical--quantum inequality is
\begin{equation}
 \frac12\sum_i D(\rho_{X_iQ}\Vert\mu_i\otimes\rho_Q)
       \le D(\rho_{XQ}\Vert\mu\otimes\rho_Q),
 \label{eq:lift-quantum-information}
\end{equation}
for arbitrary supported classical--quantum states, including those
whose classical marginal differs from $\mu$.
\end{theorem}

\begin{proof}
The coefficient law of $H_{r_+}f$ is the occupation
$\alpha=(r_+-|X|,X_1,\ldots,X_n)$ of $r_+$ particles.
Retain one uniformly chosen particle.  If label $i\ge1$ is observed,
its probability is $p_i/r_+$ and the conditional matrix mean is $A_i$.
The complete Lorentzian deletion inequality
\cite[Theorem~2.1]{ErcanLorentzian}, also proved for arbitrary
occupations in \cite{ErcanPosteriorEntropy}, gives
\[
 \sum_{i=0}^n m_iD(C_i\Vert\sigma)\le H_\mu(F),
 \qquad m_i=\E\alpha_i,\quad
 C_i=\frac{\E[\alpha_i F]}{m_i}.
\]
Indeed the one-particle entropy is $r_+^{-1}$ times this sum:
$\sum_i m_i=r_+$ and $\sum_i m_iC_i=r_+\sigma$ cancel the
linear terms.  The $i=0$ term is nonnegative by Klein's inequality.
Discarding it proves \eqref{eq:lift-occupied-entropy}.  Degree zero
is deterministic and causes no difficulty.  Apply the same argument
to the occupation of the complementary set to obtain
\eqref{eq:lift-absent-entropy}.  Their sum is exactly the sum of the
binary marginal entropies, proving \eqref{eq:lift-half-information}.

For quantum states write the source blocks as $\rho_x$ and set
$F(x)=\rho_x/\mu(x)$.  Then $\sigma=\rho_Q$; the entropy on the
right is $D(\rho_{XQ}\Vert\mu\otimes\rho_Q)$ and each marginal
entropy has the corresponding interpretation.  Positive
regularization and finite-state continuity handle singular blocks.
For sharpness, use the two states $(1,0),(0,1)$: either coordinate
identifies the full state, so the two marginal entropies each equal
the joint entropy.

Fields are positive variable rescalings of both lifts.  Pinning a
coordinate to one differentiates the first lift and specializes that
coordinate to zero in the complementary lift; pinning to zero
reverses these operations.  Differentiation may reduce only one of
the two degrees.  Both operations preserve Lorentzianity, which
explains the use of possibly different degrees.  Exposed faces are
coefficientwise limits after normalization of fields.  The
Lorentzian cone and the finite entropy inequalities are closed under
these limits.

For fixed-cardinality conditioning, the degree-$k$ part is
\[
 f_{[k]}(z)=\frac1{(r_+-k)!}
 \left.\partial_t^{r_+-k}H_{r_+}f(t,z)\right|_{t=0}.
\]
It is Lorentzian whenever nonzero. Its complement is the
degree-$(n-k)$ part of $f^\vee$, obtained from the other lift by
the same operations. Thus the conditioned law has homogeneous
complementary Lorentzian polynomials, and in particular retains
the paired-lift hypothesis.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,
  box/.style={draw=Blue,rounded corners=3pt,fill=Pale,
    align=center,text width=6.1cm,minimum height=1.05cm,font=\small},
  entropyarrow/.style={->,thick,draw=Blue}]
 \node[box] (plus) at (-3.35,0)
  {Occupied lift\\$\alpha=(r_+-|X|,X)$};
 \node[box] (minus) at (3.35,0)
  {Complementary lift\\$\alpha^\vee=(r_--n+|X|,\mathbf1-X)$};
 \node[box] (occupied) at (-3.35,-1.85)
  {$\displaystyle\sum_i p_iD(A_i\Vert\sigma)\le H_\mu(F)$};
 \node[box] (absent) at (3.35,-1.85)
  {$\displaystyle\sum_i(1-p_i)D(B_i\Vert\sigma)\le H_\mu(F)$};
 \draw[entropyarrow] (plus) -- node[left,font=\scriptsize,align=right]
  {one-particle deletion;\\discard dummy term} (occupied);
 \draw[entropyarrow] (minus) -- node[right,font=\scriptsize,align=left]
  {one-particle deletion;\\discard dummy term} (absent);
 \node[box,text width=9.7cm,draw=Teal,fill=Teal!5] (half) at (0,-3.6)
  {$\displaystyle\frac12\sum_i H_{\mu_i}(\E[F\mid X_i])\le H_\mu(F)$};
 \draw[entropyarrow] (occupied.south) -- (half.north west);
 \draw[entropyarrow] (absent.south) -- (half.north east);
\end{tikzpicture}
\caption{Two homogeneous lifts control the two outcomes of every bit.
The dummy occupation varies with $|X|$, but its relative-entropy
term is nonnegative.  Removing it from each deletion inequality
and averaging leaves the complete binary marginal inequality.}
\label{fig:paired-lift-entropy}
\end{figure}

\begin{corollary}[One polynomial channel and complete entropy]
\label{cor:paired-lift-polynomial-channel}
Under Theorem~\ref{thm:paired-homogeneous-information}, let $H$ be
the affine direction space of the support.  One coupling with
independent standard Gaussian vectors $(G_j)_{j\ge1}$ on $H$
satisfies, for every finite-degree Banach-valued polynomial,
\begin{equation}
 P(X)-\mu P=\E\left[
  \sum_{k=1}^{\deg P}\left(\frac\pi{\sqrt2}\right)^k
   (\mu D_H^kP)[G_1,\ldots,G_k]\,\middle|\,X\right].
 \label{eq:paired-lift-polynomial}
\end{equation}
The reverse observation channel contracts complete logarithmic
entropy and every Stieltjes trace entropy in
Corollary~\ref{cor:dual-lorentzian-polynomial-channel}, including
trace powers $1<p\le2$, by $\eta_0=1-e^{-1/2}$.
All fields, pinnings, nonzero fixed-cardinality conditionings and
exposed-face limits retain these assertions.
\end{corollary}
\begin{proof}
The binary BKM argument in
Corollary~\ref{cor:dual-lorentzian-polynomial-channel} uses only
the half-marginal inequality.  Thus every field has covariance
at most $I/2$ and complete mean metric $I/2$ with factor one.
Lemma~\ref{lem:boolean-posterior-polynomial}, with
$\Gamma=P_H/2$ and $\beta=1$, proves both assertions.
Shifted logarithms and positive Stieltjes integration give the
stated entropy class.  The conditional expectation is an identity
on one sequence, so all degrees and all finite collections of
polynomial observables retain their joint convex comparisons.
\end{proof}

\subsection{Matroid and determinant laws covered by the lifts}

\begin{corollary}[Random-cluster laws, forests and valuated bases]
\label{cor:random-cluster-complete}
Theorems~\ref{thm:paired-homogeneous-information} and
\ref{thm:complete-random-revelation} and
Corollary~\ref{cor:paired-lift-polynomial-channel} apply to
\begin{equation}
 \mu(A)\propto q^{-r_M(A)}\lambda^A,
       \qquad 0<q\le1,\quad\lambda_i>0,
 \label{eq:random-cluster-complete-law}
\end{equation}
for every matroid $M$, and to the product-weighted laws on all
independent sets or all spanning sets.  They also apply to
$\mu(B)\propto e^{-t\varphi(B)}\lambda^B$ on matroid bases,
where $t\ge0$ and $\varphi$ is an $M$-convex valuation.
Each class retains its feasible prescribed means by field fitting
and exposed-face limits.  On graphs, the independent-set case gives forests of arbitrary
size.  The spanning-set case gives subgraphs with the same connected
components as the underlying graph, hence connected spanning
subgraphs when that graph is connected.
\end{corollary}
\begin{proof}
The degree-$n$ homogenization of
\eqref{eq:random-cluster-complete-law} is Lorentzian by
\cite[Theorem~4.10]{BrandenHuh}.  Under complementation
$B=[n]\setminus A$, matroid duality rewrites the weight as
\[
 q^{-r_{M^*}(B)}\prod_{i\in B}\frac q{\lambda_i},
\]
up to a constant.  Thus the complementary homogenization is
Lorentzian too.  Letting $q\downarrow0$ with $\lambda_i=qa_i$
gives weights $a^A$ on independent sets; keeping $\lambda_i=a_i$
and multiplying by $q^{r_M([n])}$ gives weights on spanning sets.
Both paired lifts pass to their nonzero coefficientwise limits.
For valuated bases, \cite[Theorem~3.14]{BrandenHuh} supplies
Lorentzianity, and the $M$-convex exchange condition is preserved
by complementation.  Finally, the strictly convex log-partition
function on the affine direction space fits any relative-interior
mean.  A supporting field and a limit give every boundary mean.
\end{proof}

The complementary determinant lift used next is already established
by Fang--Ma \cite[Corollary~4.7]{FangMaIdeal}.  We include an
elementary proof using the positivity of an $M$-matrix resolvent;
this also identifies the exact nonsymmetric hypothesis.

\begin{lemma}[The two determinant homogenizations]
\label{lem:two-determinant-lifts}
If $A$ is a real $n\times n$ $M$-matrix, then both
\begin{equation}
 \det(tI+\diag(z)A),\qquad \det(tA+\diag(z))
 \label{eq:two-determinant-lifts}
\end{equation}
are Lorentzian.  Symmetry and diagonal symmetrizability of $A$
are unnecessary.
\end{lemma}
\begin{proof}
The first assertion is \cite[Theorem~4.15]{BrandenHuh}.
For the second, first suppose $A$ is nonsingular.  We show by
induction that
$z\mapsto\det(A+\diag z)^{1/n}$ is concave for $z\ge0$.
In a last-coordinate Schur complement write
\[
 A=\begin{pmatrix}A_0&-b\\-c^*&a\end{pmatrix},\quad b,c\ge0,
\]
so the determinant is $g(z')u(z)$, where
\[
 g(z')=\det(A_0+\diag z'),\quad
 u(z)=a+z_n-c^*(A_0+\diag z')^{-1}b>0.
\]
The function subtracted in $u$ is convex.  To see this, write
$A_0=D-C$ with $D$ positive diagonal and $C\ge0$, $C_{ii}=0$.
The Neumann expansion of $(D+\diag z'-C)^{-1}$ converges
entrywise for $z'\ge0$.  Each entry is a positive sum of terms
of the form $c_\alpha\prod_i(D_{ii}+z_i)^{-\alpha_i}$,
which are log-convex and hence convex.  The increasing finite
partial sums therefore have a convex finite limit.  This proves
concavity of $u$.  By induction $g^{1/(n-1)}$ is concave.
The weighted geometric mean is concave and increasing in its
positive arguments, so
$g^{1/n}u^{1/n}=(g^{1/(n-1)})^{(n-1)/n}u^{1/n}$ is concave.

Put $q(t,z)=\det(tA+\diag z)$.  Its support is the full
homogenized Boolean support and is $M$-convex.  Each
$\partial_{z_i}q$ is the corresponding determinant for a principal
submatrix, so induction establishes every quadratic derivative
containing a $z$ derivative.  It remains to consider
$\partial_t^{n-2}q$.  With $f(z)=\det(A+\diag z)$, its Hessian,
after the positive factor $(n-2)!$ is removed and the $t$
coordinate is placed last, is
\[
 \begin{pmatrix}
  \nabla^2 f(0)&(n-1)\nabla f(0)\\
  (n-1)\nabla f(0)^*&n(n-1)f(0)
 \end{pmatrix}.
\]
Its Schur complement is
$\nabla^2 f(0)-(1-1/n)\nabla f(0)\nabla f(0)^*/f(0)$,
which is negative semidefinite by the root concavity just proved.
The Hessian has at most one positive eigenvalue.  The quadratic
derivative characterization of Lorentzian polynomials finishes
the induction; degrees zero and one are immediate.  Replace a
singular $A$ by $A+\varepsilon I$ and use coefficientwise
closedness.
\end{proof}

\begin{corollary}[Complete information for nonsymmetric determinant laws]
\label{cor:m-matrix-complete-information}
For every real $M$-matrix $A$ and positive activities $\lambda_i$,
the law
\begin{equation}
 \mu(S)\propto\det(A_{S,S})\lambda^S
 \label{eq:m-matrix-complete-law}
\end{equation}
satisfies Theorem~\ref{thm:paired-homogeneous-information},
Corollary~\ref{cor:paired-lift-polynomial-channel}, and the
revelation bounds below.  These statements also hold for principal
minor laws of inverse $M$-matrices. Coordinate pinnings, external
fields, nonzero fixed-cardinality conditionings, exposed faces and
feasible prescribed means are retained.
The complete coefficient $1/2$ is sharp over this class and its
field limits.
\end{corollary}
\begin{proof}
The generating polynomial is $f(z)=\det(I+\diag(\lambda z)A)$.
Its complementary polynomial is
$f^\vee(z)=\lambda^{[n]}\det(A+\diag(z/\lambda))$.
The degree-$n$ homogenizations are precisely the two polynomials
in Lemma~\ref{lem:two-determinant-lifts}, after positive rescaling.
For an inverse $M$-matrix $B=A^{-1}$, Jacobi's identity
$\det B_{S,S}=\det A_{S^c,S^c}/\det A$ makes its law a
complementary law with inverted activities.  The remaining
closure and mean assertions follow as before.  For sharpness,
take $A=\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)$
and send equal activities to infinity.  Its law converges to
the two-state example in
Theorem~\ref{thm:paired-homogeneous-information}.
\end{proof}

For example, $A=\left(\begin{smallmatrix}2&-1&0\\0&2&-1\\-1&0&2
\end{smallmatrix}\right)$ gives
$f(t,t,t)=(1+t)(1+5t+7t^2)$.
Its nonreal diagonal zeros exclude real stability, while the
complete entropy and polynomial conclusions above still apply.
Thus the determinant application extends beyond strongly Rayleigh
laws.

\subsection{Sharp information loss under random coordinate revelation}

\begin{theorem}[Complete random-revelation bounds]
\label{thm:complete-random-revelation}
Assume Theorem~\ref{thm:paired-homogeneous-information}, with
$n\ge2$.  Choose a uniformly random $k$-subset $R\subseteq[n]$
independently of $X$, and report $(R,X_R)$.  The resulting channel
contracts complete logarithmic entropy by
\begin{equation}
 \eta_{n,k}=1-\frac{(n-k)(n-k-1)}{n(n-1)},
       \qquad 0\le k\le n.
 \label{eq:fixed-size-revelation}
\end{equation}
If coordinates are instead revealed independently with
probabilities $a_i\in[0,1]$, while retaining the mask, a valid
coefficient is
\begin{equation}
 \eta(a)=\max_{i\ne j}(a_i+a_j-a_i a_j).
 \label{eq:independent-revelation}
\end{equation}
Both coefficients are sharp uniformly over the class.  They
retain arbitrary finite quantum side information, and the same
Stieltjes trace entropy class as
Corollary~\ref{cor:paired-lift-polynomial-channel}.  For $n=1$
the independent-revelation coefficient is $a_1$.
\end{theorem}
\begin{proof}
Let $H=H_\mu(F)$ and reveal coordinates in uniform random order.
After $j$ reveals, condition on their identities and values.
The remaining law retains the paired-lift hypothesis, so the
average entropy gained by revealing one of its $n-j$ coordinates
is at most $\min\{1,2/(n-j)\}$ times its residual entropy.
Consequently the expected residual entropy after $k$ reveals
is at least
\[
 H\prod_{j=0}^{k-1}\max\{0,1-2/(n-j)\}
   =H\frac{(n-k)(n-k-1)}{n(n-1)}
\]
when $k\le n-1$; for $k=n$ use the zero residual directly.
The entropy chain rule gives \eqref{eq:fixed-size-revelation}.

For the independent mask, the half-vector inequality and
single-coordinate data processing imply every nonnegative
weight vector $w$ satisfying $w_i\le1$ and $w_i+w_j\le1$.
Indeed, if $h=\max_iw_i>1/2$ at $i_0$, then
$w\le(2h-1)e_{i_0}+(2-2h)\boldsymbol1/2$; otherwise the
half vector suffices.  This implication also holds in every
conditional law.  Reveal coordinate $i$ at independent
exponential rate $b_i=-\log(1-a_i)$, initially with $a_i<1$.
Put $B=\max_{i\ne j}(b_i+b_j)$.  The weighted inequality
with $w_i=b_i/B$ bounds the derivative of expected revealed
entropy $g(t)$ by $g'(t)\le B(H-g(t))$.  Hence
$g(1)\le(1-e^{-B})H$, which is \eqref{eq:independent-revelation}.
The cases $B=0$ and $a_i=1$ follow directly or by continuity.
This is the revelation argument of the homogeneous Gamma
comparison \cite{ErcanGammaObservations}, applied to the enlarged
conditional class.

For sharpness, put the two-state law $(1,0),(0,1)$ on a chosen
pair and make the other coordinates deterministic.  The state is
known exactly when the reported mask meets that pair.  These
probabilities are exactly \eqref{eq:fixed-size-revelation} and,
for a maximizing pair, \eqref{eq:independent-revelation}.
Scalar tests already attain the bounds.  Shifted logarithms
and positive integration prove the other entropy cases.
\end{proof}

In particular, if $X\sim\mu$ is encoded into a quantum register
$Q$, \eqref{eq:lift-quantum-information} reads
$\sum_i I(X_i:Q)\le2I(X:Q)\le2\log\dim Q$.
If separate measurements recover bit $i$ with error $e_i\le1/2$,
binary Fano gives the concrete storage lower bound
\begin{equation}
 \log\dim Q\ge\frac12\sum_i[\hbin(p_i)-\hbin(e_i)],
 \label{eq:lift-random-access}
\end{equation}
with negative summands replaceable by zero.  The logarithm and
binary entropy use the same base.  The law is the prescribed
forest, random-cluster or determinant law throughout.

\subsection{Quadratic interactions that retain a common comparison}

The preceding law classes also give concrete applications of the
quadratic-likelihood cancellation theorem from
\cite{ErcanPosteriorEntropy}.  This step retains the exact interacted
probabilities, even when the interaction leaves the Lorentzian class.

\begin{corollary}[Interacted forest, random-cluster and determinant laws]
\label{cor:paired-lift-interactions}
Let $\nu$ satisfy Theorem~\ref{thm:paired-homogeneous-information}
on an affine support $x_0+H$ with $\dim H\ge1$.  Let $J$ be a selfadjoint operator on
$H$, and put
\[
 \omega=\tfrac12\bigl(\lambda_{\max}(J)-\lambda_{\min}(J)\bigr)<1.
\]
For every field $h$, the exact law
\[
 \mu_{J,h}(x)\propto
 e^{\langle h,x\rangle+\frac12\langle x-x_0,J(x-x_0)\rangle}\nu(x)
\]
has one polynomial channel with degree-$k$ coefficient
\begin{equation}
 \left(\frac\pi{\sqrt{2(1-\omega^2)}}\right)^k
 \label{eq:interacted-lift-coefficient}
\end{equation}
in the form of \eqref{eq:paired-lift-polynomial}.  Its complete
logarithmic and Stieltjes trace entropy contraction coefficient is
at most $(1+\omega)/2$.  If $\omega=0$, the interaction is affine
on the support, so the stronger coefficient $1-e^{-1/2}$ from
Corollary~\ref{cor:paired-lift-polynomial-channel} applies.
The statements pass to exposed faces with the compressed
interaction; their spectral width cannot increase.
\end{corollary}
\begin{proof}
All matrices below act on $H$.  Set
\[
 \Theta=J+(1-\omega-\lambda_{\min}(J))I_H,
 \qquad S=\Theta^{-1}.
\]
The eigenvalues of $\Theta$ lie in $[1-\omega,1+\omega]$.
Observe $W=X-x_0+N_S$.  In its likelihood the quadratic
interaction is canceled up to a scalar multiple of $|X-x_0|^2$.
This squared norm is affine on the Boolean support.  Every
posterior is therefore an external field of the original law
$\nu$, and has covariance and complete mean metric at most
$B=I_H/2$ with factor one.  The smoothed law has curvature
\[
 K=\Theta-\tfrac12\Theta^2
       \succeq\tfrac12(1-\omega^2)I_H.
\]
The rotation kernel and finite inverse heat operator in the proof
of Lemma~\ref{lem:boolean-posterior-polynomial} give
\eqref{eq:interacted-lift-coefficient}.

For clarity, the terminal entropy calculation uses the mean
function $G(w)=\E[F\mid W=w]$, whose gradient is $S^{-1}V$.
The complete Gaussian logarithmic Sobolev inequality transported
through the curvature bound gives
\[
 H_{\mathcal L(W)}(G)
 \le\frac12\E\sum_{i,j}(S-B)^{-1}_{ij}\mathcal Q_G(V_i,V_j)
 \le\frac\lambda{1-\lambda}\E H_{\nu_W}(F),
 \qquad \lambda=\|B^{1/2}\Theta B^{1/2}\|=\frac{1+\omega}{2}.
\]
The entropy chain rule gives contraction $\lambda$; every
subsequent Gaussian-sequence observation retains it.
The shifted-logarithm argument gives the other stated entropies.
At $\omega=0$ the scalar quadratic is affine on the source.
An exposed face restricts $J$ to a subspace, whose extreme
eigenvalues lie between the original extremes.
\end{proof}

\begin{proposition}[The weaker hypothesis of complementary log-concavity]
\label{prop:complementary-logconcavity-gap}
Suppose only that $f$ and $f^\vee$ are log-concave on the
positive orthant.  Then every scalar density satisfies the
half-marginal entropy inequality.  Every matrix density satisfies
the corresponding inequality with coefficient $1/4$.
Both assertions are uniform over all positive external fields.
\end{proposition}
\begin{proof}
At each field, log-concavity gives covariance $C\preceq\diag p$
and $C\preceq\diag(1-p)$.  For scalar entropy, let $I(q)$ be
the least relative entropy among laws with mean $q$.
Its Hessian in the relative interior of the mean polytope is
the inverse covariance on the affine direction space.  The
variational formula for that inverse gives
\[
 \nabla^2 I(q)\succeq\diag_i(q_i^{-1}),\qquad
 \nabla^2 I(q)\succeq\diag_i((1-q_i)^{-1})
\]
as quadratic forms on tangent vectors.  Integrating each
inequality along the segment from the reference mean $p$ to $q$
and then averaging gives
$I(q)\ge\tfrac12\sum_iD(\operatorname{Ber}(q_i)\Vert
\operatorname{Ber}(p_i))$.  Boundary means follow by limits.
This is the scalar half-marginal inequality.

Monotonicity of parallel addition gives
$C=2(C:C)\preceq2(\diag p:\diag(1-p))
=2\diag_i(p_i(1-p_i))$.  Apply
Theorem~\ref{thm:field-transfer} with $\kappa=2$ to obtain
the complete coefficient $1/4$.  Constant coordinates are
omitted; singular covariances follow by continuity.
\end{proof}

\begin{question}[Complete entropy from complementary log-concavity]
\label{question:logconcavity-complete}
If a finite Boolean law has log-concave generating polynomial
and log-concave complementary polynomial, must it satisfy
\eqref{eq:lift-half-information} in every matrix dimension?
\end{question}

Theorem~\ref{thm:paired-homogeneous-information} gives the answer
under finite Lorentzian homogenizations. Theorem~\ref{lc:complete}
below answers Question~\ref{question:logconcavity-complete}
affirmatively in full and strengthens the matrix coefficient in
Proposition~\ref{prop:complementary-logconcavity-gap} to $1/2$.
The original covariance-based proof is retained above; the sharper
result uses translated homogenizations whose degrees may diverge.


\section{Complete entropy from complementary log-concavity}
\label{lc:section}

The high-degree homogenization below removes the lift hypothesis
from the complete half-marginal inequality. The approximation is
one-sided: the occupied and absent inequalities are passed to the
limit separately. No common approximation of a polynomial and its
complement is required.

\begin{lemma}[Flat logarithmic directions of a multiaffine polynomial]
\label{lc:flat}
Let $g$ be a nonzero multiaffine polynomial with nonnegative
coefficients, log-concave on the positive orthant. For $z>0$, put
\[
 a=g(z),\qquad b=\nabla g(z),\qquad C=\nabla^2g(z),
 \qquad M=bb^*-aC\succeq0.
\]
Then
\[
 \ker M=\{v:D_vg\equiv0\}.
\]
In particular $b\perp\ker M$, and there is $\delta_z>0$ such that
$M\succeq\delta_zbb^*$.
\end{lemma}
\begin{proof}
Suppose $Mv=0$, and write $u=b^*v$. Then
$Cv=ub/a$ and $v^*Cv=u^2/a$.
Fix a coordinate $k$, and let $z(t)=z+te_k$ remain in the
positive orthant. Multiaffinity gives
\[
 g(z(t))=a+tb_k,\quad
 \nabla g(z(t))=b+tCe_k,\quad
 \nabla^2g(z(t))=C+tD_k,
 \qquad D_k=\partial_k\nabla^2g(z).
\]
It follows that
\[
 v^*\nabla g(z(t))=\frac ua(a+tb_k)
\]
and
\[
 v^*M(z(t))v
 =t(a+tb_k)\left(\frac{u^2b_k}{a^2}-v^*D_kv\right).
\]
Log-concavity makes this expression nonnegative for both positive
and negative sufficiently small $t$. The bracket must vanish.
Consequently $v^*M(z(t))v=0$ throughout the positive-coordinate
line, and positive semidefiniteness implies $M(z(t))v=0$ there.
The ratio $D_vg(z(t))/g(z(t))=u/a$ is constant on that line.

Any two points of the positive orthant can be joined by finitely
many such coordinate segments. Repeating the argument shows
$D_vg=cg$ on the whole orthant, with $c=u/a$. This is a
polynomial identity. Comparison of highest degrees gives $c=0$,
so $D_vg\equiv0$. The converse follows by differentiating this
identity. Thus $b\perp\ker M$. Since $M$ is positive definite
on its range and $b$ belongs to that range, some
$\delta_z>0$ satisfies $M\succeq\delta_zbb^*$.
If $b=0$, any positive $\delta_z$ works.
\end{proof}

\begin{theorem}[Translated high-degree homogenization]
\label{lc:homogenization}
Let $f$ be a nonzero multiaffine polynomial with nonnegative
coefficients. It is log-concave on the positive orthant if and only
if, for every $\varepsilon>0$, all sufficiently large integers $R$
make
\begin{equation}
 F_{\varepsilon,R}(t,z)
 =t^R f(z/t+\varepsilon\mathbf1)
 \label{lc:high-lift}
\end{equation}
a Lorentzian polynomial. These conditions are also equivalent to
complete log-concavity of $f$: every iterated derivative
$D_{v_1}\cdots D_{v_k}f$, with $v_j\in\R_+^n$, is zero or
log-concave on the positive orthant, including $k=0$.
Every nonzero homogeneous component of $f$ is Lorentzian.
\end{theorem}
\begin{proof}
Every nonzero coordinate derivative $g_T=\partial_Tf$ is
log-concave: for one derivative use
\[
 \partial_i f(z)
 =\lim_{s\to\infty}s^{-1}f(z_1,\ldots,z_{i-1},s,
                             z_{i+1},\ldots,z_n)
\]
and then iterate. These derivatives remain multiaffine.
At the fixed positive point $\varepsilon\mathbf1$, apply
Lemma~\ref{lc:flat} to each of the finitely many nonzero $g_T$.
Write their values and derivatives there as $a_T,b_T,C_T$.
Choose $\delta_T>0$ with
\[
 b_Tb_T^*-a_TC_T\succeq\delta_Tb_Tb_T^*.
\]
Take $R\ge\deg f+2$ sufficiently large that
$(R-|T|)^{-1}\le\delta_T$ for every such $T$.

All nonzero derivatives of \eqref{lc:high-lift} have the form
$\partial_t^s\partial_z^TF_{\varepsilon,R}$ with no repeated
$z$ derivative. Put $r=R-|T|$.
For a quadratic derivative, $s=r-2$, and its Hessian, divided by
the positive factor $(r-2)!$ and with $t$ first, is
\[
 \begin{pmatrix}
 r(r-1)a_T&(r-1)b_T^*\\
 (r-1)b_T&C_T
 \end{pmatrix}.
\]
The first entry is positive. Its Schur complement is
\[
 C_T-\frac{r-1}{ra_T}b_Tb_T^*
 \preceq
 \frac{r^{-1}-\delta_T}{a_T}b_Tb_T^*\preceq0.
\]
Thus every quadratic derivative has exactly one positive
eigenvalue and is log-concave.

Every nonzero derivative of remaining degree $k\ge2$ contains
a positive pure term $t^k$. For each other active variable $z_i$,
it also contains a positive term $t^{k-1}z_i$, because
$\partial_i g_T(\varepsilon\mathbf1)>0$ whenever that derivative
is nonzero. Hence its variable-interaction graph is connected:
the dummy variable is joined to every other active variable.
The homogeneous local-to-global criterion of
Anari--Liu--Oveis Gharan--Vinzant, Theorem~3.2 of
\emph{Log-Concave Polynomials III} \cite{ALOVLogConcaveIII}, now makes
$F_{\varepsilon,R}$ completely log-concave.
Br\"and\'en--Huh, Theorem~2.30 of \cite{BrandenHuh}, identifies this with
Lorentzianity. These are established polynomial criteria.

Conversely, setting $t=1$ in the asserted Lorentzian lifts makes
$f(z+\varepsilon\mathbf1)$ log-concave.
Letting $\varepsilon\downarrow0$ proves log-concavity of $f$.
More generally, fix finitely many nonnegative directions
$v_1,\ldots,v_k$ in the $z$ variables. Complete log-concavity
of the lift and specialization at $t=1$ show that
\[
 \left.D_{v_1}^{z}\cdots D_{v_k}^{z}
          F_{\varepsilon,R}(t,z)\right|_{t=1}
 =D_{v_1}\cdots D_{v_k}f(z+\varepsilon\mathbf1)
\]
is zero or log-concave. Passing to the coefficientwise limit
as $\varepsilon\downarrow0$ proves complete log-concavity
of $f$; its zero-derivative case gives the converse.
Finally, the degree-$k$ component of
$f(z+\varepsilon\mathbf1)$ is
\[
 \frac1{(R-k)!}
 \left.\partial_t^{R-k}F_{\varepsilon,R}(t,z)\right|_{t=0}.
\]
It is Lorentzian when nonzero. Passing to the coefficientwise
limit in the fixed degree $k$ proves the last assertion.
\end{proof}

The degree in Theorem~\ref{lc:homogenization} can diverge as the
translation vanishes. For example
$f(x,y)=1+x+y+2xy$ and
$f^\vee(x,y)=2+x+y+xy$ are both log-concave on the positive
orthant, but neither has an ordinary Lorentzian homogeneous
lift of finite degree. Indeed, for
$f=a+bx+cy+dxy$ the quadratic derivative of a degree-$R$ lift
requires
$ad\le2bc(1-1/R)$.
Here $ad=2bc$. Translation supplies the strict interior margin
used in the proof; the limiting entropy inequality requires no
finite lift for the original polynomial.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 box/.style={rounded corners=3pt,draw=#1,fill=#1!5,
             text width=5.8cm,minimum height=2.8cm,align=center},
 >={Stealth[length=2mm]}]
 \node[box=Coral] (zero) at (0,0)
 {$\displaystyle f=1+x+y+2xy$\\[5pt]
  $\displaystyle\frac{ad}{2bc}=1>1-\frac1R$\\[4pt]
  Every finite ordinary lift fails.};
 \node[box=Teal] (positive) at (7,0)
 {$\displaystyle f_{1/10}=\frac{61}{50}+\frac65(x+y)+2xy$\\[5pt]
  $\displaystyle\frac{ad}{2bc}=\frac{61}{72}<\frac67$\\[4pt]
  A degree-$7$ Lorentzian lift exists.};
 \draw[->,thick,draw=Blue] (zero.east) --
   node[above,font=\scriptsize] {$\varepsilon>0$} (positive.west);
 \node[draw=Blue,fill=Blue!4,rounded corners=3pt,
       text width=12.9cm,align=center,minimum height=1.4cm]
       (limit) at (3.5,-3.0)
 {$\displaystyle f_\varepsilon(z)=f(z+\varepsilon\mathbf1),
       \qquad R=R(\varepsilon)$\\[5pt]
  $\displaystyle t^R f_\varepsilon(z/t)\text{ Lorentzian}
       \quad\Longrightarrow\quad
   \sum_i p_i^\varepsilon D(F_i^\varepsilon\Vert M_\varepsilon)
       \le H_{\mu_\varepsilon}(F)$};
 \draw[->,thick,draw=Teal] (positive.south) --
       ([xshift=3.5cm]limit.north);
 \node[align=center,text=Ink] at (3.5,-4.3)
 {$\varepsilon\downarrow0$ preserves the entropy inequality,
  even when $R(\varepsilon)\longrightarrow\infty$.};
 \draw[->,thick,draw=Blue] (limit.south) -- (3.5,-4.0);
\end{tikzpicture}
\caption{Translation creates the strict Schur-complement margin needed
for a finite Lorentzian lift. In the two-variable example, the lift
criterion is $ad\le2bc(1-1/R)$. The original boundary polynomial has
no finite lift, while its translated laws inherit complete occupied
entropy and converge to the original law. The complementary inequality
is obtained from its own approximation.}
\label{fig:translated-lift}
\end{figure}

\Needspace{10\baselineskip}
\begin{theorem}[Complete entropy for log-concave Boolean polynomials]
\label{lc:complete}
Let $\mu$ be a finite Boolean law, with generating polynomial
$f$, and put $p_i=\mu X_i$. The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f$ is log-concave on the positive orthant.
\item Under every positive external field, every positive scalar
function $F$ satisfies \eqref{lc:occupied}.
\item Under every positive external field, every positive matrix
function $F$, in every finite dimension, satisfies
\begin{equation}
 \sum_i p_iD(\E[F\mid X_i=1]\Vert\mu F)\le H_\mu(F).
 \label{lc:occupied}
\end{equation}
\end{enumerate}
If also $f^\vee(z)=z^{[n]}f(z^{-1})$ is log-concave, then
\begin{equation}
 \frac12\sum_iH_{\mu_i}(\E[F\mid X_i])\le H_\mu(F).
 \label{lc:half}
\end{equation}
The coefficient $1/2$ is sharp over this class.
The inequalities hold under all positive fields, supported
coordinate pinnings and exposed-face limits. Every nonzero
fixed-cardinality conditioning has homogeneous Lorentzian
polynomial; in the complementary case its complement is
Lorentzian as well. The complete classical--quantum version
of \eqref{lc:half} permits arbitrary supported states and
arbitrary classical marginals.
\end{theorem}
\begin{proof}
Normalize the coefficients of $f(z+\varepsilon\mathbf1)$ to
obtain a Boolean law $\mu_\varepsilon$. By
Theorem~\ref{lc:homogenization}, it has a Lorentzian lift
$t^Rf(z/t+\varepsilon\mathbf1)$ for some finite $R$.
Apply one-particle complete Lorentzian deletion to the
occupation $(R-|X|,X)$. After multiplying by $R$, discard
the nonnegative relative-entropy term of the dummy label.
The argument in the proof of
Theorem~\ref{thm:paired-homogeneous-information} gives
\[
 \sum_i(\mu_\varepsilon X_i)
 D(\E_{\mu_\varepsilon}[F\mid X_i=1]
      \Vert\mu_\varepsilon F)
 \le H_{\mu_\varepsilon}(F).
\]
Extend a fixed positive test from the original support to the
whole cube by arbitrary positive values. Finite-state
continuity as $\varepsilon\downarrow0$ proves
\eqref{lc:occupied}; terms with zero limiting probability vanish.
Positive regularization handles semidefinite matrix values.
Positive variable rescalings preserve log-concavity, proving
\textup{(i)}$\Rightarrow$\textup{(iii)}; restriction to scalar
tests gives \textup{(iii)}$\Rightarrow$\textup{(ii)}.

For the converse, fix any positive field, let
$\Gamma=\operatorname{Cov}_\mu(X)$ and $D_p=\operatorname{diag}p$,
and omit identically zero coordinates. In \eqref{lc:occupied}
use the scalar test
$F=1+\eta v^*(X-p)$, positive for sufficiently small $|\eta|$.
Taking the second variation at $\eta=0$ gives
\[
 v^*\Gamma D_p^{-1}\Gamma v\le v^*\Gamma v.
\]
Thus $A=D_p^{-1/2}\Gamma D_p^{-1/2}$ satisfies $A^2\preceq A$.
Its nonnegative eigenvalues lie in $[0,1]$, so
$\Gamma\preceq D_p$. If the field is $h$ and $z_i=e^{h_i}$,
the exact log-partition identity is
\[
 \operatorname{diag}(z)\nabla_z^2\log f(z)
       \operatorname{diag}(z)=\Gamma-D_p\preceq0.
\]
Since the field was arbitrary, this proves log-concavity of $f$
and establishes the equivalence.

Apply the same approximation argument separately to $f^\vee$.
It gives the absent-coordinate bound
\[
 \sum_i(1-p_i)D(\E[F\mid X_i=0]\Vert\mu F)
 \le H_\mu(F).
\]
Adding the two inequalities and dividing by two proves
\eqref{lc:half}. The original law is the limit in both
inequalities, although the two approximating families may differ.
The two opposite active bits attain the coefficient $1/2$.

Fields are positive rescalings of variables. Pinning is an
external-field limit followed by removal of the pinned variables;
the two polynomials exchange the roles of zero and infinite field.
Thus both log-concavity hypotheses survive supported pinnings.
Exposed-face limits follow from coefficientwise closedness of
log-concavity. The homogeneous-component assertion follows from
Theorem~\ref{lc:homogenization}, and the complementary degree
$n-k$ component gives the assertion after cardinality
conditioning. The classical--quantum interpretation uses
$F(x)=\rho_x/\mu(x)$ exactly as in
Theorem~\ref{thm:paired-homogeneous-information}.
\end{proof}

\begin{theorem}[Noncommutative tangent bound]
\label{lc:tangent}
Let $\mu$ be a Boolean law whose generating polynomial is
log-concave on the positive orthant, and let $p_i=\mu X_i$.
For positive definite $d\times d$ matrices $A_i$ and every
Hermitian $H$,
\begin{equation}
 \E_\mu\tr\exp\left(H+\sum_iX_i\log A_i\right)
 \le
 \tr\exp\left(H+\sum_i p_i(A_i-I)\right).
 \label{lc:tangent-bound}
\end{equation}
Conversely, the scalar case of \eqref{lc:tangent-bound} under
every positive external field implies log-concavity of the
generating polynomial. Thus \eqref{lc:tangent-bound}, required
under all fields and in all finite matrix dimensions, is a
fourth equivalent condition in Theorem~\ref{lc:complete}.

For Hermitian matrices $B_i$, every real $\theta$, and every
Hermitian $H$, the centered form is
\begin{equation}
 \E\tr\exp\left(H+\theta\sum_i(X_i-p_i)B_i\right)
 \le
 \tr\exp\left(H+\sum_i p_i
             (e^{\theta B_i}-I-\theta B_i)\right).
 \label{lc:matrix-mgf}
\end{equation}
If the complementary polynomial is also log-concave, the right
side may also be replaced by
\[
 \tr\exp\left(H+\sum_i(1-p_i)
             (e^{-\theta B_i}-I+\theta B_i)\right).
\]
\end{theorem}
\begin{proof}
For a positive matrix function $F$ with
$\E\tr F=1$, write $M=\E F$ and
$F_i=\E[F\mid X_i=1]$. The occupied inequality gives
\[
 \E\tr F\log F
 \ge\tr M\log M+\sum_i p_iD(F_i\Vert M).
\]
For a Hermitian matrix function $K$, the finite direct-sum
Gibbs variational formula is
\[
 \log\E\tr e^{K(X)}
 =\sup_{F\succeq0,\,\E\tr F=1}
       \{\E\tr FK-\E\tr F\log F\}.
\]
Apply it to $K(X)=H+\sum_iX_i\log A_i$. Its objective is at most
\[
 \tr MH-\tr M\log M
 +\sum_i p_i\{\tr F_i\log A_i-D(F_i\Vert M)\}.
\]
For any positive $M$ and $A$, unconstrained optimization over
$Q\succeq0$ and the Golden--Thompson inequality give
\begin{align*}
 \sup_{Q\succeq0}\{\tr Q\log A-D(Q\Vert M)\}
 &=\tr e^{\log M+\log A}-\tr M\\
 &\le\tr M(A-I).
\end{align*}
Dropping the compatibility conditions among the $F_i$ can only
increase the preceding objective. The result is bounded by
\[
 \sup_{M\succeq0,\,\tr M=1}
 \left\{\tr M\left(H+\sum_i p_i(A_i-I)\right)
                         -\tr M\log M\right\}
 =\log\tr\exp\left(H+\sum_i p_i(A_i-I)\right).
\]
This proves \eqref{lc:tangent-bound}. Positive regularization
and restriction to the support of $M$ handle singular values.

For the converse, take scalar $A_i=a_i>0$ and $H=0$. Under the
field with positive parameter $z$, the scalar inequality reads
\[
 \log f(z\odot a)-\log f(z)
 \le\sum_i\frac{z_i\partial_i f(z)}{f(z)}(a_i-1).
\]
Since $z\odot a$ can be any positive point, this is the
supporting-hyperplane inequality for $\log f$ at every point
$z$. It is equivalent to concavity of $\log f$.
Finally substitute $A_i=e^{\theta B_i}$ and replace $H$ by
$H-\theta\sum_i p_iB_i$. Applying the same argument to
$1-X_i$ with matrices $-B_i$ proves the complementary bound.
\end{proof}

\begin{corollary}[Matrix Bennett and Bernstein bounds]
\label{lc:bennett}
Under Theorem~\ref{lc:tangent}, let $B_i$ be Hermitian
$d\times d$ matrices with $\|B_i\|_{\op}\le R$, and put
\[
 Y=\sum_i(X_i-p_i)B_i,\qquad
 v_+=\left\|\sum_i p_iB_i^2\right\|_{\op}.
\]
If only $f$ is assumed log-concave, put $v=v_+$.
If both $f$ and $f^\vee$ are log-concave, one may take
\[
 v=\min\!\left\{v_+,
                \left\|\sum_i(1-p_i)B_i^2\right\|_{\op}\right\}.
\]
For $R,v>0$ and $t\ge0$,
\begin{equation}
 \PP(\|Y\|_{\op}\ge t)
 \le 2d\exp\left[-\frac v{R^2}
              h\left(\frac{Rt}{v}\right)\right]
 \le 2d\exp\left[-\frac{t^2}{2(v+Rt/3)}\right],
 \quad h(u)=(1+u)\log(1+u)-u.
 \label{lc:bennett-tail}
\end{equation}
For either one-sided largest-eigenvalue bound, the prefactor is
$d$. If $v=0$ or $R=0$, then $Y=0$ almost surely.
\end{corollary}
\begin{proof}
For $\theta>0$, scalar functional calculus on $[-R,R]$ gives
\[
 e^{\theta B_i}-I-\theta B_i
 \preceq \frac{e^{\theta R}-1-\theta R}{R^2}B_i^2.
\]
Use \eqref{lc:matrix-mgf} with $H=0$ and monotonicity of the
trace exponential to obtain
\[
 \E\tr e^{\theta Y}
 \le d\exp\left[
       \frac v{R^2}(e^{\theta R}-1-\theta R)\right].
\]
The same inequality holds for $-Y$. In the complementary case
each side permits both variance proxies, so their minimum is
valid. Exponential Markov and the choice
$\theta=R^{-1}\log(1+Rt/v)$ prove the first bound.
The inequality $h(u)\ge u^2/[2(1+u/3)]$ for $u\ge0$ proves
the second. The zero-variance case follows from positivity of
the summands in the defining variance proxy.
\end{proof}

\begin{corollary}[Common polynomial comparison and complete dynamics]
\label{lc:consequences}
If $f$ and $f^\vee$ are log-concave, all conclusions of
Corollary~\ref{cor:paired-lift-polynomial-channel},
Theorem~\ref{thm:complete-random-revelation},
Corollary~\ref{cor:paired-lift-interactions}, and
Theorem~\ref{hb:sharp} hold under this weaker hypothesis.
In particular the common Gaussian polynomial coefficients are
$(\pi/\sqrt2)^k$ and the complete observation coefficient is
$1-e^{-1/2}$; the fixed-size and Bernoulli-mask resampling
constants remain \eqref{hb:uniform} and \eqref{hb:bernoulli}.
\end{corollary}
\begin{proof}
The binary BKM argument uses only the complete half-marginal
inequality, so every field has complete mean metric $I/2$
with factor one and covariance at most $I/2$.
The existing Gaussian posterior comparison gives the polynomial
identity and observation bound. The revelation proof uses only
the complete half inequality in all pinnings, which
Theorem~\ref{lc:complete} supplies. Its heat-bath consequences
follow in turn. Quadratic-likelihood cancellation keeps each
posterior within the original field family, so its original
proof and constants also apply. Cardinality conditioning is
covered by the final assertion of Theorem~\ref{lc:complete}.
\end{proof}

\section{Sharp complete entropy decay under conditional resampling}
\label{hb:section}

The scalar conditional-resampling theorem GL30 in the parallel
Gaussian--Lorentzian investigation \cite{ErcanGaussianLorentzian}
uses complementary log-concavity.
Here Theorem~\ref{lc:complete} and the complete revelation theorem
supply its matrix and quantum form under the same hypothesis.
The passage from revelation to block
factorization and modified logarithmic Sobolev inequalities is the
existing complete heat-bath argument of
\cite[conditional-resampling corollary]{ErcanPosteriorEntropy}.
We give the specialization, its nonuniform version, and all sharpness
arguments directly.

For a law $\mu$ on a finite Boolean support and a set $B\subseteq[n]$,
write
\[
 E_BF=\E_\mu[F\mid X_{B^c}].
\]
This is the heat-bath update that retains the coordinates outside $B$
and redraws those in $B$ from their exact conditional law.
For a distribution $\alpha$ on update sets, put
$K_\alpha=\sum_B\alpha_BE_B$. It is selfadjoint and positive
semidefinite on $L^2(\mu)$, since every $E_B$ is an orthogonal
projection. It preserves $\mu$ and acts entrywise on matrix functions.
For logarithmic entropy set
\[
 \mathcal I_\alpha(F)
 =\frac12\sum_{x,y}\mu(x)K_\alpha(x,y)
 \tr[(F(x)-F(y))(\log F(x)-\log F(y))].
\]
Positive regularization gives its extended value for semidefinite
matrix functions.

\begin{theorem}[Complete block resampling with sharp constants]
\label{hb:sharp}
Suppose $\mu$ has a log-concave generating polynomial and a
log-concave complementary polynomial, and $n\ge2$.
The following two choices of update mask have the indicated constants:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $B$ is a uniformly random $b$-subset, $2\le b\le n$, and
\[
 \kappa=\frac{\binom b2}{\binom n2}.
 \tag{HB1}\label{hb:uniform}
\]
\item The coordinates enter $B$ independently, with probabilities
$a_i\in[0,1]$, and
\[
 \kappa=\min_{i\ne j}a_ia_j.
 \tag{HB2}\label{hb:bernoulli}
\]
\end{enumerate}
For every positive matrix function $F$ of arbitrary finite dimension,
\begin{align}
 \kappa H_\mu(F)
 &\le \sum_B\alpha_B\,\E_\mu
 H_{\mu(\cdot\mid X_{B^c})}(F),
 \label{hb:factorization}\\
 H_\mu(K_\alpha F)&\le(1-\kappa)H_\mu(F),
 \label{hb:discrete}\\
 \kappa H_\mu(F)&\le\mathcal I_\alpha(F),
 \qquad
 H_\mu(e^{t(K_\alpha-I)}F)\le e^{-\kappa t}H_\mu(F).
 \label{hb:mlsi}
\end{align}
The factorization and discrete decay hold for the same Stieltjes trace
entropy class as Theorem~\ref{thm:complete-random-revelation}. Replacing
$\log$ in $\mathcal I_\alpha$ by $\Phi'$ gives the corresponding
dissipation and continuous decay for those entropies.

The spectral gap is at least $\kappa$. The stronger quadratic-entropy
estimate is
\begin{equation}
 \operatorname{Var}_\mu(K_\alpha F)
 \le(1-\kappa)^2\operatorname{Var}_\mu(F),
 \qquad
 \operatorname{Var}_\mu(F)=
 \E\tr F^2-\tr(\E F)^2.
 \label{hb:quadratic}
\end{equation}
The logarithmic constants in \eqref{hb:factorization},
\eqref{hb:discrete}, and \eqref{hb:mlsi}, and the gap and
quadratic constants, are optimal uniformly over this class.
For $n=1$, Bernoulli updating has the same conclusions with
$\kappa=a_1$.
\end{theorem}
\begin{proof}
Theorem~\ref{lc:complete} supplies complete half-marginal
entropy in every supported pinning, which is the hypothesis
used by the revelation proof. The retained record is $(B,X_{B^c})$.
For a uniform $b$-subset, Theorem~\ref{thm:complete-random-revelation}
bounds its entropy by $(1-\kappa)H_\mu(F)$ with
\eqref{hb:uniform}. For independent updates, the retention
probabilities are $1-a_i$; its coefficient is
\[
 \max_{i\ne j}\{(1-a_i)+(1-a_j)-(1-a_i)(1-a_j)\}
 =1-\min_{i\ne j}a_ia_j.
\]
The entropy chain rule therefore proves \eqref{hb:factorization}.
Convexity of $\tr\Phi$ gives
\[
 H_\mu^\Phi(K_\alpha F)
 \le \sum_B\alpha_BH_\mu^\Phi(E_BF),
\]
which proves \eqref{hb:discrete}. This step discards the mask;
it can improve the contraction for a fixed law.

For a positive matrix function on any conditional block, Klein's
inequality gives
\[
 H^\Phi(F)\le
 \E\tr[(F-\E F)\Phi'(F)].
\]
Average over blocks and use reversibility to identify the right
side with the dissipation. This proves the first inequality in
\eqref{hb:mlsi}. Differentiation of the entropy along
$e^{t(K_\alpha-I)}$ gives its negative dissipation, and Gronwall
proves the asserted decay. The retained trace entropy classes
follow by the same argument and positive integration.

For the gap, apply \eqref{hb:factorization} to
$F=1+\varepsilon f$ and take the second variation at
$\varepsilon=0$. This yields
\[
 \kappa\operatorname{Var}_\mu(f)
 \le \sum_B\alpha_B\E\operatorname{Var}_\mu(f\mid X_{B^c})
 =\langle f,(I-K_\alpha)f\rangle_\mu.
\]
The spectrum of $K_\alpha$ lies in $[0,1]$, so its restriction to
mean-zero functions has norm at most $1-\kappa$.
Apply this entrywise to obtain \eqref{hb:quadratic}.

For sharpness, use a two-state law on an active pair,
$X=(1,0)$ with probability $p$ and $X=(0,1)$ with probability
$1-p$, with all other coordinates deterministic. In the
independent-mask case choose a pair minimizing $a_ia_j$.
The pair is refreshed exactly when both coordinates are updated.
Its probability is $\kappa$ in either case, and
\[
 K_\alpha=(1-\kappa)I+\kappa\Pi,
 \qquad \Pi f=\mu f.
\]
Thus the conditional residual is exactly $\kappa H_\mu(F)$,
and the spectral gap and quadratic rate are attained exactly.
Starting at the rare state gives initial divergence $\log(1/p)$
and updated law
$(1-\kappa)\delta_{\rm rare}+\kappa\mu$.
Its divergence ratio tends to $1-\kappa$ as $p\downarrow0$,
proving logarithmic discrete sharpness.

For the complete modified logarithmic Sobolev constant, use the
scalar test with values $F_{\rm rare}=p^{-1/2}$ and
$F_{\rm common}=1$. Its mean tends to one, and
\[
 H_\mu(F)\sim\tfrac12\sqrt p\log(1/p),\qquad
 \operatorname{Cov}_\mu(F,\log F)
 \sim\tfrac12\sqrt p\log(1/p).
\]
Since $\mathcal I_\alpha(F)=
\kappa\operatorname{Cov}_\mu(F,\log F)$, their ratio tends to
$\kappa$. Scalar tests suffice for sharpness in the complete
class. The one-coordinate case is the same reset calculation.
\end{proof}

\begin{corollary}[Quantum side information and actual sampling]
\label{hb:quantum}
Let $K_\alpha$ be either kernel in Theorem~\ref{hb:sharp}.
For every classical--quantum state $\rho_{XQ}$ supported on the
source support, with any classical marginal,
\begin{equation}
 D((K_\alpha\otimes{\rm id}_Q)\rho_{XQ}
       \Vert\mu\otimes\rho_Q)
 \le(1-\kappa)
       D(\rho_{XQ}\Vert\mu\otimes\rho_Q).
 \label{hb:cq}
\end{equation}
After $t$ discrete updates the coefficient is
$(1-\kappa)^t$; continuous time has coefficient $e^{-\kappa t}$.
If the initial classical marginal is $\mu$, these statements
contract $I(X:Q)$ with the same rates.
For classical initial law $\nu$,
\[
 \|\nu K_\alpha^t-\mu\|_{\rm TV}
 \le\sqrt{\tfrac12D(\nu\Vert\mu)}\,(1-\kappa)^{t/2}.
\]
All assertions hold for the weighted forest, random-cluster,
valuated-base and nonsymmetric determinant laws of Section~17,
including their positive fields, supported pinnings and nonzero
cardinality conditionings. A two-coordinate update requires
only the relative weights of at most four feasible states.
\end{corollary}
\begin{proof}
Write $\rho_{XQ}=\sum_x|x\rangle\langle x|\otimes\rho_x$ and
$F(x)=\rho_x/\mu(x)$ on the positive support. Then $\E_\mu F=\rho_Q$
and
$H_\mu(F)=D(\rho_{XQ}\Vert\mu\otimes\rho_Q)$.
Detailed balance identifies the updated matrix density with
$K_\alpha F$, so Theorem~\ref{hb:sharp} proves \eqref{hb:cq}.
Iteration and the continuous semigroup prove the rates.
If the classical marginal is $\mu$, the relative entropy is
mutual information. Pinsker's inequality proves the classical
total-variation estimate. Conditioning a selected pair leaves at
most four Boolean states; infeasible states have zero weight.
Their normalization uses no global partition function.
\end{proof}

\begin{corollary}[Nonuniform component updates]
\label{hb:components}
Suppose $\mu=\bigotimes_{\ell=1}^q\mu_\ell$ on a known partition
into coordinate blocks $C_\ell$, with the generating polynomial
and complementary polynomial of every nontrivial factor
log-concave. Independently update coordinate $i$ with
probability $a_i$. A valid complete residual coefficient is
\begin{equation}
 \kappa_{\mathcal C}
 =\min\!\left(
 \{a_i:|C_\ell|=1,\ i\in C_\ell\}
 \cup
 \{a_i a_j:i\ne j,\ i,j\in C_\ell,\ |C_\ell|\ge2\}
 \right),
 \label{hb:component-rate}
\end{equation}
with deterministic factors omitted. The conclusions of
Theorem~\ref{hb:sharp} hold with this coefficient.
For a product of homogeneous complementary-Lorentzian matroid
components, the coefficient is optimal uniformly over positive
external fields of the fixed polynomial.

More generally, let $K_\ell$ update only factor $\ell$ and have
complete residual coefficient $\kappa_\ell$.
The generator $\mathcal L=\sum_\ell c_\ell(K_\ell-I)$,
$c_\ell\ge0$, has complete modified logarithmic Sobolev constant
at least $\min_\ell c_\ell\kappa_\ell$, and the same spectral-gap
lower bound. If $\sum_\ell c_\ell=1$, its discrete mixture has
entropy contraction at most $1-\min_\ell c_\ell\kappa_\ell$.
\end{corollary}
\begin{proof}
Within a factor of size at least two, the half-marginal inequality
and single-coordinate data processing give every nonnegative
weight vector satisfying $w_i+w_j\le1$.
A singleton factor permits $w_i\le1$.
Complete product entropy factorization combines these regions
across factors, also after arbitrary coordinate pinnings.
In the independent revelation argument of
Theorem~\ref{thm:complete-random-revelation}, put
$b_i=-\log a_i$. Its exponent is the largest $b_i$ on an
informative singleton or $b_i+b_j$ in one nontrivial factor.
The resulting residual is precisely
\eqref{hb:component-rate}; zero probabilities follow by limits.
For a homogeneous matroid component, every pair of coordinates
in that component lies on an exchange edge of the base polytope.
Expose a minimizing edge and then bias its two states. The
sharpness tests in Theorem~\ref{hb:sharp} apply in the field limit.

For the generator statement, apply each factor's complete
conditional entropy inequality with all other coordinates
fixed, then use complete entropy tensorization for the product.
This gives
$\mathcal I_{\mathcal L}(F)\ge
(\min_\ell c_\ell\kappa_\ell)H_\mu(F)$.
The remaining conclusions follow as before. These rates are
sharp uniformly over the factor classes by concentrating the
test and the rare active pair on a minimizing factor.
\end{proof}

Uniform random block sizes can also be mixed: if size $b$ is
chosen with probability $q_b$, the residual is
$\sum_bq_b\binom b2/\binom n2$, with sizes zero and one
contributing zero. The active-pair example proves sharpness.
For arbitrary mask distributions, the preceding proofs do not
justify replacing this coefficient by the minimum pair coverage
probability without an additional argument.

\subsection{Complete source inequalities do not force entropy-descent progress}
\label{hb:descent-obstruction-section}

The parallel Gaussian--Lorentzian investigation proves an obstruction
for the actual entropy projection used in the Gaussian-signing
programme. Its Theorems GL31--GL32 \cite{ErcanGaussianLorentzian}
concern the moment measure of a
polyhedral potential and the maximum-entropy log-concave law below
that moment measure in convex order. Combining those geometric
results with the present complete inequalities gives the following
statement about the same specified vertex sources.
For a convex potential $\phi$ on its intrinsic Euclidean space,
write $Z(\phi)=\int e^{-\phi}$; $\iota_K$ is zero on $K$ and
$+\infty$ outside, and $K^\circ$ is the polar body in that space.

\begin{corollary}[Complete information at nonsharp stationary products]
\label{hb:descent-obstruction}
For every $\varepsilon>0$ and $M>1$, there is a centrally symmetric
vertex-transitive polytope $K$ in a Euclidean space $E$, with uniform
vertex law $\nu$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\nu$ is an affine image of the basis law of a direct sum of
uniform matroids and
$\nu\preceq_{\rm cx}N(0,cI_E)$ with its optimal coefficient
$c\le\pi/2+\varepsilon$.
\item Its original Boolean coordinate labels satisfy the complete
half-marginal inequality, the common all-polynomial Gaussian
comparison, and the sharp guaranteed block heat-bath bounds of
Theorem~\ref{hb:sharp}.
\item The support function $h_K$ is a fixed point of the actual
entropy-projection descent. An open neighbourhood of equal even
vertex heights is sent to this fixed point in one update.
\item With $D=\dim E$,
\[
 \frac{Z(h_K)Z(\iota_K)}{4^D}
 =\frac{D!|K||K^\circ|}{4^D}>M.
\]
\end{enumerate}
The neighbourhood in \textup{(iii)} concerns potentials with the
specified slopes; its varying moment measures are not asserted to
retain the Lorentzian or Gaussian properties of the stationary
uniform source. The optimal linear Gaussian coupling in
\textup{(i)} and the common polynomial coupling in \textup{(ii)}
are separate couplings of that same source law.
\end{corollary}
\begin{proof}
For $r\ge3$, let
\[
 E_{2r}=\{x\in\R^{2r}:\textstyle\sum_i x_i=0\},
 \qquad K_r=[-1,1]^{2r}\cap E_{2r}.
\]
Its vertices are precisely the balanced sign vectors.
Their uniform law $\nu_r$ is the image $2X-\mathbf1$ of the
uniform basis law of $U_{r,2r}$, whose polynomial and complement
are both $e_r$. The retained optimal quota comparison gives
\[
 c_r=\left(
 \frac{r}{\E\sum_{j=r+1}^{2r}G_{(j)}}
 \right)^2,\qquad
 \frac\pi2\le c_r\le
 \frac\pi2\left(1+\frac1{2r}\right)^2.
\]
Here $G_{(j)}$ are the order statistics of $2r$ independent
standard Gaussians. This comparison is in the intrinsic space
$E_{2r}$.

The exact volume calculation in GL32 gives
\[
 R_r:=\frac{Z(h_{K_r})Z(\iota_{K_r})}{4^{2r-1}}
 =
 \frac{r\binom{2r}{r}A(2r-1,r-1)}
      {2^{2r-1}(2r-1)!},
\]
where $A(n,j)$ is the Eulerian number.
Its proved bounds are
$R_r\ge33/32$ for $r\ge3$, with equality only at $r=3$,
and $R_r\to2\sqrt3/\pi>1$.
Choose $r$ with $c_r\le\pi/2+\varepsilon$, and then choose
$q$ with $R_r^q>M$. Put $K=K_r^q$ and
$\nu=\nu_r^{\otimes q}$. Independent optimal quota couplings
give coefficient $c_r$ for the product, and projection onto
one factor proves its optimality. Support functions add and
both exponential integrals factor, so the normalized product
is exactly $R_r^q$.

For completeness, the fixed-point mechanism in GL31 is as follows.
For any centrally symmetric vertex-transitive $D$-polytope with
$N$ vertices and uniform vertex law $\nu$, radial disintegration
and invariant barycentric coordinates give
\[
 \operatorname{Unif}(K)\preceq_{\rm cx}
 \frac{D}{D+1}\nu+\frac1{D+1}\delta_0.
\]
Therefore every symmetric vertex measure whose atom masses are
at least $D/[N(D+1)]$ dominates $\operatorname{Unif}(K)$ in
convex order. Every density below that vertex measure is
supported on $K$, so the maximum-entropy such density is uniform.
At $h_K$, symmetry makes every strict maximum cell have mass
$1/N$. These masses vary continuously with the even heights,
and the strict margin $1/[N(D+1)]$ persists in an open
neighbourhood. The entropy-projection update sends that whole
neighbourhood to the uniform density's conjugate potential,
which is $h_K$ up to a constant. This proves \textup{(iii)}.

The Boolean law of the product source is a product-field matroid
basis law, so the complete half inequality, common polynomial
channel and conditional-resampling results all apply.
For the sign coordinates themselves, the polynomial formula
has degree-$k$ coefficient $(\sqrt2\pi)^k$, obtained from
$(\pi/\sqrt2)^k$ by the affine change $S=2X-\mathbf1$.
The coordinate information inequality is unchanged by this
bijection of each coordinate's two labels.
\end{proof}

Consequently a positive decrease bound for this entropy descent
cannot depend only on excess normalized volume product, a Gaussian
coefficient arbitrarily close to $\pi/2$, and the existence of
these complete information and common polynomial inequalities.
All of those source properties hold at the displayed stationary
points. A successful geometric descent needs an additional
geometric hypothesis or a separate sharp bound at its stationary
configurations. This does not assert local minimality under arbitrary
deformations of a convex body.

\section{Thinning, field dynamics and asymmetric erasure}
\label{sec:thinning}

Identify a Boolean vector $X$ with its occupied set. For
$a\in[0,1]^n$, the thinning channel $T_a$ retains each occupied
coordinate $i$ independently with probability $a_i$. Only the
retained set $Y$ is observed. Thus $i\notin Y$ can mean either
$X_i=0$ or an unreported one. For a positive semidefinite matrix
function $F$ set
\[
 U_aF=\E_\mu[F(X)\mid Y],\qquad
 L_F(a)=H_{\mu T_a}(U_aF),\qquad P_a=U_a^*U_a .
\]
The adjoint uses the $L^2$ spaces of $\mu$ and $\mu T_a$.
The kernel $P_a$ observes $Y$ and resamples from the posterior
law of $X$. Under uniform retention $a=t\mathbf1$, this is the
field dynamics of Chen, Feng, Yin and Zhang \cite{CFYZ}, at their
parameter $1-t$. Indeed, conditional on $Y$, the source is pinned
to one on $Y$ and tilted by $1-t$ on the remaining coordinates.
See also \cite[Definition~32 and Section~3]{AJKPV} for
field dynamics and restricted scalar entropy contraction.
We use the spectral gap convention $1-\|P_a\|_{L^2_0(\mu)}$.

\begin{theorem}[Log-concavity from one retention probability]
\label{thin:main}
Let $\mu$ be a Boolean law, $f$ its generating polynomial,
and fix any $0<t<1$. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f$ is log-concave on the positive orthant.
\item Under every positive external field, $L_F$ is convex on
each line segment with coordinatewise ordered endpoints, for all
positive semidefinite matrix tests of all finite sizes.
\item Under every positive external field, $L_F(t\mathbf1)\le
t H_\mu(F)$ for all nonnegative scalar tests.
\item Under every positive external field, the spectral gap of
$P_{t\mathbf1}$ is at least $1-t$.
\end{enumerate}
In these statements the law, its posterior and the reference
entropies all use the specified field.

Under these conditions let $a_*$ be the largest $a_i$ over
nonconstant coordinates, with empty maximum zero. Then
\begin{equation}
 H_\mu(P_aF)\le L_F(a)\le a_* H_\mu(F),
 \qquad \operatorname{gap}(P_a)\ge1-a_*.
 \label{thin:bound}
\end{equation}
For each fixed nonconstant law these two entropy coefficients
and the gap bound are optimal uniformly over its positive fields.
Both entropy inequalities allow arbitrary supported
classical--quantum inputs with their own quantum marginal.
\end{theorem}

\begin{proof}
We first deduce the linear entropy bound from
\textup{(i)}. Apply Theorem~\ref{lc:homogenization} and take the
occupation $(R-|X|,X)$ of the translated law. Retain all particles
independently with probability $t$, including the dummy particles.
Their total retained count $k$ is independent of $X$ and has law
$\operatorname{Bin}(R,t)$. Conditional on $k$, complete Lorentzian
downsampling \cite[Theorem~2.1]{ErcanLorentzian} bounds the output
entropy by $k/R$ times the input entropy. Averaging gives $t$.
Discarding the dummy count decreases entropy by conditional Jensen.
Extend $F$ to the whole cube and pass to the limit in the translation
as in Theorem~\ref{lc:complete}. The observed alphabet after
discarding the dummy count is fixed.

\smallskip
\noindent\emph{Curvature of the entropy.}
We give a direct argument for \textup{(i)}$\Rightarrow$\textup{(ii)}.
It also proves the linear bound without homogenization. Assume first
$F\succ0$. For $v\ge0$, consider retention $hv$ near $h=0$. Put
\[
 M=\mu F,\qquad p_i=\mu X_i,\qquad
 p_{ij}=\mu(X_i X_j)\ \ (i\ne j),\qquad p_{ii}=0 .
\]
Write $A_i,A_{ij}$ for the mean of $F$ conditional on occupancy
of $i$, or of both $i,j$, respectively. Terms of probability zero
are omitted. Put $Z_i=A_i-M$ and $W=\sum_i v_i p_i Z_i$.
We use $D$ from Theorem~\ref{thm:paired-homogeneous-information}
and the BKM inner product of \eqref{eq:bkm-logarithmic-mean}.
The first two derivatives at zero are
\begin{align}
 \left.\frac{d}{dh}L_F(hv)\right|_{0}
 &=\sum_i v_i p_iD(A_i\Vert M),\label{thin:derivative}\\
 \left.\frac{d^2}{dh^2}L_F(hv)\right|_{0}
 &=\langle W,W\rangle_M+
   \sum_{i\ne j}v_i v_jp_{ij} B_{ij},\label{thin:curvature}\\
 B_{ij}
 &=\tr\big[A_{ij}(\log A_{ij}-\log A_i-\log A_j+\log M)
            -A_{ij}+A_i+A_j-M\big].\notag
\end{align}
Indeed, write $L_F$ as the sum of the probabilities of the outputs
times the divergences of their conditional means from $M$. The
empty output has conditional mean $M-hW+O(h^2)$, so its contribution
is $h^2\langle W,W\rangle_M/2+O(h^3)$. The singleton $i$ has
probability and conditional mean
\[
 h v_i\left(p_i-h\sum_{j\ne i} v_jp_{ij}\right)+O(h^3),
 \qquad
 A_i-\frac{h}{p_i}\sum_{j\ne i}v_jp_{ij}(A_{ij}-A_i)+O(h^2)
\]
when $v_ip_i>0$. An unordered pair $i,j$ contributes
$h^2 v_i v_jp_{ij}D(A_{ij}\Vert M)+O(h^3)$.
Combining these expansions using the first derivative
$\log A_i-\log M$ of the divergence gives
\eqref{thin:derivative}--\eqref{thin:curvature}.

By Klein's inequality with comparison matrix
$\exp(\log A_i-\log M+\log A_j)$ and Lieb's three-matrix
inequality \cite{Lieb},
\[
 B_{ij}\ge \tr(A_i+A_j-M)-\tr(A_i T_M(A_j))
          =-\langle Z_i,Z_j\rangle_M.
\]
Since $v_i v_j\ge0$, this proves
\begin{equation}
 \left.\frac{d^2}{dh^2}L_F(hv)\right|_{0}
 \ge \sum_{i,j} v_i v_j(p_ip_j-p_{ij})
                \langle Z_i,Z_j\rangle_M\ge0 .
 \label{thin:hessian}
\end{equation}
The last inequality pairs a Gram matrix with
$-\nabla^2\log f(\mathbf1)\succeq0$, using $f(\mathbf1)=1$.
This is the quadratic argument of \cite[Theorem~2.1]{ErcanLorentzian}
applied to the conditional observations of one and two labels.

At an interior vector $a$, first observe $Y$ at rates $a_i$.
On the unreported coordinates use the extra rates
$hv_i/(1-a_i)$. The union has rates $a_i+hv_i$. Given the union,
the stage at which each reported index appeared has a distribution
independent of $X$. Thus observing both stages gives the same
conditional mean as observing their union. The entropy chain
rule expresses $L_F(a+hv)-L_F(a)$ as the average entropy from
the second stage conditional on $Y$. Each posterior is a pinning
and a positive field tilt of $\mu$, so \eqref{thin:hessian}
applies to it. This gives nonnegative second derivative along
the full segment. Here $L_F$ is smooth in the open cube, since
the possible outputs have fixed support there. Finite-state
continuity extends convexity to boundary segments and to
$F\succeq0$ by regularization.

\smallskip
\noindent\emph{Converse at one probability.}
The chord between $0$ and $\mathbf1$ proves
\textup{(ii)}$\Rightarrow$\textup{(iii)}. Testing
$F=1+\varepsilon g$ in \textup{(iii)} and taking the second
variation gives
\[
 \operatorname{Var}(\E[g\mid Y])\le t\operatorname{Var}(g).
\]
Since $P_{t\mathbf1}=U_{t\mathbf1}^*U_{t\mathbf1}$, this is
\textup{(iv)}. For the converse take $g=v^*X$, $s=v^*Y$
with $v\in\R^n$ arbitrary, $V=\operatorname{Var}(g)$, and
$J=\sum_i p_i v_i^2$. Independent retention gives
\[
 \Cov(g,s)=tV,\qquad \operatorname{Var}(s)=t^2V+t(1-t)J.
\]
Apply Cauchy--Schwarz to $\E[g\mid Y]$ and $s$. By \textup{(iv)},
$t^2V^2\le t V(t^2V+t(1-t)J)$, whence $V\le J$.
Thus $\Cov(X)\preceq\diag(p)$ in every field, which is
\textup{(i)} by the log-partition identity in
Theorem~\ref{lc:complete}.

\smallskip
\noindent\emph{Individual retention probabilities and optimality.}
The constant coordinates add only independent randomness.
On the remaining coordinates, thin first at the common rate $a_*$
and then at the rates $a_i/a_*$ if $a_*>0$. Conditional Jensen
gives \eqref{thin:bound}, including the posterior resampling
inequality. The gap follows by the same second variation.
The zero-rate case is immediate. Substituting
$F(x)=\rho_x/\mu(x)$ gives the quantum statements, since conditioning
gives the output matrix density relative to its reference law.

Choose an active index $i$ with $a_i=a_*>0$. Lower its field
until $p=\mu(X_i=1)$ tends to zero. Start at
$\nu=\mu(\cdot\mid X_i=1)$, of divergence $\log(1/p)$.
The event $i\in Y$ has probability $a_*$ under this input,
and forces the resampled coordinate to be one. The corresponding
reference probabilities are $a_*p$ and $p$, respectively.
Binary data processing therefore bounds both output divergences
below by $a_*\log(1/p)-\log 2$. Finally the ratio of the
explained variance of $X_i$ to its variance is at least
$a_*(1-p)/(1-a_*p)$, by conditioning on $Y_i$ alone.
These limits prove sharpness.
\end{proof}

The next observation allows the reporting probability to depend on
the value of the bit. Given $X$, independently at each $i$, report
a one with probability $a_i$ if $X_i=1$, and a zero with probability
$b_i$ if $X_i=0$. All other outcomes are erasures. Denote the vector
of reports and erasures by $Z$. In this case both polynomials enter.

\begin{theorem}[Sharp complete contraction for asymmetric erasure]
\label{thin:asymmetric}
Suppose $n\ge2$ and $f,f^\vee$ are log-concave.
Let $P$ observe $Z$ and resample $X$ from its posterior. Then
\begin{equation}
 H_\mu(PF)\le H_{\mathcal L(Z)}(\E[F\mid Z])
     \le (1-\kappa)H_\mu(F),\qquad
 \kappa=\min_{i\ne j}(1-a_i)(1-b_j).
 \label{thin:asymmetric-bound}
\end{equation}
The coefficient $1-\kappa$ for observation and for posterior
resampling is sharp over this class for each choice of rates.
The inequalities hold for all positive semidefinite matrix tests and with
arbitrary quantum side information. The spectral gap of $P$
is at least $\kappa$, sharply. For $n=1$ take
$\kappa=1-\max(a_1,b_1)$.
\end{theorem}

\begin{proof}
Take $a_i,b_i<1$ and put $u_i=-\log(1-a_i)$,
$w_i=-\log(1-b_i)$. Give each bit an independent exponential
report time of rate $u_i$ for a one and $w_i$ for a zero, with
rate zero interpreted as infinite waiting time. Let $Z_s$ be
the record at time $s$. Conditional on the reported labels and
values, the times carry no further information on $X$.
A posterior is obtained by pinning the reported bits and applying
field multipliers $e^{-s(u_i-w_i)}$ to the others. It retains
both log-concavities.

Write $A(s)=H_{\mathcal L(Z_s)}(\E[F\mid Z_s])$. In a posterior
$\pi$ write $M=\pi F$ and set
\[
 d_i^+=\pi(X_i=1)D(\E_\pi[F\mid X_i=1]\Vert M),\qquad
 d_i^-=\pi(X_i=0)D(\E_\pi[F\mid X_i=0]\Vert M).
\]
Zero-probability terms vanish. The first-order expansion of
\eqref{thin:derivative} applied to the two kinds of report gives
\[
 A'(s)=\E\sum_i(u_i d_i^++w_i d_i^-).
\]
Indeed, over an interval of length $h$, a single new report
contributes the indicated first-order term. The event of silence
changes the conditional mean by $O(h)$ and contributes $O(h^2)$
for positive definite tests.
The two occupied-coordinate inequalities of
Theorem~\ref{lc:complete} bound each row sum of $(d_i^+,d_i^-)_i$
by $H_\pi(F)$, with signs indexing rows. Each column sum is the
entropy explained by one bit and has the same bound.
After division by $H_\pi(F)>0$ this is a substochastic rectangular
matrix. Maximizing its linear objective assigns the two rows
to distinct columns. Indeed, one may fill both row sums to one
using spare column capacity and add $n-2$ rows to obtain a doubly
stochastic matrix. The Birkhoff--von Neumann theorem then gives
the bound $\max_{i\ne j}(u_i+w_j)$. The zero-entropy case
contributes zero. Averaging and using the entropy chain rule gives
\[
 A'(s)\le\max_{i\ne j}(u_i+w_j)\,[H_\mu(F)-A(s)].
\]
Integrating from zero to one proves \eqref{thin:asymmetric-bound}.
For one bit, the column bound gives $\max(u_1,w_1)$.
Continuity removes the restrictions on test matrices and rates.
Conditional Jensen, the matrix-density substitution and the variance
argument in Theorem~\ref{thin:main} give the remaining bounds.

For sharpness take an ordered minimizing pair $i,j$ and use
$X=e_i$ with probability $p$ and $X=e_j$ otherwise.
Both generating polynomials are products of a linear form with
a monomial. Under input $e_i$ the probability of a report of
a one at $i$ or a zero at $j$ is $1-\kappa$. Either report
identifies the rare state. As $p\downarrow0$, the same binary
divergence and variance argument as in Theorem~\ref{thin:main}
proves both sharpness claims. For one bit take the more frequently
reported value to be rare.
\end{proof}

When $a_i=b_i$, the mask is independent of the bits and
\eqref{thin:asymmetric-bound} gives the independent-mask case of
Theorem~\ref{hb:sharp}. When all $b_i=0$, Theorem~\ref{thin:main}
gives the one-sided conclusion under the single assumption on $f$.

\subsection{Count vectors and repeated labels}

For a finite law on $\N_0^n$, let $X_i$ count particles of type
$i$. Given $X$, retain each particle of type $i$ independently with
probability $a_i$, observing its retained count $Y_i$. Define
$U_a,L_F,P_a$ as before. For every nonzero coordinate derivative
$\partial^\beta f$ include the law whose generating polynomial is
$\partial^\beta f(z)/\partial^\beta f(\mathbf1)$, including $\beta=0$.
This weights the original law by the number of ordered choices of
$\beta_i$ particles of each type and removes the chosen particles.
The resulting laws are the reduced Palm laws.

\begin{theorem}[Strong log-concavity and complete thinning]
\label{thin:counts}
A finite count law is strongly log-concave, meaning that every
nonzero $\partial^\beta f$ is log-concave on the positive orthant,
if and only if the spectral gap in Theorem~\ref{thin:main}\textup{(iv)}
holds for its reduced Palm laws under all positive fields, at one
fixed $0<t<1$. Equivalently, all these laws and fields satisfy
the convexity in \textup{(ii)} or the scalar inequality in
\textup{(iii)}. They then satisfy \eqref{thin:bound}, including
complete entropy contraction under posterior resampling. In
addition, with $p_i=\E X_i$, one has
\begin{equation}
 \sum_{i:p_i>0}p_i D\left(\frac{\E[X_iF]}{p_i}\middle\Vert
                                     \E F\right)\le H_\mu(F).
 \label{thin:count-marginal}
\end{equation}
Requiring \eqref{thin:count-marginal} for all these laws and
fields, even just for scalar tests, is another equivalent condition.
\end{theorem}

\begin{proof}
Keep $M=\mu F$ and put
\[
 p_{ij}=\E[X_i(X_j-\ind_{\{i=j\}})],\quad
 A_i=\E[X_iF]/p_i,\quad
 A_{ij}=\E[X_i(X_j-\ind_{\{i=j\}})F]/p_{ij},
\]
omitting zero denominators. The first two derivatives
\eqref{thin:derivative}--\eqref{thin:curvature} have the same
form with the pair sum now over all $i,j$. Indeed, the exact
weight of output $y$ given $x$ at rates $hv$ is
\[
 \prod_i\binom{x_i}{y_i}(hv_i)^{y_i}(1-hv_i)^{x_i-y_i}.
\]
For output $e_i$, the first correction uses $x_j-\ind_{\{i=j\}}$
remaining particles of type $j$. Output $2e_i$ contributes
$h^2v_i^2p_{ii}D(A_{ii}\Vert M)/2+O(h^3)$, which gives exactly
the extra diagonal term after two derivatives. The same
three-matrix bound proves \eqref{thin:hessian}, since the
matrix $(p_{ij})$ is now the factorial moment matrix
$\nabla^2 f(\mathbf1)$.

At interior rates, given $Y=y$, the remaining count $X-y$
has generating polynomial
\[
 \frac{(\partial^y f)((\mathbf1-a)\odot z)}
      {(\partial^y f)(\mathbf1-a)}.
\]
Thus the next stage again starts at a field tilt of a reduced
Palm law. Conditional on the combined counts, the stage splits
are binomial within each type, independently of $X$. The
two-stage argument gives convexity and then the entropy and gap
bounds. Conversely the variance calculation still has
$J=\sum_i p_iv_i^2$, since the conditional variance of $Y_i$
is $t(1-t)X_i$. It implies log-concavity of every indicated
derivative under the corresponding all-field hypothesis.
Finally \eqref{thin:count-marginal} is the initial slope bound
from convexity on the diagonal. Its scalar second variation gives
$\Cov(X)\preceq\diag(p)$ exactly as in Theorem~\ref{lc:complete},
which proves the last equivalence.
\end{proof}

The reference to reduced Palm laws is automatic for Boolean
log-concavity by coordinate pinning. For count laws it lets the
argument treat successive observations of particles of the same
type. In particular the noncommutative tangent bound
\eqref{lc:tangent-bound} and matrix concentration estimate
\eqref{lc:bennett-tail} with $v=v_+$ extend to strongly
log-concave count laws. Indeed, their proofs use only
\eqref{thin:count-marginal} with $\E[X_iF]=p_i A_i$.

\subsection{A complete weighted Wu inequality}

Chen and Wang \cite[Proposition~4.20 and Theorems~4.22, 4.26]{CWULC}
study scalar entropy under binomial thinning and prove a weighted
Wu inequality for ultra-log-concave laws. On downward closed supports
their ultra-log-concavity condition is strong log-concavity of the
generating function. The final slope of our convex entropy profile
gives the following complete form of their weighted inequality.

\begin{corollary}[Sharp complete weighted Wu inequality]
\label{thin:wu}
Let $\mu$ on $\N_0^n$ have downward closed support, finite first
moments and a strongly log-concave probability generating function.
For every positive semidefinite matrix function $F$ of finite
trace mean, in every finite dimension,
\begin{equation}
 H_\mu(F)\le
 \E_\mu\sum_{i:X_i>0} X_i
             D\big(F(X)\Vert F(X-e_i)\big).
 \label{thin:wu-bound}
\end{equation}
Here $D$ is the generalized relative entropy of
Theorem~\ref{thm:paired-homogeneous-information}, with its
extended value at singular matrices.
Equivalently the right side is
$\E_\mu\sum_i b_i(X)D(F(X+e_i)\Vert F(X))$,
where $b_i(x)=(x_i+1)\mu(x+e_i)/\mu(x)$ and terms of weight
zero are omitted. The coefficient one is sharp even for finite
laws. For finite supports the reversible chain with birth rates
$b_i(x)$ and death rates $x_i$ has complete modified logarithmic
Sobolev constant at least one in the convention of
\eqref{hb:mlsi}, sharply over this class.
\end{corollary}

\begin{proof}
First take finite support and $F\succ0$. Put $l(t)=L_F(t\mathbf1)$.
Convexity and $l(0)=0$ imply $H_\mu(F)=l(1)\le l'(1-)$.
At retention $1-h$, the entropy left after observation is
\[
 l(1)-l(1-h)=\E D(F(X)\Vert\E[F(X)\mid Y]).
\]
For every possible $y$ the conditional mean equals $F(y)+O(h)$:
downward closure ensures $\mu(y)>0$, and the weight of all
strictly larger inputs yielding $y$ is $O(h)$. When no particle
is lost the divergence is therefore $O(h^2)$. Losing two or
more particles has probability $O(h^2)$, and the divergence is
bounded. Given $X=x$, losing a single particle of type $i$ has
probability $hx_i+O(h^2)$. Dividing by $h$ and taking the limit
identifies $l'(1-)$ with the right side of \eqref{thin:wu-bound}.
Reindexing gives the birth-rate form. Adding the reversed
divergence on each edge gives precisely the entropy dissipation
of the stated chain. Positive regularization and passage to the
limit allow singular matrices.

For infinite supports restrict $\mu$ to increasing coordinate
boxes and normalize. Each restriction retains strong log-concavity
by \cite[Theorem~4.26 and Appendix~E.1]{CWULC}. Multiply the finite
inequality by the box mass. The edge sum increases to the desired
one because every downward neighbor stays in the box. The entropy
converges by continuity at the matrix mean and monotone convergence
after adding a constant to $\tr F\log F$, which is bounded below
in fixed matrix dimension.

For sharpness take $\mu(1)=p,\ \mu(0)=1-p$ on one bit and
$F(1)=p^{-1/2},\ F(0)=1$. The entropy, the one-sided edge sum
and the full dissipation are each asymptotic to
$\tfrac12\sqrt p\log(1/p)$ as $p\downarrow0$.
\end{proof}


\begin{thebibliography}{99}
\bibitem{FangMaIdeal} H. Fang and B. Ma,
Ideal G\aa rding polynomials, \arxiv{2607.16832},
Corollary~4.7.  The complementary determinant lift is also
proved directly in Lemma~\ref{lem:two-determinant-lifts}.
\end{thebibliography}
\end{document}